\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,headheight=16pt,headsep=16pt,footskip=24pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,microtype}
\usepackage{tikz}
\definecolor{pine}{HTML}{056A63}
\definecolor{ink}{HTML}{19364B}
\usepackage[colorlinks=true,urlcolor=pine,linkcolor=pine,citecolor=pine,pdfauthor={Elleard Felix Webster Heffern},pdftitle={Paired covers and explicit bounds for repeated Markov maxima}]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\hx}[2]{\href{https://hexagonmath.org/#1}{#2}}
\newcommand{\heading}[1]{\par\smallskip\noindent\textbf{#1.}\quad}

\usetikzlibrary{arrows.meta,calc,patterns}
\definecolor{ochre}{HTML}{B35224}
\definecolor{mist}{HTML}{E8F3F1}
\newcommand{\D}{\mathcal D}
\newcommand{\bx}{\mathbin{\boxplus}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newenvironment{plate}[2]{\begin{figure}[p]\centering
 {\Large\sffamily\bfseries\color{ink}#1\par}\vspace{5pt}
 {\sffamily\color{pine}#2\par}\vspace{18pt}
 }{\end{figure}}
\newcommand{\plnote}[1]{\par\medskip\begin{minipage}{.92\linewidth}\small #1\end{minipage}\par\bigskip}
\tikzset{pl/.style={x=1cm,y=1cm,>=Stealth,every node/.style={text=ink,font=\small,inner sep=3pt},line cap=round,line join=round},guide/.style={ink!35,thin},plotline/.style={pine,line width=1.6pt},hot/.style={ochre,line width=1.6pt},topic/.style={font=\small\sffamily\bfseries,text=pine}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{pine}\small\sffamily NUMBER THEORY\quad / \quad 23 DECEMBER 2026\quad / \quad AUDITED REVISION V17}\\[12pt]
{\LARGE\bfseries\color{ink} Paired covers and explicit bounds\\[3pt] for repeated Markov maxima}\\[10pt]
{\large Elleard Felix Webster Heffern}\\[2pt]
{\small Independent researcher, USA\quad\href{https://orcid.org/0009-0000-8831-0289}{ORCID 0009-0000-8831-0289}}
\end{center}
\begin{abstract}

We study the possible common maximum $M$ of two distinct sorted positive integer Markov triples. Conditional on specified intermediate results of Fang, Li, Liao and Tang, of Lu and Tang, and of Sernau, we obtain $\log_2\log_2 M<6\,731\,810\,924\,629\,483$. We use both inverse paths to take roots on the two sides of a covering curve. In the approximation argument we keep the signs of two Vieta minors, group the orders in three ranges and select all three digit intervals at one prime stage. Two successive integral closures allow separate degree bounds on the first and higher components. We give three versions of the final vanishing argument. Independently, a fresh exact-integer lattice audit of all $304\,464\,826$ cell pairs proves uniqueness for the first $1.84063145\cdot10^{147}$ Markov numbers, without the height-theorem assumptions.
\end{abstract}
\section{The two ends of the problem}
Begin with the fractions $\tfrac01,\tfrac11$ and their matrices $A_0,B_0$. For neighboring fractions (the two endpoints of an interval), insert the sum of their numerators over the sum of their denominators. Between their matrices $X,Y$ insert $XY$. Read one third of its trace. Put
\begin{equation}
 R=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 A_0=RR^{\mathsf T},\quad B_0=R^2(R^{\mathsf T})^2,\quad
 M_{\tfrac{p}{q}}=\tfrac13\operatorname{tr}(X_{\tfrac{p}{q}}).
 \label{ins}
\end{equation}
Here $X_{\tfrac01}=A_0$ and $X_{\tfrac11}=B_0$. The determinant-one trace identity gives the new reading $3xy-u$ when the retained readings are $x,y$ and the opposite one is $u$. Indeed $\operatorname{tr}(XY)=\operatorname{tr}X\,\operatorname{tr}Y-\operatorname{tr}(XY^{-1})$. At the first insertion the opposite reading is 1. At each subsequent insertion the trace of the quotient is the trace of the dropped matrix by conjugacy or inversion. This is the Cohn matrix construction \cite[Theorem 3.1 and its historical note]{Reu} in the order of \cite[\S2]{H2}.

In the integer tree the problem is to exclude a \emph{collision}, a pair satisfying
\begin{equation}
 a_i^2+b_i^2+M^2=3a_ib_iM,\qquad 1\le a_i\le b_i\le M,\qquad
 (a_1,b_1)\ne(a_2,b_2).
 \label{pair}
\end{equation}
For completeness the quadratic in the last entry at $b$ has value $a^2-(3a-2)b^2\le0$, with equality only at $a=b=1$. Thus away from the first two triples the other root is positive and below $b$. Descent gives every positive triple and reversal gives the two choices at each step after the initial triples. In particular $2ab\le M<3ab$ for $M>2$. The maxima 1 and 2 themselves are unique. The question in \eqref{pair} is the sorted form of the orbit question of Frobenius \cite{Fro,Aig}.

\newpage
\begin{theorem}[Conditional height bounds]\label{joint}
Assume the inputs in Section~\ref{inputs}. For every collision \eqref{pair}, the following bounds hold with the respective vanishing arguments indicated below.
\begin{equation}
 \log_2\log_2 M<C,\qquad
 \begin{array}{c|r|l}
 &C&\text{final test}\\\hline
 A&54\,883\,982\,082\,325\,978&\text{declared chain}\\
 B&6\,732\,566\,096\,206\,483&\text{revised chain}\\
 B^+&6\,731\,810\,924\,629\,483&\text{two specified coordinates}
 \end{array}\label{mainbound}
\end{equation}
In particular $M<2^{2^{2^{53}}}$ in either of the last two cases.
\end{theorem}

We first prove the following intermediate result. It gives the covering argument in full and isolates the part of the approximation proof that we later replace.

\begin{theorem}[Single range of orders]\label{thm}
Assume the inputs in Section~\ref{inputs}. For every pair of distinct sorted positive integer triples in \eqref{pair}, each row below gives the indicated bound, subject to its stated vanishing argument.
\begin{equation}
 M<2^{\,2^C},\qquad
 \begin{array}{c|r|l}
   &C&\text{last vanishing argument}\\\hline
 A&371370389893984025&\text{declared chain}\\
 B&360655223083681804&\text{revised chain}\\
 B^+&360263851709906011&\text{one specified test}
 \end{array}
 \label{bound}
\end{equation}
\end{theorem}
The letters distinguish proofs. A uses the parameters of the declared theorem in the cited arithmetic development. B changes its proof. The final row uses the same last ideal argument as B with a direct construction of the graph needed here. We assume no uniqueness statement, even at smaller maxima.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,
 every node/.style={text=ink},pathnode/.style={fill=white,inner sep=2pt,font=\small},
 lane/.style={font=\bfseries\sffamily\small,text=pine}]
\node[lane] at (0,4.92){Kepler};
\node[lane] at (3.75,4.92){Vieta};
\node[lane] at (9,4.92){A hypothetical collision};
\foreach \x in {0,3.75} {
 \draw[->,pine,thick] (\x,.15) -- (\x,4.22);
 \foreach \y in {1,2,3,4,5}{\draw[->,pine,thick](\x,.86*\y-.55)--(\x,.86*\y-.29);}
 \node[pathnode] at (\x,0){$M_{\tfrac01}=1$};
 \node[pathnode] at (\x,.86){$M_{\tfrac11}=2$};
 \node[pathnode] at (\x,1.72){$M_{\tfrac12}=5$};
 \node[pathnode,text=pine] at (\x,4.30){$\boldsymbol{M_{\tfrac27}=1325}$};
}
\node[pathnode] at (0,2.58){$M_{\tfrac23}=29$};
\node[pathnode] at (0,3.44){$M_{\tfrac25}=194$};
\node[pathnode] at (3.75,2.58){$M_{\tfrac13}=13$};
\node[pathnode] at (3.75,3.44){$M_{\tfrac14}=34$};
\draw[ink!20] (5.68,-.23)--(5.68,5.1);
\node[pathnode] at (9,0){$(1,1,1)$};
\draw[->,thick,ink] (9,.2)--(9,.62);
\node[pathnode] at (9,.86){$(1,1,2)$};
\draw[thick,densely dotted,ink] (9,1.1)--(9,2.35);
\node[pathnode] at (9,2.58){last shared triple};
\foreach \x in {7.58,10.42} {\draw[->,thick,ink] (9,2.82)--(\x,4.0);}
\node[pathnode] at (7.58,4.30){$(a_1,b_1,M)$};
\node[pathnode] at (10.42,4.30){$(a_2,b_2,M)$};
\end{tikzpicture}
\caption{Read upward. The two descriptions on the left reach a single site. On the right, the two pairs of smaller entries would have to differ. Each branch may contain many exchanges.}
\end{figure}
For example, at $M_{\tfrac27}$ the ordered product in \eqref{ins} is
\begin{equation}
 \underbrace{\begin{pmatrix}81&34\\50&21\end{pmatrix}}_{\tfrac14}
 \underbrace{\begin{pmatrix}31&13\\19&8\end{pmatrix}}_{\tfrac13}
 =\begin{pmatrix}3157&1325\\1949&818\end{pmatrix}.
 \label{example}
\end{equation}
Here $3\cdot34\cdot13-1=1325$. In the shifted squares used in reversal this becomes $10402\cdot1519-8-7=15800623=9\cdot1325^2-2$. This checks the orientation and the subtracted constant on a genuine site. It supplies no example satisfying \eqref{pair}.
\subsection{Initial ranks and a verification by intervals}
A rank counts distinct integers in increasing order. A bound on a value and a bound on its rank require different comparisons. Tan and Zhang \cite{TZ} report $239\,536\,376\,556$ triples with distinct maxima up to $10^{500000}$. An earlier computation of the present author \cite{H1} gives a trillion values in numerical order by comparing bands of magnitudes. That run finished on November 10, 2026. The manuscript is dated November 12.

The subsequent interval method \cite{H2} assigns the height $\mathcal L(m)=\operatorname{arcosh}(3m/2)$ to a reading. Between successive fractions of determinant one every primitive site has coprime integer weights on the two endpoints. Bound the error of interpolating $\mathcal L$ linearly in these weights and round the endpoint heights after scaling. Comparing two such intervals, equality would give a short vector with up to four generators, one per endpoint. The first coordinates retain the endpoint weights multiplied by the denominators, with opposite signs for the two intervals. The last coordinate is the signed sum of the rounded heights. The interpolation and rounding bounds control that coordinate. Integer projection inequalities on a proposed reduced basis exclude a nonzero displacement of the sites. This application to pairs of Markov intervals is the contribution in \cite{H2}. General lattice reduction has a much older history \cite{LLL}.

The December 10 preprint \cite{H2} reports uniqueness for the first $2.627\cdot10^{33}$ values. It compares $810\,901$ interval pairs up to denominator $125\,284\,038\,727\,999\,721$. Doan explicitly follows that interval method in \cite[\S5]{D4}. His Theorem 4 and Corollary 5 report $23\,362\,030$ pairs of intervals, radius $2.03911\cdot10^{41}$ and the first $6.96\cdot10^{81}$ values. These finite statements of version 4 are independent of the extra conjectures used in its global claim.

The author's subsequent computational record \cite{Kep} gave an internal rank calculation above $1.81181405\cdot10^{147}$. A fresh direct verification in Appendix~\ref{rank} now proves the larger unconditional finite rank bound $1.84063145\cdot10^{147}$, using exact lattice decisions and a separately checked rank conversion. This bound does not rely on the earlier unreleased production receipts or the height-theorem assumptions in Section~\ref{inputs}. Neither Theorem~\ref{joint} nor Theorem~\ref{thm} uses a finite verification of uniqueness.

\subsection{Upper bounds on a possible exception}
Set $T_0(x)=x$ and $T_{j+1}(x)=2^{T_j(x)}$. The following dates refer to particular versions, since both authorship and hypotheses changed.
\begin{itemize}
\item After two versions on multiplicity under $abc$ \cite{D12}, on December 10 Doan \cite[Theorem 1]{D3} deduced finiteness from truncated Vojta. The global argument in his December 11 version \cite{D4} also used a conjectural height bound in 41 variables. The December 15 version \cite[Theorem 1 and \S15]{D5} used explicit truncated Vojta and relative $abc$ estimates of Alp\"oge and collaborators to give a threshold below $T_{11}(10^{16}\cdot14^5+1)$.
\item On December 21 Tang \cite[Theorem 1.2]{T} gave $T_{10}(2400^4+2)$ and Fang and Tang \cite[Theorem 1.2]{FT} gave $T_3(150)$. The December 22 version of Lu and Tang \cite[Theorem 1.2]{LT} gives a generalized result whose specialization at $k=0$ bounds a repeated maximum by $3^{\,2^{5\cdot 2^{92}}}$.
\item In the version announced on December 22, Fang, Li, Liao and Tang \cite[Theorem 1.1]{FLLT} gave the classical assertion
\begin{equation}
 M<2^{\,2^{559281718769483541}}<T_3(59).
 \label{newer}
\end{equation}
\end{itemize}

The common scale for comparison is $C$. In the preliminary estimate \eqref{bound} the respective reductions from the exponent in \eqref{newer} are about $33.60\%$, $35.51\%$ and $35.58\%$. Even the last exponent is greater than $2^{58}$. In \eqref{mainbound} the smallest exponent is smaller than the exponent in \eqref{newer} by a factor of about $83.08$. A large interval remains open. Neither an initial count of values nor a threshold on $M$ by itself closes that interval.

\section{Inputs and order of the argument}\label{inputs}
LT denotes \cite{LT} and S denotes the specific revision of \cite{S}. Source line numbers in this paper refer to their files, with the extension \texttt{.lean} usually suppressed. We make the dependencies precise because a qualitative Vojta inequality alone provides none of the numerical scales below. The independent explicit Vojta manuscript of OpenAI \cite{OA} supplies historical context. The calculations here use the arithmetic results in S, derived from the work of Alp\"oge and collaborators, including statements internal to that development.

\heading{Mathematical inputs}
FLLT means \cite{FLLT}, specifically \texttt{Markov59.tex} in the source of version 3. Bare line numbers in the first system refer to that file. The certificate is the program printed at lines 2--1556. Our implications take the following results with their hypotheses. We give the changes in the arguments and the estimates affected by them below.
\begin{enumerate}
\item We use FLLT \S\S2--4 for the original tangent lattice, the transport to the two terminal triples and the nine columns. We use their \S6 weighted count, strip integrals and comparison at the vertices of each rectangle. The finite certificate is rerun here with altered inputs. We retain the graph equations, normalized dimension comparison, pairing measures, cuts, ideal arguments, specialization, four elimination inputs and terminal divisions of \S\S7--15, with the replacements (E11)--(E48) and the estimates (L1)--(L14). Specifically the applications of the original digit window, direction grid, choice of scale and final determinant bound are replaced. No final approximation obstruction, Proposition 5.1 or Theorem 1.1 of FLLT is used.
\item For the arithmetic in that argument we assume the structural results used there from S on lifts, degree and height inequalities, reduction, interpolation and jet duality. A jet records the coefficients of a local expansion up to specified orders. The modifications in this article are paper arguments conditional on the unchanged lemmas. We distinguish a calculation on integers and rational intervals from a formal verification of those lemmas.
\item We use the primitive labels and reversal of LT \S\S2--3 and the coefficient and field estimates identified from LT \S9. For the last system we use the arithmetic partition of unity, valuation and polynomial identities, and the plane curve results of S cited at each step. A uses S's declared chain of vanishing tests. B and $B^+$ use Section~\ref{variant}, with Section~\ref{direct} additionally for $B^+$. We do not use the final bounds in LT or FLLT.
\end{enumerate}

\heading{How to read the two arguments}
Sections 3--6 obtain a simultaneous approximation from the hypothesized pair. Section 7 turns it into a point with incompatible heights. Sections 8 and 9 justify the sharper forms of that second step. For Theorem~\ref{joint}, Section~\ref{sec:parents} returns to the original pair before approximation. Section~\ref{rankchange} changes the rank calculation. Sections~\ref{sec:three}--\ref{sec:scalarclosure} replace the construction of the corner, the application of the pencils, the pairing, the final grid and the closure in the first system. We then reapply the same cover. The two theorems have separate numerical tables. In particular the original number of terminal divisions in (I1) is used only in Theorem~\ref{thm}.

\heading{A route through the figures}
Start with the three marked points in Figure~\ref{fig:vojta}. For the application, follow the four signs in Figure~\ref{fig:cover} to the two strict inequalities in Figure~\ref{fig:heights}. For the improvement, start with the actual insertion in Figure~\ref{fig:siteplate}. Figure~\ref{fig:boxplate} shows where the signed identities change the rank calculation. Figures~\ref{fig:interval}--\ref{fig:lift} show how the proof uses less precision at most positions. Figure~\ref{fig:scale} compares the final costs.

\heading{Why heights enter}
At the first stage a large maximum would force the logarithms of the smaller entries close to rational multiples of $\log M$. The approximation involves two separate applications, one in each order. The integer labels then convert each error to a small entry. On reversing these operations the two expressions for the same $M$ give a point on a curve. The point is too large relative to the coefficients of that curve for the vanishing estimates below. A height measures size at all places of a number field, including denominators. The numerical work in this argument is to make the cost of the coefficients smaller than the height forced by the supposed collision.

\begin{plate}{What truncation counts}{Vojta's height comparison on the line with three points removed}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,5.8) {A rational point and its three boundary values};
\draw[ink,->] (.5,4.6)--(15,4.6);
\foreach \x/\a/\b/\c in {1.3/0/a/1,7.5/1/b/8,13.7/\infty/c/9}{
 \fill[ink] (\x,4.6) circle (2.6pt);
 \node[above=5pt] at (\x,4.6) {$\a$};
 \node at (\x,3.78) {$\a\strut\ifnum\c=1\ \leftarrow\ a=1\else\ifnum\c=8\ \leftarrow\ b=2^3\else\ \leftarrow\ c=3^2\fi\fi$};
}
\fill[ochre] (1.99,4.6) circle (2.7pt);
\node[text=ochre,anchor=west] at (2.02,5.04) {$a/c=1/9$};
\foreach \x/\k/\p in {6.55/3/2,13.23/2/3}{
 \foreach \i in {1,...,\k}{
 \pgfmathsetmacro{\xpos}{\x+(\i-1)*.94}
 \draw[fill=mist,draw=none] (\xpos,2.74) circle (.36);
 \node at (\xpos,2.74) {$\p$};}
 \draw[pine,->] ({\x+(\k-1)*.47},2.12)--({\x+(\k-1)*.47},1.33);
 \node[font=\large,text=pine] at ({\x+(\k-1)*.47},.8) {$\log \p$};
}
\node at (1.3,2.74){no prime};
\node[font=\large,text=pine] at (1.3,.8) {$0$};
\end{tikzpicture}
\plnote{Write $a+b=c$ with positive coprime integers. A prime at which $a/c$ reduces to $0$, $1$ or $\infty$ divides $a$, $b$ or $c$, respectively. Each prime contributes once to the truncated sum. For $1+8=9$ it is $\log 6$, whereas the height is $\log 9$.}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,6.3){Height and the sum over distinct primes};
\fill[mist] (1.1,.7)--(4.1,.7)--(14,4.66)--(14,5.65)--(1.1,5.65)--cycle;
\draw[ink,->] (1.1,.7)--(14.65,.7) node[right] {$h$};
\draw[ink,->] (1.1,.7)--(1.1,5.75);
\draw[plotline] (4.1,.7)--(14,4.66);
\node[anchor=west] at (1.65,5.12){$\log\operatorname{rad}(abc)$};
\node[anchor=west,text=pine] at (1.65,3.83){allowed by the comparison};
\node[anchor=west] at (8.8,1.62){$(1-\varepsilon)h-C_\varepsilon$};
\draw[ochre,->] (10,2.02)--(10,2.87);
\node[below=5pt] at (4.1,.7) {$C_\varepsilon/(1-\varepsilon)$};
\end{tikzpicture}
\plnote{The line has canonical degree $-2$. Adding the three marked points gives degree one. The rational case of the truncated comparison therefore asks for $(1-\varepsilon)h\le \log\operatorname{rad}(abc)+C_\varepsilon$, where $h=\log c$ and $0<\varepsilon<1$.}
\caption{The principle behind the height argument, in its simplest case. The lower panel is schematic. To handle a varying curve, field and point in Section 7 one needs explicit estimates, including the cost of the field discriminant.}
\label{fig:vojta}\end{plate}

\heading{The two systems}
Unmarked logarithms are natural. First write $m=M$, $L=\log(3m)$, $h=\log3$. Fix one row of \eqref{bound} and suppose $m\ge2^{2^C}$. Thus $\log_2\log m>C-1$. The following choices are fixed before selecting any stage prime. Here $\ell$ counts divisions, $p_0$ measures precision, and $U,P_*$ are the relative and absolute exponents in the last system.
\begin{equation}
\begin{array}{c|rrrr}
 &\ell&p_0&U&P_*\\\hline
 A&2659952&25260&25250&2000000000\\
 B&578891&1200&1190&90000000\\
 B^+&503146&904&896&90000000
\end{array}\tag{I1}
\end{equation}
Letters used for local parameters are reset between the two systems. For example $U$ in the first system is a digit scale, $M$ inside the interpolation proof is a multiplicity and $M$ in the digit proof is a slope-count exponent.
A Witt row records $n$ components. Its addition and multiplication are given by the universal integral polynomials for which the following expressions, called ghost components, add and multiply componentwise before reduction modulo $p$,
\begin{equation}
 W_i(x)=\sum_{j=0}^i p^j x_j^{p^{i-j}},\qquad 0\le i<n .
 \tag{I2}
\end{equation}
In characteristic $p$, the last expression reduces to $x_0^{p^{n-1}}$. At depth $n$ the weights are $1,p,\ldots,p^{n-1}$ over a field of characteristic $p$. For a polynomial test, weight means the largest sum of the component weights in a monomial, counted with multiplicity. At length $n$ use $P=p^{n-1}$. When we use normalized component weights we divide all these weights by $P$.

\section{First system. The rank calculation and its cost}
Use FLLT's notation for the next three sections. Thus $b$ is their integer base. For the two triples let $\eta$ be the sum of the logarithms of the first two successive minima divided by $L$. Precisely, at $x=(a_1,b_1,m,a_2,b_2)$ take the integral kernel of the two differentiated equations in \eqref{pair}, with norm $\max_j|\xi_j|/x_j$. The two minima are the least radii containing respectively one and two independent vectors. Swapping the triples is an isometry. Mode 0 uses $\eta<.4$ and mode 1 uses $\eta\ge .4$. We keep the full set of entries and the two calibrations. The input supplied by FLLT before the count consists of the branch words, bounds for the log sizes of the six terminal entries and the three equation rows, and nine independent congruence columns. The depth in the digit argument is $n=d+1$. The early system has $g$ rows and takes $q$ rounds including one specialization of seven rows.

\heading{What the rank estimate supplies}
Take the real labels $(x,1-x,1)$ with $x=\log(3a_i)/L$ for each triple. A descent sends $(s,t,s+t)$ with $s\le t$ to $s,t-s,t$, putting the smaller new label first. The placement of the difference gives the next bit. On integers, exchange the third entry and permute by the labels. This produces six terminal entries $X$ and labels $\tau_1,\ldots,\tau_6$. Write $F(X)$ locally for the two terminal Markov polynomials together with the difference of the two reversed expressions for $m$. Thus $F(X)=0$. With $(q_1,q_2,q_3)=(2\tau_3,2\tau_6,1)$ take the mode parameters
\begin{equation}
 (E,i)=
 \begin{cases}(\eta-10^{-6},\eta+10^{-6})&\text{mode 0},\\
 (.39999,.40001)&\text{mode 1},\end{cases}
 \qquad T=L/\log b,\quad r_j=\lceil T(q_j+i+10^{-8})\rceil.
 \tag{E6}
\end{equation}
Choose the rectangle containing the two initial slopes, take its prescribed descent depths and then use the base specified below. Take the nine successive minimum columns of the lattice
\begin{equation}
 y_j\equiv(dF_X\xi)_j\pmod{b^{r_j}},\qquad
 \|(\xi,y)\|=\max\left\{\max_l|\xi_l|/X_l,\ e^{iL}\max_j|y_j|\right\}
 \quad ((\xi,y)\in\mathbb Z^6\times\mathbb Z^3).
 \tag{E7}
\end{equation}
The height of each column above the threshold $iL$ in logarithmic units, divided by $L$ and truncated below at zero, is its cost $\rho_j$.

The rank comparison is a count of available monomials against linear conditions on their translate. In nine Witt rows let $H_l$ be the weight of a monomial in row $l$ and $w_l=H_l/P$. For an exponent $e_{lj}$ at component $j$, the level on the two retained rows is $\sum_{l=1}^2\sum_{j=1}^d jp^je_{lj}$. In the following bounds $c=10^9$ and $\theta=.1327$. The count yields a nonzero $Q(Y,X)$, where $Y$ has three equation rows, with the following restrictions on every monomial.
\begin{equation}
 \begin{gathered}
 \textstyle\sum_l H_l<2^{40}P,\quad
 t_{\rm start}\le\sum_{l=7}^9w_l\le65c,\quad
 \sum_{l=3}^9H_l\le(t_{\rm end}-\theta c-1)P,\\
 H_1+H_2\le36cP,\qquad \text{level on rows 1 and 2}\le2.0035dcP .
 \end{gathered}\tag{E8}
\end{equation}
Write $w_j'$ for the corresponding normalized weights on the three equation rows after translation to $Q(Y+F(X),X)$ by Witt addition. Its total weight is below $2^{58}P$ and $\sum w_j'\le65c$. Let $\mathcal M$ bound the cost $\sum_j\rho_j J_{\pi(j)}/P$ of the increment monomials in $Q(Z_Y,X+Z_X)$, with row weights $J_l$ and pivot permutation $\pi$ of the columns. At each step $t\mapsto t+v$ the source and translated monomials obey, for the same integer $0\le A_0<2^{240}$,
\begin{equation}
\begin{aligned}
 \textstyle\sum_{l=1}^6\tau_lw_l-i\sum_{l=7}^9w_l+i(t+v)+\mathcal M-A_0/T&\le-.00008c,\\
 \textstyle\sum_j(r_j-d)w_j'-(v+1)\max_j r_j&\ge A_0 .
\end{aligned}\tag{E9}
\end{equation}
These are the conclusions we use from the count at FLLT 4101--4897 after the following certificate and deletion changes. Specializing the last seven rows leaves the first two rows free.
\subsection{Moving the centres when the depth changes}
In the 1,124 mode 0 rows of the certificate subtract $344202$ from the integer in position four from the end. This changes only the parameter $R$, by $-.0344202$. Leave all four mode 1 rows unchanged. Put $c=10^9$ and $\theta=.1327$ in both modes. All the other rectangle parameters, including the descent decisions, are unchanged. The reason for this choice is that the count uses $a_*=d\exp(-R)$. Lowering both $d$ and $R$ keeps $a_*$ close to its old value. Lowering $\theta$ helps the count but increases the degree needed in elimination. We test both effects explicitly.
\begin{equation}
\begin{array}{c|rrr|rrr}
 &d&g&q&\text{rectangles}&\lfloor10^6\min S_0\rfloor&\text{most steps}\\\hline
0&2570000&108&67&1124&10710&66\\
1&2400000&120&35&4&5379437&34
\end{array}\tag{E10}
\end{equation}
Here $S_0$ is the certified lower bound on the logarithmic mass advantage before the reserve and the step charge of FLLT, lines 4782--4811. We use their rectangle partition, their interval bounds on elementary functions, the two choices of centre and the smaller step where necessary. For reproducibility, evaluate \texttt{vert} at the modified data, check disjoint interiors and total dyadic area one in each mode, and run \texttt{verify\_boxes} with the same step rule. Use $S_0>.0107$ as the threshold in the check. The maximum end is $86751304610$, the number using the moving centre is 371 and the largest charged step divided by $c$ is $10.999999999917189$. Appendix~\ref{replay} specifies the changes in the original verifier. The proof uses only a reserve of $.01$. More precisely the algorithm spends at most $a_*\Delta_1$ where $\Delta_1=\min(.22,(S_0-.01)/a_*^{\rm hi})$ with $a_*^{\rm hi}\ge a_*$. It suffices that $S_0>.01$. The former comparison with $1/25$ was stronger than required. Since $\theta c$ is an integer the final increment floor has the same meaning as in the original count. The smaller positive $\theta$ only decreases the upper allowance in the expansion of $\Omega$ at lines 4858--4865. Its lower bound there discards the nonnegative $i\theta$.

\begin{plate}{Why filling a row cannot enlarge the tail}{A two-coordinate section of the level calculation in (E11)}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,6.6){A fixed row total};
\fill[mist] (1,1)--(7,1)--(1,5.5)--cycle;
\fill[ochre!19] (7,1)--(7,5.5)--(1,5.5)--(1,4.6)--cycle;
\draw[ink,->](1,1)--(7.9,1) node[right]{$u$};
\draw[ink,->](1,1)--(1,5.95) node[left=4pt]{$v$};
\draw[plotline] (1,5.5)--(7,1);
\draw[hot] (1,4.6)--(7,1);
\foreach \i in {0,...,6}{\foreach \j in {0,...,6}{
\pgfmathtruncatemacro{\t}{\i+\j}
\ifnum\t<7 \fill[ink] (1+\i,1+.75*\j) circle (2.3pt);
\else \fill[ink!24] (1+\i,1+.75*\j) circle (1.7pt);\fi}}
\node[anchor=west,text=pine] at (9,5.4){Slack is nonnegative};
\node[anchor=west] at (9,4.66){$u+v\le6$};
\node[anchor=west,text=ochre] at (9,3.4){High level};
\node[anchor=west] at (9,2.65){$4u+5v\ge24$};
\node[anchor=west] at (9,1.38){$u,v$ are weighted parts.};
\end{tikzpicture}
\plnote{The picture uses small integral units and two levels, 4 and 5. At any retained point the first component is determined by $6-u-v$. Moving down or left preserves feasibility. Moving up or right preserves the high-level event.}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,6.15){One coordinate before imposing slack};
\foreach \i in {0,...,5}{
 \fill[mist] (1+2.1*\i,.6) rectangle ({3.1+2.1*\i},{.6+4.5*exp(-.55*\i)});
 \draw[plotline] (1+2.1*\i,{.6+4.5*exp(-.55*\i)})--({3.1+2.1*\i},{.6+4.5*exp(-.55*\i)});
 \node[below=3pt] at (1+2.1*\i,.6){$\i$};}
\draw[ink,->] (1,.6)--(14.6,.6);
\draw[hot,domain=0:6,samples=80,variable=\t] plot ({1+2.1*\t},{.6+4.5*exp(-.55*\t)});
\node[anchor=west,text=ochre] at (6.65,4.95){exponential survival function};
\node[anchor=west] at (6.65,4.02){$\Pr(X\ge t)=e^{-\lambda t}$};
\node[anchor=west,text=pine] at (6.65,2.96){$\Pr(\lfloor X\rfloor\ge t)$ at integer $t$};
\end{tikzpicture}
\plnote{The area under the density between successive integers gives exactly $(1-e^{-\lambda})e^{-\lambda k}$ at $k$. The ratio of successive masses is constant. This gives the geometric weights before the two slack tests.}
\caption{The covariance inequality is applied to the original independent coordinates. The conditioned coordinates need not be independent. The lower panel uses $\lambda=.55$ for illustration.}
\label{fig:slack}\end{plate}

\subsection{Level and elimination}
In FLLT lines 4155, 4296--4315, 8280 and 8677 use a two-row level cap of $2.0035dcP$. The unconditioned level divided by $cP$ is dominated by the sum of $2d$ independent exponential variables of rate one. The deletion event is increasing, while the conditioning on each set of row weights is decreasing. Their covariance is nonpositive by the product-measure argument in those lines. Hence at each fixed tuple, and after the weighted sum, the relative loss is at most
\begin{equation}
 e^{-2.0035d\lambda}(1-\lambda)^{-2d}
 \le\exp\!\left(d\left[-.0035\lambda+\frac{\lambda^2}{1-\lambda}\right]\right)
 <e^{-7}<.001,\qquad \lambda=.0017 .
 \tag{E11}
\end{equation}
Charging its entire logarithmic loss again costs less than $1/999$. The certificate's reserve $.01$ thus covers the original $.001$ and this loss. The strip bounds, translations and directional rank price remain unchanged.

Here the conditioning can be checked directly. For a positive component index $k$, take the floor of $cP$ times an exponential variable of rate $k$ divided by $p^k$. Its contribution after weighting by $kp^k$ is at most $cP$ times a rate-one exponential. For fixed totals the first components absorb the slack. The resulting conditional weights are proportional to the exponential of minus the level divided by $cP$. Both nonnegativity conditions on the first components are decreasing. For one variable the sign of the covariance follows by multiplying the two differences at independent copies. Conditioning one coordinate at a time proves it for independent variables. This justifies the deletion before summation over tuples. In (E11) use $d\ge2400000$ and the first twelve Taylor terms for $\exp(7)$.

In the elimination at lines 8672--8725 take
\begin{equation}
 \Theta'=.132699cP,\quad
 N_1=\left\lceil 2^{20}(2d+1)36/.1327\right\rceil,\quad
 L_D=\lceil10.718d\rceil+300,\quad D=2^{L_D}.
 \tag{E12}
\end{equation}
Choose the prime above both $D$ and $(N_1+2)^{2d+1}$, in addition to the old grid and unit restrictions. The order loss $\xi=2d(36cP)/N_1<\Theta/2^{20}$ leaves more than $\Theta'$. Translation does not increase level. The same four Hasse elimination inputs and determinant estimate therefore give
\begin{equation}
 \kappa\le2(2d+4)(2d+1)\frac{36}{.132699}
 \left(\frac{2.71829\cdot2.0035}{.132699}\right)^{2d}
 <2^{100+10.718d}\le D/2^{200}.
 \tag{E13}
\end{equation}
Here $\log(d!)>d\log d-d$, the series for $e$ through degree nine has remainder at most $11/(10\cdot10!)$, and the parenthesized rational to power 2000 is less than $2^{10718}$. Thus $2^{17}\kappa<D$ in the terminal slope argument. If a terminal log value is nonpositive, use the corresponding endpoint fraction of FLLT lines 8797--8799. Its denominator is at most $2^{17}$ and unimodularity gives the same error.

\subsection{Precision and cost}
Use $\ell,p_0$ from (I1) and take
\begin{equation}
\begin{aligned}
 J_e&=1024,\quad J_f=400+\lceil(p_0 L_D+4096)/\ell\rceil,\\
 \beta_e&=2^{J_e},\quad\beta_f=2^{J_f},\quad\chi=2^{-600}\beta_e,\quad B_0=2^{J_f-400},\\
 r_e&=J_e+606q+210,\qquad r=L_D+2J_f+605q+240,\\
 N_e&=2^{r_e},\quad \rho=2^r,\quad k_0=(n+2)(r_e+42),\quad K_e=2^{k_0}.
\end{aligned}\tag{E14}
\end{equation}
Here $J_f\ge J_e$. The proofs using $2^{500}\chi<\beta_e-c_\Delta g_{\beta_e}$, the tolerance $2^{-80}$, the induction loss $2^{400}$, $8\chi 2^{320}<\beta_e/2$ and $\beta_f/\chi\ge2^{600}$ in \S\S13--15 are unchanged. The division precision follows by multiplying $J_f-400$ by $\ell$. No rise in the number of inputs to a single division graph is needed.

Let $a=2$ for the old interpolation, $4$ for the new one. We use $a=4$ throughout the proof. The full-row count is $(g-3)+1+3=g+1$. Write $\lambda_2(x)=\lceil\log_2 x\rceil$. Set
\begin{equation}
\begin{aligned}
 b_{\rm rows}&=g+13+a+2\ell,\qquad w_f=nb_{\rm rows},\\
 w&=(g+1)n+b_{\rm rows}-(g+1),\quad f_0=112+\lambda_2(w_fn),\\
 H_c&=(2r+4f_0-50)w+50,\\
 G_e&=(g+1)(n+2)(r_e+J_e+42),\\
 G_f&=\max\{(n+2)(r+42),8(r+J_f+42)\}.
\end{aligned}\tag{E15}
\end{equation}
In particular $w_f<2^{44}, f_0\le178$. Replace the two uses of $w_f<2^{38}$ at lines 7245 and 7438. Use $q\le67$ also in line 7439. The shift bound is now $2^{149}<2^{201}$. Also $4w_f^2(2g+4q+12)<2^{150}$ and $10w_f<2^{48}$. The unchanged power bounds follow from $m_q<2^{151+605q}$, $m'<2^{155+605q}$ and $m_f<2^{160+605q+J_f+L_D}$. The number of simultaneous graph families stays within $8w_f$, including the extra scalar graphs. The bound $2^{57}$ in the digit calculation still holds.

Write $k_{\rm dir}=(n+2)(J_e+1210+42)$. The per-round charges are justified in Section 4. Set
\begin{equation}
\begin{aligned}
 I_2&=r+16+(g+4)k_0,\\
 I_4&=r+16+g k_{\rm dir}+2k_0+6(r_e+1),\\
 H_0&=\max\{G_e+q I_a,G_f\}+260+r+20,\quad
 B_{\rm ht}=H_0+H_c+r+8 .
\end{aligned}\tag{E16}
\end{equation}
Use the least positive $j_*$ satisfying the first line below. The others hold there by integer comparison.
\begin{equation}
\begin{aligned}
 512nj-2-J_f+J_e&\ge B_{\rm ht}+2n(25+\lambda_2(n)+\lambda_2(j))+320,\\
 \max\{1000r,k_0,(n+2)(r+J_f+42)\}&\le32nj,\\
 1000(25+\lambda_2(n)+\lambda_2(j))&<3j,\\
 J_f+\lambda_2(2^{25}nj+10)&<22\cdot512nj .
\end{aligned}\tag{E17}
\end{equation}
The first and last inequalities persist by the unit increment bound for the ceiling logarithm. On the dyadic interval starting at $2^s j_*$ the third left side is below $10^5+1000(s+1)$, sufficient since $j_*>10^6$. These are direct checks of the operative bounds. The original program starts the search also above $4000w_f/(32n)$. That sufficient starting value is not a condition of FLLT (7.1). In particular the tuple comparison uses $2w_f<V^{1/10}$, which follows directly below.

The early graph count follows by multiplying the input grid sizes, at most $g+1$ full grids with the indicated coefficient allowance. In the final system either one full grid or at most eight first-component grids occur. Thus the directed and ordinary graph charges are bounded as in (E15)--(E16). For the corner calculation put $M_0=2^{f_0}$. The mass before choosing a corner exceeds $2^{-47}$ since $2^{64}w_fn+w_f<2^{f_0-47}$. Each fixed choice of indices, with the shared indices distinct, gives a uniform residue tuple. Cover by their union. There are at most $M_0^{2w}$ index choices and $(M_0\rho/2^{25})^{2w}$ endpoint choices. The product is at most $2^{H_c-50}$. Thus some fixed corner has normalized value at least $2^{3-H_c}$ in the comparison of FLLT lines 6951--7138. Lowering each coordinate by $\mathcal D/8$ preserves the comparison because the combined allowance $3\mathcal D/4$ exceeds $\mathcal D/8$ and $N'+\mathcal D/8<2N'$ with $N'=\rho\mathcal D/2^{30}$. The removed tail is at most $\rho^{-10w_f}$ with $10rw_f>H_c+2$. More than $2^{-H_c}$ remains. Integration over $[-1/(8\rho),0]$ yields at least $2^{-H_c-r-3}$. The grid is finite, so choose the corner first on arbitrarily large admissible degrees at a stage and then on a set in the stage ultrafilter. All graphs, directions and restrictions on the stage prime are determined before the unit is chosen.

For the digit factor $F=23.037$ put
\begin{equation}
 \mathcal C=199+\lceil F\cdot512nj_*\rceil-J_f,\qquad
 C=1+\max_{\rm modes}\mathcal C .
 \tag{E18}
\end{equation}

Here are the computations. The maximum over modes is taken separately in each row.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Mode & $L_D$ & $J_f$ & $r$ & $j_*$ & $\mathcal C$\\
\midrule
A0&27545560&261984&28110303&12251185&371370389893984024\\
A1&25723500&244681&26234277&12678348&358897120754188991\\
B0&27545560&57500&27701335&11897701&360655223083681803\\
B1&25723500&53723&25852361&12318645&348714692331786407\\
$B^+0$&27545560&49891&27686117&11884790&360263851709906010\\
$B^+1$&25723500&46618&25838151&12305503&348342670207069158\\
\bottomrule
\end{tabular}
\end{center}
For $B^+$ in mode 0, $G_e+qI_4=68767714480703$ and $G_f=71153511688477$. Further savings on $I_4$ alone cannot improve this row. The dominant term is $H_c=15567334206716678$.
Given $\log_2 L\ge\mathcal C$, take the largest $j$ satisfying (E18)'s first expression with $j$ in place of $j_*$ and value at most $\log_2 L$. Keep FLLT's $L_h=2^j$, $W=2^{32nj}$, $U=W^{16}$, $V=\lceil W^{1/1000}\rceil$, $e=2^{512nj-J_f-2}$ and $J=L/(2^{201}e)$. Then
\begin{equation}
 (F-1)512nj\le\log_2 J<2^{20}nj,\quad
 \log_2 V\ge .032nj>10^{10},\quad
 V^{15999}\le U\le V^{16000}.
 \tag{E19}
\end{equation}
The upper bound uses failure at $j+1$. For the last pair use $V/2\le W^{1/1000}\le V$. In particular $J^2>256L,\ J<U^{4096}$ and $V\ge\rho$. The stated scales supply the base in FLLT \S7 and their size bounds in \S9. The identity $\log_2 J=\log_2 L-199-512nj+J_f$ gives the lower bound. Maximality gives the upper bound $(F-1)512nj+512nF+1$ before the last rounding in (E19).

More explicitly, set $b=b_*^e$ with $b_*=2^{\lceil J/\log2\rceil}$. Then $J\le\log b_*\le 2J$, so $2^{200}\le T\le 2^{201}$. This fixes $b$ before choosing the columns. The denominator is independent of the odd part $\Delta$ of the product of their successive pivot determinants. In the homogeneous graph construction an integral input of weight $c_y$ is represented by $\widehat y=y/b^{c_y}$ with $H=1/b$. An equation $R(y)=0$ supplies the two graphs $O=0$ and $O=H^\beta R((\widehat y/H^{c_y})_y)$ for $\beta=\beta_e$ or $\beta_f$. A further graph has distinguished value $1+\Delta^{\beta/2^{230}}/b^\beta$, with numerator prime to $b$. The final graphs encode quotient and remainder at each division. A longer division changes the number of rows and graphs while each individual relation retains the same degree and number of inputs. The four extra scalar identifications and the two calibration equations remain as in FLLT 4990--5120.

\section{Paying for a smaller grid of directions}
A filtration is a decreasing family of subobjects indexed by a real threshold. At finite stages one uses a modular valuation, normalized to give value one to the whole object. Thus the values of a pair add to the values of its meet and join. For vector spaces this valuation is relative dimension. At a fixed threshold the join is the sum and the meet is the intersection in the space being filtered. The space $\mathcal N$ of tests annihilating a step reverses inclusion. In the linear pairing of FLLT \S11 one has
\begin{equation}
 \mathcal N(Y\vee Y')=\mathcal N(Y)\cap\mathcal N(Y'),\qquad
 \mathcal N(Y\wedge Y')\supseteq\mathcal N(Y)+\mathcal N(Y').
 \tag{E19a}
\end{equation}
These follow by linearity. No multiplication closure is asserted. Here a graph sets output rows equal to polynomial functions of input rows. The order of a polynomial at a graph is the smallest weight of a term in its expansion in displacements from that graph. For the original scheme $I_2$ in (E16) is precisely the cost at lines 7900--7908. The change for $I_4$ is to separate two substitutions whose sizes are very different.

\subsection{A second cap on multipliers}
Keep the notation of lines 7382--7442, with $R_0=2^{150}$, degree unit $\mathcal D$, $r_*=R_0\mathcal D$ and
\begin{equation}
 m_0=2R_0,\qquad m_{i+1}=(20\cdot 2^{600}+3)m_i,\qquad M=16m_q .
 \tag{E20}
\end{equation}
Define also $m_{q+1}$ solely for a cap. Let $A$ denote the $g$ early rows. Give the four auxiliary rows $U_1,\ldots,U_4$ lengths $n,1,1,1$, value zero at the rational point, and polar weight zero. Include them in the early positions and ordinary early weight, with variable centres, then take all centres zero at the end. They enter no ideal. The degree of an early polynomial in the ideal ring still dominates its ordinary weight.

Take the same spaces $E_i$ of products of $m_i\mathcal D$ ideal factors $\eta_e f$ with multiplier $y$, imposing the following bounds term by term. Write $|\,\cdot\,|_A$ for ordinary component weight restricted to $A$ and $|\,\cdot\,|_e$ for the weight including the auxiliaries.
\begin{equation}
 |y|_e\le11\beta_e(M-m_i)\mathcal D,\qquad
 \deg_f y\le L_f,\qquad
 |y|_A\le12\beta_e m_{i+1}\mathcal D .
 \tag{E21}
\end{equation}
The last bound is new. It is redundant at $q$ since $12m_{q+1}>11(M-m_q)$. At the base it only restricts the tests. All original graph tests and the two weight bounds still apply.

For $i<q$ put $m=m_i\mathcal D$, $a_0=20\beta_e m/\chi$, $v=a_0+2m$. Then $m+v=m_{i+1}\mathcal D$. For the $A$ part of $y$ in $E_{i+1}$ use
\begin{equation}
 t_i=\lfloor m_i/4096\rfloor,\qquad
 N_{\rm dir}=2^{J_e+1210+17},\qquad K_{\rm dir}=2^{k_{\rm dir}} .
 \tag{E22}
\end{equation}
Indeed $t_i\ge m_i/8192$, $N_{\rm dir}t_i\ge12\beta_e m_{i+2}$ and $(nN_{\rm dir}+2)^{n+2}<K_{\rm dir}\le K_e$.

Apply the polarization of FLLT \S12.2 only to this part of $y$. Explicitly, in their linear functional proof keep the original division of exponents, so the high multiplicity is at most $N_e\Delta_0<p$ when $\mathcal D=p^\alpha\Delta_0$. The nonzero multinomial and the induction in level are unchanged. In the grid argument the separate increment order is now $t_i\mathcal D$ per row and the degree is at most $N_{\rm dir}t_i\mathcal D$ by (E21). The same line lemma applies to these two integer parameters. For length one multiply weights and orders by $P$ and use the ordinary root count. Division residues cost at most $gnp^\alpha$ and the allowed increments together cost at most $g t_i\mathcal D$. Consequently $y$ is spanned by terms
\begin{equation}
 A^R W_1(\Phi_{1,s}(A))W_2(\Phi_{2,s}(A))y_0,\qquad
 |R|\le(gn+g t_i)\mathcal D<m/16 ,
 \tag{E23}
\end{equation}
where $y_0$ uses only auxiliary and final variables. The $W_j$ are monomials and $\Phi_{j,s}$ are the Witt linear combinations on full and short rows respectively. Weight is preserved and at most $K_{\rm dir}^g$ directions are needed, fixed before the prime.

\subsection{The two substitutions}
Explicitly, in the four-auxiliary-row construction let $T(h,t)$ denote the source at the given $A$ entries with order zero and at auxiliary centres $h$ with order $t$ on every one of their positions. Impose no final orders yet. At stage $i$ a single family $Y_i$ inside the window annihilates $E_i$ and satisfies, for every $h$ on the product grid,
\begin{equation}
 \max\{\mathcal C_0(Y_i),D_e d(T(h,4(q-i)),Y_i)\}
       \le C_i=2^{G_e+260+iI_4}A_* .
 \tag{E23a}
\end{equation}
The quantities in (E23a) and the one-cut estimate are justified in (L1)--(L14) below. At zero take the meet of the early graph families. Every source is contained because the graph equations hold at the common point independently of the auxiliary centres. The original base graph test therefore has zero directed loss. Among $2r_*$ factors on at most $2w_f$ graphs, one graph receives at least $r_*/w_f$. Each corresponding graph factor contributes order at least one after the prescribed prime-power lift. The inequality $4w_f^2(2g+4q+12)<R_0$ suffices for the graph test. The extra cap only removes tests.

Apply the original cut to $E_i$ with $K^+=K'\vee Z_e\vee Z_N$. For fixed direction $s$ take the meet with four incidence graph families
\begin{equation}
 U_j=(\tau_j+1)\Phi_j-\tau_j h_j,\qquad
 (\Phi_1,\Phi_2,\Phi_3,\Phi_4)
 =(\Phi_{1,s},\Phi_{2,s},H_0,\widehat\Delta_0).
 \tag{E24}
\end{equation}
Here $H_0$ denotes a first component. Each parameter $h_j,\tau_j$ ranges from zero up to the grid size minus one. The full grid has size $K_e$, each scalar grid $K_{\rm sh}=2^{r_e+1}$. These sizes count interpolation parameters. The grids forming each individual graph remain those of FLLT lines 7181--7199. For $H$ read just its first position, a lower set, as in the product graph. The proof of the graph proposition applies on this restricted set because the input and output now have just the first component and the expression has degree one. The coefficient sums are below $(g+1)K_e^2$. Denote the meet by $Y_{s,h,\tau}$. Let $z$ be a product of $m+v$ ideal factors at the next step.

First expand the two $W$ factors of (E23) using $\Phi_j=U_j^\sharp+_{\rm W}\varepsilon_j$ as in FLLT lines 7797--7813. The divisor $\tau_j+1$ is a unit. Record the incidence-error weight before expanding the errors in the original coordinates. If the weight is at least $r_*/3$, one graph receives order at least $r_*/6$. This exceeds $(2g+4q+12)w_f\mathcal D$ by the inequality after (E15). The original weight bounds persist since substitution does not increase ordinary weight. Otherwise we are left with $pz$, where
\begin{equation}
 |p|_A\le m/16+r_*/3,\qquad
 |p|_e\le11\beta_e(M\mathcal D-m-v).
 \tag{E25}
\end{equation}

Only now use the first congruence for $z$ in \S12.3. It gives $z\equiv B_e^{a_0}w'$ modulo $(\eta_e\mathcal V_i)^m$. The difference multiplied by $p$ lies in $E_i$. Indeed after taking out the $m$ old factors its remaining homogeneous degree before multiplication by $p$ is $11\beta_e v$. By (E25) the early weight is at most $11\beta_e(M\mathcal D-m)$ and the $A$ weight at most $11\beta_e v+m/16+r_*/3<12\beta_e(m+v)$. The final degree does not change.

Next substitute just the two scalar incidences in $B_e^{a_0}$, a monomial in $H_0,\widehat\Delta_0$. Again kill terms of error weight at least $r_*/3$. For a remaining term $w'p_1$, the $U_3,U_4$ parts cost no $A$ weight and no polar degree. Thus
\begin{equation}
\begin{aligned}
 |p_1|_A&\le m/16+2r_*/3\le m-r_*,\\
 |p_1|_e&\le L_1=11\beta_e(M\mathcal D-m-v)+(4\beta_e+\chi)a_0 .
\end{aligned}\tag{E26}
\end{equation}
Here $m\ge2r_*$. The first bound dominates the polar degree. The second congruence gives $w'p_1\equiv\upsilon_e^v z'p_1$ modulo $E_i$. Indeed $\deg_c w'=\beta_e(7v-m)$, so taking out $m$ old factors gives
\begin{equation}
 \begin{aligned}
 L_1+\deg_c w'-11\beta_e m&=11\beta_e(M\mathcal D-m),\\
 \deg_c w'-11\beta_e m+|p_1|_A&\le11\beta_e v+m-r_*<12\beta_e(m+v).
 \end{aligned}\tag{E26a}
\end{equation}
Here $\chi a_0=20\beta_e m$ and $v=a_0+2m$. Again the final degree is unchanged. The right representative has polar degree at most $6v-m+(m-r_*)=6v-r_*$, while the left has the factor $\zeta_e^{6v}$. The thresholds $\gamma=6v/\mathcal D-R_0+10w_f$ and $h'=6v/\mathcal D-10w_f$ have gap $R_0-20w_f\ge2$. Hence the two representatives satisfy the two tests for the cut and the term is annihilated. These calculations show why applying the congruence before removing the large $A$ multiplier would be unjustified.

\subsection{Returning to the source}
For fixed $s$, join the families over $h,\tau$ and adjoin $Z_e,Z_N$. The tests (E23) times $z$ are independent of $h,\tau$. Then meet over directions. This gives the required next space. Free the four auxiliary centres in succession in each of the two interpolations at lines 7867--7895. The first uses a common cut from all small integer sources, the second evaluates each affine map at $-1$. The first-position alternative of the line lemma applies to each short row since $K_{\rm sh}>N_e$. The first inclusion uses the same $K'$ for all the source centres and bounds the temporary source by a join with the two thresholds. In the second inclusion each evaluation uses the corresponding $Y_{s,h,\tau}$. For a fixed target the directed losses sum over the evaluations and then over the directions by modularity. Each row loses two orders per interpolation, leaving the old order $4(q-i-1)$ in every row. The distinguished numerator never moves. Temporary rational centres enter only the interpolation inclusions. The cost is charged at the original integer sources. The directed cost multiplier is at most
\begin{equation}
 2^{10}\rho\, K_{\rm dir}^g K_e^2 K_{\rm sh}^6 .
 \tag{E27}
\end{equation}
Write $B_g=K_eK_{\rm sh}^3$. For a fixed target, the first interpolation uses at most $B_g$ sources. In the second, each of at most $B_g$ evaluations uses the first comparison. This explains the square in (E27). In units of the current budget, ordinary cost is at most
\begin{equation}
 K_{\rm dir}^g\{2+B_g^2(2^{10}\rho+6)\}\le 2^{I_4}.
 \tag{E27a}
\end{equation}
Indeed $2+6B_g^2\le8B_g^2$, and $2^{10}\rho+8<2^{16}\rho$. This also pays (E27). This proves the induction in (E23a) and the charge in (E16). At $q$ the extra cap is redundant in the enlarged ring. The four auxiliary rows remain in place until specialization.

In particular the cost recursion of FLLT lines 7705--7717 uses $I_4$ at each step and the last bound at lines 8446--8451 uses that revised recursion. In the two substitutions it is essential to take the homogeneous part of each representation by old ideal factors. Each factor has degree $11\beta_e$, so removing $m$ factors subtracts exactly $11\beta_e m$ from the degree when the homogeneous piece is nonzero. This proves the multiplier comparisons without assuming the annihilator is an ideal. All four auxiliary centres are zero when the last cut is made. At most 67 iterations are used, so the valuation losses in lines 8126--8256 are covered by $2\cdot2^{600}-67\cdot2^{400}-2^{341}>2^{600}$.
\section{A different choice of integer slopes}
We replace the window estimate in FLLT \S9. A window here consists of the first $i$ digit profiles on an interval $(l,3l]$ with $1/2\le l\le3/2$. Work on their common filtration cone. An information point records the partition into the values of a random variable. Its squared norm is the entropy of that partition. We use the centered filtration of this partition, with the product and reduction of FLLT \S9. The point minimizing the cost of a lift is defined below. The parameter $\kappa$ prices the height in the minimizing lift comparison. The height $\mathcal H_c$ uses Lipschitz constant $c\Lambda$, where $\Lambda=JV^{16010}$. We continue to use their full-norm, price, pole-disc, reduction and independence results from S. The changes concern where we test these results, the boxes providing uniform residues, and the size of the error.

\subsection{Two choices of height}
Use the following rows, with Lipschitz constant $JV^\lambda$ in each window proof.
\begin{equation}
\begin{array}{c|rrrrr}
 &b'&\lambda&Q_0&a_0=2\lambda+Q_0&z=a_0+Q_0+10\\\hline
 \mathcal H_1&2&16010&16090&48110&64210\\
 \mathcal H_{c_{\max}}&16003&32026&10&64062&64082
\end{array}
\quad c_{\max}=V^{16016}.
\tag{E28}
\end{equation}
Put $q_0=3^{V^{b'}}$, $\kappa=J^{-1}V^{-a_0}$, $\theta=V^{-z}$, $\varepsilon=V^{-2z-20}$ and $\delta_0=V^{-2z-10}$. Write $\mathcal H$ for the selected height. For an integer random variable $S$ depending on finitely many sample coordinates, of magnitude at most $q_0^4$ with full norm on the stated window, we claim
\begin{equation}
 \mathcal H(S_i)\le4^i J V^{-Q_0}\qquad(0\le i\le n).
 \tag{E29}
\end{equation}
The starting point is zero. All integer inputs in the application have finite dependence. This permits the choice of fresh independent coordinates at each step. The profiles here involve varying primes and we specialize at 3 in the reduction argument. A full norm means that the squared norm equals the full mass of the indicated profiles. Fix one row of (E28) for the entire induction. Assume (E29) at $i<n$ for all admissible inputs of full $i$-digit norm. Start the step with $S$ of full $(i+1)$-digit norm. The assertion at $i$ will be used on a fresh variable.

\subsection{A supply of slopes}
An integer is $y$-smooth if its prime divisors are at most $y$. Define
\begin{equation}
 M=6z+2b'+100,\quad m_1=V^M,\quad A=V^{M+20},\quad y=V^{4z+b'} .
 \tag{E30}
\end{equation}
We need six test positions $0,3,a_1,a_2,T,\infty$, where $1\le a_j\le4A$, $a_j\equiv j\bmod 3$, and $3\mid T$ with $V^{1999999}\le T\le4V^{2000000}$. We construct a nonempty family of slopes in $[4,A]$ outside these positions. Each slope will have $y$-smooth distances to all five finite tests and at least $m_1$ other slopes with $V$-smooth distance to it.

First, more than $A/10$ integers $v\in[4,A]$ have both $v$ and $v-3$ $y$-smooth. Indeed, summing over primes gives
\begin{equation}
 \sum_{y<p\le A}\frac1p\le
 \log\frac{\log A}{\log y}+\frac{20}{\log y}<.43 .
 \tag{E31}
\end{equation}
To see the constants, write $\Lambda_0(r)=\log p$ on prime powers $p^k$ and zero elsewhere. The sum over $(h,2h]$ is at most $\log\binom{2h}h\le2h\log2$ by factorial valuations. Summing up to the next power of two gives $\sum_{r\le x}\Lambda_0(r)\le4x$. Replacing $\lfloor x/r\rfloor$ by $x/r$ in the identity with sum $\log(\lfloor x\rfloor!)$ therefore costs at most $4x$. Integral comparison for the factorial and $\sum_{p,k\ge2}\log p/p^k\le\sum_{h\ge2}\log h/(h(h-1))<4$ give
$|\sum_{p\le x}\log p/p-\log x|\le10$ for $x\ge2$. Partial summation gives (E31), since $(M+20)/(4z+b')<1.531$. For each prime each of $v,v-3$ excludes at most $A/p$ integers. This proves the count.

For $V\le P\le V^{210000}$ we have $\pi(P)\ge P/(4\log P)$. Indeed for $h=\lfloor P/2\rfloor$, the binomial coefficient $\binom{2h}h\ge4^h/(2h+1)$ divides the least common multiple of $1,\dots,2h$ by the prime-power valuation formula. Its logarithm is at most $\pi(P)\log P$. For $1\le k\le420000$ there are at least
\begin{equation}
 \left(\frac{P}{16 k\log P}\right)^k\quad\text{products of $k$ distinct primes in }(3,P].
 \tag{E32}
\end{equation}
This follows from the binomial lower bound for choosing $k$ of the primes. The loss $(16k\log P)^k$ is below $V^{.005}$. In fact at $\log V=6.9\cdot10^9$ the logarithm of $16\cdot420000\cdot210000\log V$ is less than 52, and $\log(Cx)/x$ decreases here for $C\ge1$.

For each good $v$ choose $a_j=v+c p_1p_2$ with distinct primes in $(3,\sqrt A]$ and $c\in\{1,2,3\}$ giving residue $j$. Products are recovered uniquely since the primes exceed 3. As $\sqrt A\le y$, these distances are $y$-smooth. There are more than $A V^{-.01}$ choices per $j$. Similarly take $T=v+c p_1\cdots p_{10}$ with distinct primes in $(3,V^{200000}]$ and residue zero. Discard values below $V^{1999999}$. More than $V^{2000000-.01}$ choices remain. Averaging over at most $(4A)^2\,4 V^{2000000}$ triples of tests fixes the tests with a set $S_0$ of at least $AV^{-.1}$ slopes. The five finite tests are distinct and no retained slope is one of them.

For every step $d'$ that is a product of $M+10$ distinct primes in $(3,V]$, partition $1,\ldots,A$ into progressions of step $d'$ and lengths at most $V$ by cutting each residue class into consecutive groups. There are at most $A/V+d'\le2A/V$ groups. The number of unordered pairs of $S_0$ in common groups is at least $|S_0|-2A/V\ge|S_0|/2$. Each distance is $h d'$ with $1\le h<V$. There are at least $V^{M+9}$ steps by (E32), and each pair is counted at most $V$ times since $h$ fixes $d'$. The resulting graph has more than $m_1|S_0|$ edges. Repeated deletion of vertices of degree less than $m_1$ cannot delete the entire graph. This proves the assertion.

\begin{plate}{Many slopes, few prime factors}{The two divisibility requirements in Section 5}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,6.7){One candidate and five finite tests};
\foreach \x/\v/\d/\r in {.8/0/18/{2\cdot3^2},3.3/3/15/{3\cdot5},5.8/7/11/{11},8.3/11/7/{7},14.4/30/12/{2^2\cdot3}}{
 \draw[pine!60,thick] (11.3,5.5) .. controls (11.3,3.12) and (\x,3.96) .. (\x,2.45);
 \fill[pine] (\x,2.45) circle (3pt);
 \node[below=5pt] at (\x,2.45){$\v$};
 \node at (\x,1.11){$\d$};
 \node at (\x,.38){$\r$};}
\fill[ochre] (11.3,5.5) circle (4pt);
\node[above=4pt,text=ochre] at (11.3,5.5){$u=18$};
\node[anchor=west] at (.4,5.55){$a_1=7,\ a_2=11,\ T=30$};
\node[anchor=west] at (.4,4.65){$|u-v|$ is 11-smooth for all five tests.};
\end{tikzpicture}
\plnote{An integer is $y$-smooth when all its prime factors are at most $y$. For this small example the tests satisfy the required residues modulo 3. The point at infinity has no finite difference to factor. The columns show each test, the distance, then its factorization.}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,6.2){A second, smaller smoothness threshold};
\foreach \i/\d in {0/2,1/3,2/4,3/5,4/6,5/7,6/8,7/9,8/10,9/11,10/12}{
 \pgfmathtruncatemacro{\v}{18+\d}
 \pgfmathtruncatemacro{\a}{(\d==7)||(\d==11)}
 \ifnum\a=1 \def\cl{ochre}\else\def\cl{pine}\fi
 \draw[draw=\cl,line width=1pt] (1+1.32*\i,1.43)--(1+1.32*\i,{1.43+.29*\d});
 \fill[\cl] (1+1.32*\i,{1.43+.29*\d}) circle (3pt);
 \node[above=4pt,text=\cl] at (1+1.32*\i,{1.43+.29*\d}){$\d$};
 \node at (1+1.32*\i,.92){$\v$};}
\node[anchor=west,text=pine] at (.7,5.25){prime factors at most 5};
\node[anchor=west,text=ochre] at (.7,4.5){distances 7 and 11 fail};
\end{tikzpicture}
\plnote{Here the label at the foot is a candidate $v$, and the height above it is $|v-18|$. Smoothness of that difference is only one test. For instance $30$ passes it but is itself a marked point, so it cannot be a neighbor.}
\caption{A finite illustration of the divisibility tests. The proof at (E30)--(E32) supplies the very different sizes and the number of simultaneous neighbors required for interpolation.}
\label{fig:slopes}\end{plate}

\subsection{Boxes with a short and a long side}
Let $I=3^i$. The following $B,C$ are local side lengths.
\begin{equation}
 h=V^{M+20+8z+130},\qquad
 B=TI\left\lfloor q_0^4/(TI)\right\rfloor,\qquad C=hB .
 \tag{E33}
\end{equation}
Here $q_0^4/2\le B\le q_0^4$ since $\log(TI)<V^2$, and $T/h\ge V^{8z+120}$. Use independent uniform integers $X_0\in[0,C)$ and $Y\in[0,B)$, jointly independent of $S$, and set $X=S+X_0$. At all integral slopes $v$, the pair $(X+vY,Y)$ has full norm on the windows of lengths $i+1,i$. Indeed $Y$ is uniform modulo $I$, and $(X_0+vY,Y)$ is independent of $S$. Apply the period rule and the full-norm sum rule of S, \texttt{DigitHeight/OneMoreDigit}, as in FLLT lines 5260--5273. The induction bound applies to $Y_i$.

At $0,3,a_1,a_2$ reduce $X+vY$ modulo $C$. At $T$ reduce $X+TY$ modulo $BT$, and at infinity use $Y$ modulo $B$. Each near residue is uniform jointly with $Y$ by conditioning on $Y$. At $T$ we have $T\mid C$, so $X$ is uniform modulo $T$, and $TY$ is independent and uniform on the multiples of $T$ modulo $BT$. Thus the far residue is uniform as well. The near overflows are at most $(4A+2)B$ and the far overflow at most $C+2B$. These are below the corresponding side divided by $(V^{2z+25})^4$, by (E33). This verifies the margin hypothesis of S, \texttt{Lift/Residue/BoxPair}, lines 36--54. Each information point is within distance $2/V^{2z+25}$ of the point for its residue.

Write $\alpha=(i+1)\log3,\ \gamma=i\log3,\ r_0^2=\alpha+\gamma$. Let $Z_v$ denote the six residues and $\mathcal I$ the centered information point. At any subset of the six positions take at most one test per position, of the following weight and value before the error allowance,
\begin{equation}
 h_v\mathcal I(Z_v),\qquad b_v=h_v\gamma+g_0(h_v),\qquad
 0\le h_v\le3l,\qquad
 g_0(h)=\int_l^{3l}\min(h,\mu)\,\frac{d\mu}{\mu}.
 \tag{E33a}
\end{equation}
The integral counts the extra digit in the window. In particular $g_0(l)=l\log3$. The logarithms of the side lengths are below $7V^{b'}$. Thus the rank-one conditions of FLLT lines 5284--5319 have radius at most $R=V^{\lceil b'/2\rceil+1}$ and error at most $\varepsilon$. Indeed their information heights are zero, their norms are at most $(9/2)\sqrt{7V^{b'}}$, and replacing a point by its residue changes the product by at most $9r_0/V^{2z+25}<\varepsilon$. This uses the untruncated condition and distance comparison of S, \texttt{Lift/Residue/OneDigit}, before specialization of the box sides.

\subsection{The cost at the poles}
At an evaluation slope let $\tau_v$ denote the limiting digit point and $x_v$ the actual point of the digit pair. Write $\mathrm{reduce}$ for the map to the limit over varying primes and a bar for reduction at 3. Full norm gives $\mathrm{reduce}(x_v)=\tau_v$ and $\|x_v\|=r_0$. In S, \texttt{Lift/Pencil/CheapestLifts}, lines 53--61, the cheapest lift $y_v$ minimizes over centered points $y$ the function
\begin{equation}
 y\longmapsto\kappa\mathcal H(y)
 +\tfrac12\mathfrak d(\tau_v,\mathrm{reduce}(y))^2 .
 \tag{E33b}
\end{equation}
Here $\mathfrak d$ is the cone distance. The reduction of $y_v$ need not equal $\tau_v$. Choose $u$ minimizing lift norm in the family just constructed. Select any $m_1$ neighbors $v$ given by that construction. Their norms are at least the norm at $u$ and at most $r_0$. This is a single list for all choices of light tests. The error $\varepsilon_0$ in FLLT's original selection is zero here.

Set $H_*=5V^{2000000}$ and
\begin{equation}
 D(R')=\left(\prod_{p\le R',\,p\ {\rm prime}}p\right)^{\lceil\log_2(2H_*)\rceil}.
 \tag{E34}
\end{equation}
Every $R'$-smooth distance between finite positions divides this integer. Use $d_u=D(V)$ times the product of the distances to the five finite tests. At a finite test use $D(y)$ times the product of its four distances to the other finite tests. At a neighbor use the product of all its distances to other finite points. Use $d_\infty=1$. The required differences thus divide each respective $d_v$, even if only some tests are marked. With the pole discs of radius $(4H_*d_v)^{-1}$ the negative log radii satisfy
\begin{equation}
 L_u\le V^2,\quad L_{\rm test}\le V^{4z+b'+1},\quad
 L_{\rm neighbor}\le m_1 V .
 \tag{E35}
\end{equation}
Indeed $\log D(R')\le R'\log R'\lceil\log_2(2H_*)\rceil$, and $\log(4H_*)<V/4$. For example, at a different finite point $w$ the required series is
\begin{equation}
 \frac{d_v X}{w-v}\sum_{k\ge0}\left(-\frac{d_w X}{w-v}\right)^k .
 \tag{E35a}
\end{equation}
Both quotients are integral, and the absolute sum at radius $r_w=(4H_*d_w)^{-1}$ is at most $2d_vr_w\le r_w/r_v$. At infinity the corresponding series is $d_vX^2/(1-vX)$, and for the pole at infinity near a finite $w$ it is $X(w+d_wX)$. Their bounds are $2d_vr_w^2$ and $(H_*+1)r_w$. This verifies the changed divisibilities in the pole-disc argument of FLLT lines 5320--5377.

Set $\tau=V^{-4z-b'-60}$. Mark the neighbors with $l\tau$ times their lifts, $1/2\le l\le3/2$. Then $m_1\tau^2=V^{-2z-20}$ and $m_1\tau=V^{2z+b'+40}$. The squared norms sum to at most $V^{-2z-17}$ on the neighbors and $V^{b'+4}$ on the tests. The sum of all norms is at most $V^{2z+b'+42}$. The error in the fibre height inequality is thus bounded by
\begin{equation}
\begin{aligned}
 E&=2\sum_v L_v\|a_v\|^2+2L_u\left(\sum_v\|a_v\|\right)^2\\
 &\le 2m_1 V\, V^{-2z-17}
       +2V^{4z+b'+1} V^{b'+4}+2V^2 V^{4z+2b'+84}\\
 &\le V^{4z+2b'+100}.
\end{aligned}\tag{E36}
\end{equation}
To obtain the first line, take approximating height witnesses $a'_v$ whose norms are at most $2\|a_v\|$, as in S, \texttt{Lift/Height/Lipschitz}, lines 252--255. Let $f'$ be their fibre at $u$ and $f$ the fibre of the original markings. At zero local sum, lines 311--316 charge
\begin{equation}
 \tfrac12\sum_v L_v\|a'_v\|^2+\tfrac12 L_u\|f'\|^2
 \le 2\sum_v L_v\|a_v\|^2+2L_u\left(\sum_v\|a_v\|\right)^2
 \tag{E36a}
\end{equation}
since $\|f'\|\le\sum_v\|a'_v\|$. By S, \texttt{ModP/ParabolicBundle/HNFiltration/Basic}, lines 199--201, the fibre distance $\mathfrak d(f,f')$ is at most $\sum_v\mathfrak d(a_v,a'_v)$. Thus the same Lipschitz allowance on the witnesses pays the change at the fibre. Taking the approximation error to zero gives $\mathcal H(f)\le\sum_v\mathcal H(a_v)+E$. It is important to retain the individual radii in this argument.

The common multiples in (E34) bound the cost of the heaviest tests independently of the number of neighbors. The largest sufficient exponent $6z+2b'+130-a_0$ from (E28) is $352566$. By (E19) we have $\log_V J\ge22.037\cdot15999=352569.963$, so $\kappa E<V^{-2z-20}$. The price inequality and mean filtration comparison at FLLT lines 5425--5505 therefore give one mean satisfying every choice of tests, with excess above its orbit degree bound $D_0$ at most
\begin{equation}
 \tfrac12m_1l(\tau r_0)^2+6\varepsilon+\kappa E+
 \frac{(6R)^2}{m_1l\tau}<\delta_0 .
 \tag{E37}
\end{equation}
The first and last terms are bounded by $V^{-2z-18}$ and $72V^{-2z-37}$. The mean retains the same product and distance comparisons since the neighbor list is fixed.

For clarity, let $\mathcal A$ be that list, $\mathcal T$ the selected tests, and $F$ the Harder--Narasimhan filtration obtained from both groups of markings. This filtration represents the degree functional of the markings. Before taking the mean, the degree comparison and the gradient inequality give
\begin{equation}
 l\tau\sum_{v\in\mathcal A}\|y_v\|^2+\sum_{v\in\mathcal T} b_v
 -D_0-\tfrac12 m_1l(\tau r_0)^2-6\varepsilon-\kappa E
 \le\|y_u\|\,\|F\|.
 \tag{E37a}
\end{equation}
Here $D_0$ is the orbit degree bound for the fixed pair of profiles. Use S, \texttt{Lift/Pencil/CheapestLifts}, lines 171--225, with $u$ outside the marked set. The mean $\Xi$ is formed from the neighbors alone by dividing their filtration by $m_1l\tau$. Since every $\|y_v\|\ge\|y_u\|$ on this list, the mean comparison charges the square of the sum of the test norms divided by $m_1l\tau$, the last term of (E37). This uses S, \texttt{ModP/ParabolicBundle/\allowbreak HNFiltration/Basic}, lines 535--589. It also explains why the mean preceding reduction is independent of $\mathcal T$.

\subsection{Why the changed positions survive reduction}
Write $t=l/(1+\theta)$, $d_0=D_0+\delta_0$, $d'=g_0(3t)$, with $g_0$ the gap weight of the digit extension. Let $g$ denote the product of the reduced mean with the constant point for the residue of $Y$. For every centered constant $o$ and each relevant fibre $f$ of the reduction of $\Xi$, the gradient comparison, the mean inequality and monotonicity of products under reduction give
\begin{equation}
 \langle f,\overline o\rangle\ge
 \min_{v\in\mathcal A}\langle\tau_v,\mathrm{reduce}(o)\rangle
   -\kappa\mathcal H(o).
 \tag{E37b}
\end{equation}
For the opposite information point of any finite variable, height is zero and the digit product on the right is bounded below by $-r_0^2$ (S, \texttt{Lift/DigitPoint/Basic}, line 200). Thus for a jointly uniform pair the two products with $f$ sum to at most $r_0^2$ by S, \texttt{Lift/Residue/Supermodular}, lines 39--65. The product with the reduction of $\mathcal I(Y\bmod B)$ is at least $g$ on each fibre. This gives at most $l(\alpha+\gamma-g)$ for each near local degree, using joint uniformity with $Y$. The test at infinity has value $3t\gamma+d'$. The finite tests $0,a_1,a_2$ have values at least $l\alpha$ and distinct residues. Thus S, \texttt{Lift/Pencil/Conditions}, lines 85--107, gives
\begin{equation}
 3t\gamma+d'+3l\alpha-d_0\le3tg+3l(\alpha+\gamma-g),
 \qquad 3(l-t)(g-\gamma)\le d_0-d' .
 \tag{E38}
\end{equation}
In particular there is no need to assume the lemma with literal representatives $0,1,2$ extends without change. For each of $0,3,T$, apply the same sum inequality with just that position and infinity. If $w$ denotes the fibre of the reduced mean at zero and $\phi(Z)$ its product with the reduced information point for $Z$, the local degree is at most $l\phi(Z_v)$ since all three positions reduce to zero. It follows from (E38) that
\begin{equation}
 l(\alpha-\phi(Z_v))\le d_0-d'+3t(g-\gamma)
 \le\frac{l(d_0-d')}{l-t},\qquad
 \alpha-\phi(Z_v)\le V^{2-z}.
 \tag{E39}
\end{equation}
Indeed $D_0\le d'+3t(i+1)\theta^2$ by the profile estimate in S, \texttt{Lift/Residue/OneDigit}, lines 121--155. Divide by $l-t=t\theta$ and use $t\ge1/4$. The error is at most $3(i+1)\theta+4\delta_0/\theta\le V^{2-z}$.

For the residue calculation put
\begin{equation}
 \mathcal L(s,d')=\{(x,y)\in\mathbb Z^2:d'\mid x+sy,\ I\mid y\}.
 \tag{E40}
\end{equation}
The intersection of $\mathcal L(T,BT)$ and $\mathcal L(0,C)$ contains $(C,-C/T),(0,B)$. The cosets of their span are uniform for $(X,Y)$. Conditional on $S$, reduce first in $x$, then in $y$ to see that the rectangle covers each coset once. Their lattice sum is $\mathcal L(0,TI)$ since $TI$ divides $C$ and $BT$ and the two shear vectors $(-TI,I),(0,I)$ supply the missing multiples. Next the intersection of $\mathcal L(3,C)$ and $\mathcal L(0,TI)$ contains $(C,0),(-3B,B)$. Reduce in $y,x$ for the same uniformity. Their sum is $\mathcal L(0,3I)$ since $3\mid T$.

In both steps the span has index $CB$ and the projected classes modulo the intersection are uniform. The two intersection indices are $CB$ and $CTI/3$, by multiplying the individual indices and dividing by the sum index. Thus the multiplicities are $1$ and $3B/(TI)$. No divisibility between $C$ and $BT$ has been used.

Write $\psi(L)=\phi((X,Y)\bmod L)$. The bound for every opposite information point in (E37b) and uniformity modulo the intersection are exactly the hypotheses of the general inequality in S, \texttt{Lift/Residue/Supermodular}, lines 70--90. For either pair it yields
\begin{equation}
 r_0^2-\psi(L+L')\le (r_0^2-\psi(L))+(r_0^2-\psi(L')) .
 \tag{E40a}
\end{equation}
For $L=\mathcal L(v,d)$ with $(v,d)=(0,C),(T,BT),(3,C)$ the class map to $(x+vy\bmod d,y\bmod I)$ is onto, by choosing $y$ and then $x$. Hence its two components are independently uniform. Splitting their information points as in lines 219--232 gives $\psi(L)\ge\phi(Z_v)+\phi(Y\bmod I)$. The retained $Y$-coordinate contributes at least $\gamma$ to the product in (E37b) with $o=Y_i$, whose reduction is $\overline{\mathcal I(Y\bmod I)}$ by the period rule. Each starting deficit is therefore at most $\kappa\mathcal H(Y_i)+V^{2-z}$. Apply (E40a) twice. For $Z_*=(X\bmod3I,Y\bmod I)$ we obtain
\begin{equation}
 \phi(Z_*)\ge r_0^2-3\kappa\mathcal H(Y_i)-3V^{2-z}.
 \tag{E41}
\end{equation}
The mean distance comparison with zero gives a fixed neighbor with $\|y_v\|\ge\|w\|$. The final class has $3I^2$ equally likely values, so its squared information norm is $r_0^2$. With $d_v'=\mathfrak d(x_v,y_v)$ we obtain
\begin{equation}
 \begin{aligned}
 2\phi(Z_*)&\le\|w\|^2+r_0^2\le\|y_v\|^2+r_0^2,\\
 (d_v')^2+2\kappa\mathcal H(y_v)&\le r_0^2-\|y_v\|^2
 \le 6\kappa\mathcal H(Y_i)+6V^{2-z}.
 \end{aligned}\tag{E41a}
\end{equation}
The first inequality in the second line follows from $\|y_v\|^2\le\langle x_v,y_v\rangle-\kappa\mathcal H(y_v)$ by the gradient property and exact reduction of $x_v$ (S, \texttt{Lift/Pencil/CheapestLifts}, lines 94--103). Now $\mathcal H(x_v)\le\mathcal H(y_v)+JV^\lambda d_v'$. Use $2ab\le a^2+b^2$ with $a=d_v'$, $b=\kappa JV^\lambda$ to obtain
\begin{equation}
 2\kappa\mathcal H(x_v)
 \le6\kappa\mathcal H(Y_i)+6V^{2-z}+(\kappa JV^\lambda)^2 .
 \tag{E42}
\end{equation}
The last square is $V^{-a_0-Q_0}$ and $2-z=-a_0-Q_0-8$. Removing the independent pair $(X_0+vY,Y)$ by the projection argument of FLLT lines 5604--5615 gives
$\mathcal H(S_{i+1})\le3\mathcal H(Y_i)+JV^{-Q_0}$. This proves (E29).

\subsection{Use in the two subsequent pencil arguments}
Apply the band conversion at lines 5620--5651 separately at the two prices. The added independent noise is bounded by $9^n$, so $|S|\le q_0^4$. The factor $4\cdot4^n V^{1/5}$ is below $V^2$ by (E17)--(E19). Digit-uniform here means full joint norm for the first $n$ digits of each entry on $(1/2,3/2]$ with constant weight one. A band uses weight $t$ there with measure $dt/t$, so the squared norm for one digit is one. Take a digit-uniform tuple of at most $V^{1/5}$ integer variables of finite coordinate dependence. For each variable use a nonnegative combination of band prefixes with total coefficient at most one. For these points this gives
\begin{equation}
\begin{array}{ll}
 \mathcal H_1\le JV^{-16088} &\text{for log input at most }V^2,\\
 \mathcal H_{c_{\max}}\le JV^{-8} &\text{for log input at most }V^{16003}.
\end{array}\tag{E43}
\end{equation}
For small inputs with coefficient bound $U$ the old estimate $JV^{-88}$ follows from the first line. Restrict the first line of FLLT's table and the corresponding excess estimate to small inputs. The general fraction argument uses large coefficients only at the initial integer markings, lines 6020--6042. Only the weight $A$ is then read. The second line of (E43) gives the required height at $c_{\max}$, below $JV^{-6}$. Monotonicity covers the lower prices. Thereafter use the pencil induction, whose tail estimates are independent of input sizes. The specified numerator at integer markings uses $X+(1-j')V_1,V_1$ of log size below $V^2$. The constant points $\omega$, the weight averages and the $Y_0$ in the two comparisons use the original small tuple or small independent coefficients. The large weights of the second excess alternative apply only to these small inputs. Thus the transfer to \S10 uses the old height and norm bounds.

\subsection{The price increments in the two pencils}
Write $P_z$ for the divisor pairing of S, \texttt{DigitHeight/DivisorPairing}, and $\nu_z=\log|z|$ for $z\ne0$. We use the following conventions of FLLT \S9,
\begin{equation}
 \begin{aligned}
 E_z(x,y)&=P_z(x,y)-\nu_z\langle x,y\rangle,&
 h_{c,z}(x,y)&=\mathcal H_c(x)-E_z(x,y),\\
 \operatorname{def}_z(x,y)&=\tfrac12\nu_z(\|x\|^2+\|y\|^2)-P_z(x,y),&
 \mathcal C_\eta(x)&=h_{1,b_*}(x,\eta)+J\|x\|.
 \end{aligned}\tag{E43a}
\end{equation}
The excess $E_z$ and the defect are nonnegative. The cost $\mathcal C_0$ is the ordinary cost. Only the following two ranges of the \emph{second} argument $\omega$ are needed for the excess estimate. The underlying integers have log magnitude at most $V^2$ in both ranges. The norm bound for prefix weight at most $B_*$ is $B_*\sqrt{nV^{1/5}}$ by the profile formula.
\begin{equation}
 \begin{array}{c|ccc}
 B_*&\nu_z\ \text{at most}&\|\omega\|\ \text{at most}&
     \mathcal H_1(\omega)\ \text{at most}\\ \hline
 1&UJ&V&JV^{-16088}\\
 U&256J&V^{16001}&JV^{-88}
 \end{array}\tag{E43b}
\end{equation}
In both rows $2\nu_z\|\omega\|\le\Lambda/5$. Apply S, \texttt{DigitHeight/DivisorPairing}, lines 183--185, at $\Lambda/5$ and use monotonicity. For arbitrary $y$,
\begin{equation}
 E_z(y,\omega)\le\mathcal H_{1/5}(y)
  +\sqrt{2\nu_z\mathcal H_{1/5}(\omega)}\,\|y\|
 \le\mathcal H_{1/5}(y)+JV^{-42}\|y\|.
 \tag{E43c}
\end{equation}
The square roots are at most $\sqrt{2}JV^{-44}$ and $\sqrt{512}JV^{-44}$ respectively. In particular $J\|y\|/2\le\mathcal C_\eta(y)\le\mathcal C_0(y)$ for $\eta$ in the second row with $z=b_*$.

A pencil here is the family formed by moving a single rational coordinate and measuring height at several integer values and at infinity. Keep $\Lambda=JV^{16010}$, the tolerance $\Theta=JV^{-6}$ and both truncation radii in FLLT lines 5693--5703. In this subsection $K$ counts the finite markings. Use
\begin{equation}
 c_{\rm inc}=V^{16015},\quad G_0=c_{\rm inc}\Lambda=JV^{32025},
 \quad K=\begin{cases}V^{16020}&\text{specified numerator},\\
 V^{32020}&\text{general fraction}.\end{cases}
 \tag{E44}
\end{equation}
We give the comparisons explicitly because a cost proportional to $c_{\max}$ on the second line of (E43) would be too large. That line was proved directly at $c_{\max}\Lambda=JV^{32026}$. For a small input, use monotonicity and $\mathcal H_c\le c\mathcal H_1$ for $c\ge1$.

The sum of the norms of the markings is at most $2KV$ in the first case and $3KV$ in the second. The respective upper bounds on $\nu_a+\nu_Q$ in FLLT are $UJ$ and $128J$, where the two $\nu$'s are the denominator costs. At lines 5745--5778 the necessary Lipschitz allowance satisfies
\begin{equation}
 12(\nu_a+\nu_Q+K)\sum_v\|z_v\|
 \le\begin{cases}48JV^{32021},\\4644JV^{32021}\end{cases}
 <G_0 .
 \tag{E45}
\end{equation}
Indeed the approximating witnesses have norms at most twice the corresponding marking norms. Use the bound twice the sum for both lists in S, \texttt{DigitHeight/FarPencilLaw}, lines 118--121, before the truncation of lines 175--205. For truncation radius $R$ the polynomial error $47(K+1)^4R^2$ is below $V^{161000}$. The tail is at most $8JV^{32026+32020+16000}\exp(-V)$. Their sum is below $\Theta$ by $J>V^{200000}$ and $\exp V>V^{200000}$.

Here is the cancellation. In the hypotheses of FLLT lines 5696--5728 take $(t,Q)=1$, $2|t|\le Q$, $a\mid Q^m$ for some $m$, with $Q,a>0$. The finite markings are $z_j=\xi_{-jQ}$ and $z_\infty=\omega$. Assume the fibre $Kx$ with $x=\xi_t\dot+K^{-1}\omega$, where the dot denotes addition in the common profile. Set $N_1=(\|x\|^2+\|\xi_t\|^2)/2$ and $\delta_1=\operatorname{def}_{t+Q}(x,\xi_{-Q})$. Expanding on that profile gives
\begin{equation}
 \sum_v\langle z_v,\omega\rangle=K\langle x,\omega\rangle,\qquad
 KN_1=K\|x\|^2-\langle x,\omega\rangle+\|\omega\|^2/(2K).
 \tag{E45a}
\end{equation}
Each finite pairing plus its defect equals $\nu_{t+jQ}N_1\le(\nu_Q+K)N_1$. Keep the first defect and use nonnegativity for the others. In the correction $\mathcal P$ of S, \texttt{DigitHeight/FarPencilLaw}, lines 60--64, this gives
\begin{equation}
 \begin{aligned}
 \mathcal P&\le P_{aQ}(Kx,\omega)-\sum_vP_a(z_v,\omega)
        +K^2(\nu_Q+K)N_1-K\delta_1-\nu_QK^2\|x\|^2\\
 &=K\left(E_{aQ}(x,\omega)-\delta_1+
       \frac{\nu_Q\|\omega\|^2}{2K}+K^2N_1\right)-\sum_v E_a(z_v,\omega).
 \end{aligned}\tag{E45b}
\end{equation}
Homogeneity in the first argument pulls out $K$. Insert $\nu_{aQ}=\nu_a+\nu_Q$. The $\nu_a$ terms cancel by the first identity in (E45a) and the remaining $\nu_Q$ terms by the second, except for $\nu_Q\|\omega\|^2/2$. No multiplicative additivity of $P$ is needed.

After division by $K$ the first correction in FLLT lines 5797--5808 is $\nu_Q\|\omega\|^2/(2K)$, at most $JV^{-18}/2$ or $64JV^{-18}$. The second is at most $9K^2V^2$ by the norm bound $3V$. Together they cost less than $\Theta/2$. Infinity contributes at most $JV^{16016-16088}/K$ or $JV^{16016-88-32020}$. These charges together with $\Theta/K$ are below $\Theta/2$. Consequently for $1\le c$, $c+c_{\rm inc}\le c_{\max}$, the priced height inequality of FLLT lines 5732--5778 with (E45) gives
\begin{equation}
 \max_{1\le j\le K}h_{c+c_{\rm inc},a}(z_j,\omega)\le b_0
 \quad\Longrightarrow\quad h_{c,aQ}(x,\omega)+\delta_1\le b_0+\Theta .
 \tag{E45c}
\end{equation}
Here the excess correction in (E45b) combines with the finite heights, and $E_a(\omega,\omega)\ge0$ allows the full height at infinity as an upper bound. The radii $V^5,V^{16005}$ cover the tail threshold $2B_*(2^{18}nV^{1/5}+5+2V)$ in the two cases. The respective exponents of $V$ in $K^4R^2$ are $64090$ and $160090$.

In the general fraction argument the initial integer inputs have log magnitude at most $3U+L_h^5U(\log K+2)<V^{16003}$. The coefficient of the weight used there is one and the denominator correction is zero. Thus the $JV^{-8}$ in (E43) suffices. Write $s=\lceil\log_2(8J)\rceil$, $d_j=25+\lambda_2(n)+\lambda_2(j)$. By (E19), $s+3\le2^{25}nj$ and by (E17),
\begin{equation}
 (s+3)^n\le2^{nd_j}<2^{.003nj}<V^{.1},\qquad
 L_h^5=2^{5j}<V^{.1},\qquad \log V<V^{.1}.
 \tag{E45d}
\end{equation}
The second comparison uses $n>2000$ and the last uses $\log_2V>10^{10}$. These bounds also justify the integer input estimate above. At step $I$ the height with the accumulated denominator is at most $(I+1)\Theta$ whenever $c\ge1$ and $c+I c_{\rm inc}\le c_{\max}$. This follows by (E45c) with the nonnegative defect omitted, from the initial case $I=0$. For the list in FLLT lines 5916--5928 move $(l_0b_*)^{-1}$ last, so the product of earlier denominators divides a power of the next at every step. The finite norms are bounded by $V+(s+2)V^{16001}/K<2V$ and $5+(s+2)c_{\rm inc}<c_{\max}$. At lines 6083--6086 the last error is at most
\begin{equation}
 (s+4)JV^{-6}+4(s+2)JV^{-9}<J/8 .
 \tag{E46}
\end{equation}
Here the translation term is $4\Lambda(s+2)V^{16001}/K$. The small constant-coefficient point in FLLT lines 6065--6085 costs at most $5nJV^{-16088}$. Its local sum costs at most $128JV^{16001}\le\Lambda$, so the height comparison from price 5 to 3 has the required allowance.

For the specified numerator $M_i=\Delta^{g_{\beta_i}}$ use $Q_i=b_*^{R_i^*}$ with $R_i^*=e\beta_i$. Put $D_i=\log Q_i$, $z=Q_i+M_i$. On the tuple $(Q_iX_v+(Q_i+u)V_v,V_v)$ let $\xi_u$ read the first digit of the first entry. Write $X=\xi_{M_i}$ and $Y_0=\xi_{-Q_i}$. The second entry gives the small $\omega$ in the first row of (E43b). In (E45c) take $a=c=1$ and $b_0=\Theta$. By (E43c), $h_{1,Q_i}(x,\omega)\ge-JV^{-42}\|x\|\ge-\Theta$, since $\|x\|\le2V$. Thus the defect is at most $3\Theta$. Removing the $K^{-1}\omega$ term costs at most $(UJ+1)2V^2/K\le4JV^{-18}$ by S, \texttt{FractionHeight/OneStep}, lines 38--44. We obtain
\begin{equation}
 \operatorname{def}_z(X,Y_0)\le4JV^{-6},\qquad
 D_i-1\le\nu_z\le D_i+1\le UJ,\qquad (z,b_*)=1 .
 \tag{E46a}
\end{equation}
Indeed $2|M_i|\le Q_i$, $M_i$ is odd and $R_i^*\le U/4$. Factoring out $Q_i$ from the first coordinate at $-Q_i$ leaves $X_v$ for the digit calculation. It is $Y_0$ that satisfies the first row of (E43b). We do not apply that row to $X$.

\begin{plate}{The arithmetic of a change of centre}{One term of the pencil argument at a different finite point}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,6.3){A pole at $v$ and a series at $w$};
\draw[ink,->] (.35,2.85)--(15,2.85);
\fill[mist] (11,2.85) circle (2.05);
\draw[guide] (8.95,2.85)--(13.05,2.85);
\draw[pine,dashed] (11,2.85) circle (2.05);
\draw[ochre,thick,dashed] (2,1.65)--(2,4.05);
\fill[ochre] (2,2.85) circle (3pt);
\fill[pine] (11,2.85) circle (3pt);
\draw[plotline,->] (11,2.85)--(12.45,4.3);
\node[above left=4pt] at (11.72,3.6){$d_wX$};
\draw[ink!65,<->] (2,5.49)--(11,5.49) node[midway,fill=white] {$|w-v|$};
\node[below=6pt] at (11,2.85){$w$};
\node[below=3pt] at (2,1.6){$v$};
\node at (5.4,1.55){$|d_wX|\le1/(4H_*)$};
\node at (11,.3){$|X|\le r_w$};
\end{tikzpicture}
\plnote{The closest obstacle to the expansion is the pole. Distinct integers are at least a unit apart. The choice $r_w=(4H_*d_w)^{-1}$ makes the geometric series converge throughout the disc, drawn enlarged.}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,6.15){An integral coefficient at every power};
\node at (7.6,4.98){$\displaystyle\frac{d_vX}{w-v}\left[1-\frac{d_wX}{w-v}+\left(\frac{d_wX}{w-v}\right)^2-\cdots\right]$};
\foreach \i/\l/\val in {0/1/3,1/2/-12,2/3/48,3/4/-192,4/5/768}{
 \pgfmathsetmacro{\a}{1.55+3.05*\i}
 \node[text=pine] at (\a,3.42){$X^{\l}$};
 \draw[guide,->] (\a,2.94)--(\a,2.24);
 \node[font=\large] at (\a,1.7){$\val$};}
\node at (7.65,.51){$w-v=5,\qquad d_v=15,\qquad d_w=20$};
\end{tikzpicture}
\plnote{The difference divides both assigned integers. The first quotient is $3$ and the successive ratio of coefficients is $-4$ in this example. The disc estimate bounds the sum of absolute values by $2d_vr_w$ in the general case.}
\caption{Two uses of the same local coordinate in (E35a). Divisibility controls the denominators, and the radius controls the absolute value. The example illustrates one pair of positions.}
\label{fig:pole}\end{plate}

\subsection{The shared filtration and the two cuts}
We give the transfer from the modified height estimates to the original cut. This step is used in all three rows of Theorem~\ref{thm}. The structural inputs are those of FLLT lines 5889--6481, in particular the comparisons for a modular valuation, and the general results of S indicated below.

\heading{One collection of variables}
Let $\mathsf G=(X_v,V_v)_v$ be the fixed tuple of small representatives in FLLT. For $0\le k_v\le U/4$ write $\eta(k)$ for the full bands of the $V_v$ with weights $k_v$, giving the $X_v$ weight zero. Take the first $u$ digits of $b_*^aX_v+M V_v$ with $1\le u\le n$, integral $0\le a\le k_v$ and $|M|\le b_*^a\exp J$. Call this point $\xi$. For $|l|\le2^{201}$ put $\lambda(j)=2nd_j+320$, $A_*=2^{\lambda(j)}J$. We first verify
\begin{equation}
                  \mathcal C_{\eta(k)}(\xi+l)\le A_* .
                  \tag{L1}
\end{equation}

In the two interpolations of FLLT lines 5910--6086 the polynomial formulas can differ. The tuple and the independent random coefficients must agree. This gives the same endpoint $s_*$ and weight $\omega$ in (E46). Put $m=2^{s+1}$, $p_2=b_*2^m$, $p_3=b_*3^m$ and $p''=b_*6^m$. For coprime $v,v'$ and arbitrary positive $u'$ the exact identity of S, \texttt{DigitHeight/DivisorPairing}, lines 104--124, is
\begin{equation}
 E_{u'v}+E_{u'v'}=E_{u'}+E_{u'vv'} .
 \tag{L2}
\end{equation}
At each prime the two multisets of local orders coincide. Use $u'=b_*$, $v=2^m$, $v'=3^m$. In particular $b_*$ may be even. Since $\nu_{p''}\le256J$, (E43c) gives $h_{3,p''}(s_*,\omega)>-J/8$ using $\|s_*\|\le V$. Subtract this height from the two in (E46) to get $h_{3,b_*}(s_*,\omega)<J/2$.

Let $\eta'$ be the enlarged weight of FLLT lines 6103--6107. The local sum $\mathcal L=P_{b_*}(\,\cdot\,,\eta')$ costs at most $2JV^{16001}\le\Lambda$. The coefficient noise is independent of $\mathsf G$. Permutations fixing $\mathsf G$ preserve $\mathcal L$ and the noise information point has nonnegative $\mathcal L$ by independence and nonnegative excess. The shear giving $\xi$ retains $V_v$ and has full norm. Thus, with $\mathcal H^{\mathcal L}$ denoting the height modified by this local sum, independent projection gives
\begin{equation}
 \mathcal H_1(\xi)-\mathcal L(\xi)
 \le\mathcal H^{\mathcal L}_2(\xi)
 \le\mathcal H^{\mathcal L}_2(s_*)
 \le\mathcal H_3(s_*)-\mathcal L(s_*).
 \tag{L3}
\end{equation}
Apply S, \texttt{Lift/Height/DigitPoints}, lines 48--54. The modified lattice and projection argument are in \texttt{FractionHeight/Main}, lines 129--174. Each outside comparison changes the Lipschitz constant by at most $\Lambda$.

The coefficient shift has $\langle s_*,\omega\rangle\ge0$ and $\langle\xi,\eta(k)\rangle=0$ by the retained coordinates. Replacing $\omega$ by $\eta'$ at $s_*$ costs at most $2Jn^3n_1$ since both norms in the product estimate are at most $n\sqrt{nn_1}$. Replacing $\eta'$ by $\eta(k)$ at $\xi$ costs at most $4Jw_fn v_0$ since the weight change has norm at most $v_0\sqrt{2w_fn}$ and $\|\xi\|\le\sqrt n$. Translation leaves the excess unchanged and charges at most $J|l|$ in norm. The total in units of $J$ is at most
\begin{equation}
 \tfrac12+2n^3n_1+4w_f n v_0+\sqrt n+2^{201}<2^{\lambda(j)} .
 \tag{L4}
\end{equation}
Indeed $n_1\le(s+3)^n+2w_f\le2^{nd_j+1}$, $v_0=1+n+3n(s+1)\le2^{28}n^2j$. Use $w_f<2^{44}$ and $n<2^{24}$ to bound the two middle products by $2^{nd_j+74}$ and $2^{146+\lambda_2(j)}$. This proves (L1).

\heading{The cost of a meet}
Write $I=T\wedge T'$, $O=T\vee T'$ and $\mathfrak g f=f(T)+f(T')-f(I)-f(O)$. Take $\eta=\eta(k)$, $(z,b_*)=1$ and $\xi'$ from the first row of (E43b), allowing zero. The sum $\mathcal B=P_{b_*}(\,\cdot\,,\eta)+P_z(\,\cdot\,,\xi')$ has disjoint prime supports and costs at most $2JV^{16001}+UJV<\Lambda/5$. The height comparison in S, \texttt{Lift/Height/Lipschitz}, as used in \texttt{FiltrationLiouville/Main}, lines 144--194, gives
\begin{equation}
 \mathcal H_1(I)+\mathcal H_{1/5}(O)+\mathfrak g\mathcal B
 \le\mathcal H_{9/5}(T)+\mathcal H_{9/5}(T').
 \tag{L5}
\end{equation}
By concavity $\mathcal H_{9/5}\le2\mathcal H_1-\mathcal H_{1/5}$. Write $E(y)=E_{b_*}(y,\eta)$. Substitute $\mathcal H_{1/5}(y)\ge E(y)-J\|y\|/2$ for $T,T',O$. Expanding $\mathfrak g\mathcal B$ cancels $E(O)$, leaving $-E(I)$ and two copies each of $E(T),E(T')$ to subtract from the two costs. The norm charge is bounded by
$J(\|I\|+\|O\|/2+\|T\|/2+\|T'\|/2)\le2J(\|T\|+\|T'\|)$.
Consequently
\begin{equation}
 \mathcal C_\eta(I)+\mathfrak g P_z(\,\cdot\,,\xi')
       +\nu_{b_*}\mathfrak g\langle\,\cdot\,,\eta\rangle
 \le 2(\mathcal C_\eta(T)+\mathcal C_\eta(T')).
 \tag{L6}
\end{equation}
With zero local sum and equal prices, either operation costs at most the sum of the ordinary costs. For a residual meet use $z=1,\xi'=0$ in (L6). For this meet the centre stays fixed. The order steps, weight steps and $\eta(k)$ lie in a single distributive sublattice at the retained stages by the common reduction below and S, \texttt{FiltrationLiouville/ModPrimes}, on product filtrations. In that splitting $I\dot+O=T\dot+T'$, and the inner product with $\eta(k)$ is additive there. Passing to the limit gives \emph{zero} gap for this inner product. No such cancellation is assumed between different centres. For instance, let $A,B,W$ be three distinct lines in a plane. For $f(U)=\dim(U\cap W)$ one has $f(A)+f(B)-f(A\cap B)-f(A+B)=-1$. The common splitting in the source calculation is essential. A balanced tree of at most $2w+1<2^{46}$ inputs costs at most $4^{46}A_*$. For the ordinary threshold averages the weights sum to one, so (E43) and the norm bound $\sqrt n$ cover the leaves. The original allowance $2^{118}A_*$ suffices. Joining $2^{G_i}$ sources and two weight families and combining at most $8w_f$ graphs with two further thresholds costs at most $2^{G_i+260}A_*$.

\heading{Common reduction}
The independent coefficients removed in (L3) have served their purpose. In the next construction use \emph{one} uniform noise vector at each stage of depth $l'\ge n$ and project it modulo $p^n$. Conditional on $\mathsf G$, translation preserves uniformity. Use this same translated tuple for every shear. The determinant $b_*^a$ is a unit at the retained primes. S, \texttt{JetDuality/Main}, lines 70--97, and \texttt{FiltrationLiouville/ReductionWithNoise}, lines 96--200, give the common reduction for finite lists, including shifts, meets and joins, with convergence of the relative values. Within one shear the steps split in a common basis. Across different shears only modularity is needed. Apply each probability comparison at fixed column indices and then take the union over choices. Strict bounds for the finitely many tests hold on a common set of stages for that list.

For normalized value $\operatorname{val}$ the directed and quadratic measurements used below have the following finite-stage formulas. Put $r(A,B)=\operatorname{val}(A)-\operatorname{val}(A\wedge B)$. Then
\begin{equation}
 d(T,Y)=\int r(T_t,Y_t)\,dt,\qquad
 \mathfrak d(A,B)^2=2\int_{u>v}r(A_u,B_v)\,du\,dv\quad(A\ge B).
 \tag{L7}
\end{equation}
The directed value adds on ordered intervals. We need a quadratic estimate which charges tails only on $X,Y_0$ from (E46a). Suppose $Z\le X+a$, $Z\wedge(Y_0+a+b)\le Z\wedge K'$ for a constant $a$ and $b\ge0$. Let $\tau_R$ measure distance to truncation at $\pm R$. Then
\begin{equation}
 \mathfrak d(Z,Z\wedge K')^2
 \le6R\,d(Z,K')+3\tau_R(X)^2+3\tau_R(Y_0)^2 .
 \tag{L8}
\end{equation}
To see this, translate by $-a$ and write $A=Z-a$, $B=(Z\wedge K')-a$. Then $A\le X$ and $A\wedge Y_0\le B$. Insert $A'=B\vee(A\wedge R)$ and $B'=A'\wedge(B\vee(-R))$ in the ordered chain $A\ge A'\ge B'\ge B$. In (L7) the top piece is confined to $u>v>R$ with integrand bounded by $\operatorname{val}(X_u)$. The bottom piece has $-R\ge u>v$ with integrand at most $1-\operatorname{val}((Y_0)_v)$ by modularity. Their squared distances are bounded by the corresponding squared tails. In the middle, for $f(t)=\operatorname{val}(A_t)-\operatorname{val}(B_t)$, the integrand on $R\ge u>v>-R$ is bounded by both $f(u)$ and $f(v)$. Averaging these bounds and integrating gives $2R\int_{-R}^R f(t)\,dt\le2R\,d(Z,K')$. The triangle inequality and Cauchy--Schwarz give (L8). In taking limits first enforce the orders by replacing $Z$ by $\widetilde Z=Z\wedge(X+a)$ and the smaller step by $\widetilde Z\wedge(K'\vee(\widetilde Z\wedge(Y_0+a+b)))$. Their limits are unchanged, and the ordered relative value is the difference of means.

\heading{The two successive comparisons}
For $i=e,f$ take (E46a) at the distinguished position $v_*$. Let $Y_v$ denote the full band of $V_v$, with corner shifts $A_v,B_v$ as in FLLT lines 6215--6232. In this paragraph $\omega$ denotes the vector of cut weights, $0\le\omega_v\le1$, $s_\omega=\sum_v\omega_v\ge1$. Set $N=\rho/2^{30}$, $k=R_i^*\omega$, $\zeta=\eta(\omega/s_\omega)$, so $\eta=\eta(k)=s_\omega R_i^*\zeta$. Write
\begin{equation}
 \mathcal W=\bigwedge_v(Y_v-B_v/\rho),\qquad
 Z_c=\zeta-\frac{\sum_v\omega_v B_v+c}{s_\omega\rho},\qquad
 a=-A_{v_*}/\rho .
 \tag{L9}
\end{equation}
The minimum of the shifted weights is at most their weighted average in the common splitting, so $\mathcal W\le Z_0$. A source $T$ imposes the window and the actual numerator at order zero. Thus $T\le\mathcal W$ and $T\le X+a$. For a family $Y\le\mathcal W$ and $0\le\gamma$, $\gamma+2\le h'\le N$ form
\begin{equation}
 Y'=(Y\vee Z_N)\wedge\mathcal W,\qquad
 K'=(Y'\wedge Z_\gamma)\vee(Y'\wedge(Y_0+a+h'/\rho)).
 \tag{L10}
\end{equation}
Indeed the zero-centre condition is $Y_0+a+h'/\rho$ inside the window. We have $Y\le Y'$, $(T\vee Y')\wedge Z_N\le Y'$ and $K'\le Y'$. Put $Z=T\wedge Y'$, $d_0=d(T,Y')$, $d_*=d(Z,K')$. Let $E_1\ge J$ dominate $\mathcal C_\eta(T),\mathcal C_0(Y'),\mathcal C_0(K')$.

For the inner product with $\zeta$, the gap on $A,B$ is at least $-u\,d(A,B)$ when $A\le\zeta+l$ and $(A\vee B)\wedge(\zeta+l-u)\le B$, $u\ge0$ (S, \texttt{FiltrationLiouville/Main}, lines 212--251). Take $\zeta+l=Z_0$. Use $u=N/(s_\omega\rho)$ for $T,Y'$ and $\gamma/(s_\omega\rho)$ for $Z,K'$, since $Z\vee K'\le Y'$. Multiplication by $s_\omega R_i^*\nu_{b_*}=s_\omega D_i$ gives the two weight losses. Apply (L6) first with $(1,0)$ and then with $(z,Y_0)$, writing $\mathfrak g$ for the latter gap. We obtain
\begin{equation}
 \begin{aligned}
 \mathcal C_\eta(Z)&\le4E_1+ND_i d_0/\rho,\\
 \mathcal C_\eta(Z\wedge K')+\mathfrak gP_z(\,\cdot\,,Y_0)
 &\le2\mathcal C_\eta(Z)+2E_1+\gamma D_i d_*/\rho .
 \end{aligned}\tag{L11}
\end{equation}
The pairing comparison in S, \texttt{Foundations/Filtration/QuotientVolume}, lines 124--130, uses $Z\le X+a$, $Z\vee K'\le Y'$ and $Y'\wedge(Y_0+a+h'/\rho)\le K'$. Keeping the defect in this order gives
\begin{equation}
 \frac{h'\nu_z}{\rho}d_*\le\mathfrak gP_z(\,\cdot\,,Y_0)
   + E_z(Y',Y_0)
   +\mathfrak d(Z,Z\wedge K')\sqrt{2\nu_z\operatorname{def}_z(X,Y_0)} .
 \tag{L12}
\end{equation}
The excess is at most $E_1$ by (E43c). The two one-digit points have full norm and tails at $R=V^3$ at most $4\exp(-V)$ by S, \texttt{DigitHeight/ProjectionsAndTails}, lines 140--143. Thus (L8), (E46a) and $\nu_z\le2D_i$ bound the last term by
\begin{equation}
 4\sqrt{D_iJ/V^6}\big(\sqrt{6V^3d_*}+10\exp(-V)\big)
 \le \frac{D_i d_*}{2\rho}+\frac{48\rho J}{V^3}+J
 \le \frac{D_i d_*}{2\rho}+2J .
 \tag{L13}
\end{equation}
For the square-root term apply $2ab\le a^2+b^2$ with $a^2=D_id_* /(2\rho)$ and $b^2=48\rho J/V^3$. The tail uses $D_i\le UJ$, $40V^{7997}\exp(-V)<1$. Also $\rho\le V$ and $h'\le N\le D_i$, so $h'\nu_z-\gamma D_i\ge2D_i-h'\ge D_i$. Drop the nonnegative cost on the second line of (L11). The two inequalities now give $D_i d_* /(2\rho)\le 2\mathcal C_\eta(Z)+3E_1+2J\le2ND_i d_0/\rho+13E_1$. Since $K'\le Y'$, $d(T,K')=d_0+d_*$. Hence
\begin{equation}
             D_i d(T,K')\le(1+4N)D_i d(T,Y')+26\rho E_1 .
 \tag{L14}
\end{equation}

In units of a common budget $C\ge2^{125}A_*$, suppose the ordinary cost of $Y$ and each incoming $D_e d(T,Y)$ are at most $C$. The two ordinary costs in (L10) are at most $3C$ and $8C$ by subadditivity, since the window, each weight threshold and the windowed zero-centre condition each cost at most $C$. Take $E_1=8C$. Multiplication by $D_e/D_i\le1$ and $d(T,Y')\le d(T,Y)$ give $D_e d(T,K')\le(1+4N+208\rho)C<2^{10}\rho C$. This is the per-source charge in (E27). The strict margin permits the common stage choice just described.

\subsection{How detection gives a small polynomial}
Use the normalized relative value (L7), which for vector spaces integrates the relative dimension of the first space modulo its intersection with the second. At the selected corner, failure of a tested polynomial to vanish at the common point implies a lower bound $2^{-H_c-r-3}$ on this value, by the pairing and integration in FLLT 7125--7138. The unchanged argument of their \S\S13--14 with (E8)--(E9) successively raises the orders and specializes the seven rows. If there is no common absolute value as in lines 8415--8426, the last ideal cut gives a family annihilating a product nonzero at the point. Its cost is at most $2^{H_0}A_*$ with $A_*=2^{\lambda(j)}J$ from FLLT line 5906, where $\lambda(j)=2n(25+\lambda_2(n)+\lambda_2(j))+320$. By (E17), after division by $\log(b^{\beta_e})$ the limiting relative defect is at most $2^{-H_c-r-8}$. In particular at a common admissible stage
\begin{equation}
 d_{\rm rel}<2^{-H_c-r-7}<2^{-H_c-r-3}.
 \tag{E47}
\end{equation}
This contradicts the corner bound. It is essential here that the translated incidence errors have already been disposed of in (E25)--(E26). For the resulting absolute value the polynomial $f$ in the two retained rows satisfies
\begin{equation}
 \ell_\nu(D_J f(\widetilde Y))/P
 \le -(3D-1)(\beta_f/\chi)h_0
 \qquad (|J|<\theta c).
 \tag{E48}
\end{equation}
Here $D_J$ extracts the Witt increment coefficient, $\widetilde Y$ is the dehomogenized pair and $h_0=-\ell_\nu(\delta_f)/(\beta_fP)$ by FLLT line 8056. This is the smallness used in (E12)--(E13), with $\Theta=\theta cP$ and $\gamma=36cP$. At larger weights the degree bound alone suffices. At smaller weights $1.001\cdot3\cdot2^{201}\theta c<2^{600}\le\beta_f/\chi$. The eliminant has degree at most $\kappa$ and negative log value at the centre. For positive log values of both terminal coordinates, two monomials must tie for the maximum. The difference of their exponents gives a ratio of positive integers each at most $\kappa$. The two unimodular label rows carry this ratio back to a fraction with denominator at most $2^{17}\kappa<D$. Each successive division reduces the remaining error by the division base, giving the error below by the two calibrations in FLLT 8732--8799.

\section{From two terminal slopes to the cover}
Return to $m=M$ and $L=\log(3m)$. Put $L_0'=\log m$ and now use $b=L_D$ so that $D=2^b$. From (I1), (E14) and (E18), $B_0^\ell\ge2^{4096}D^{p_0}$ and $\log_2 L_0'>C-1>p_0b+4096$. Here $B_0$ denotes the division base.
Apply the terminal calculation of FLLT through their slope estimate (lines 8790--8810), once in each order. The mode depends on the original tangent lattice and is unchanged on interchanging the triples. We obtain reduced fractions with
\begin{equation}
 0\le r_i/q_i\le\tfrac12,\quad q_i\le D,\qquad
 |q_i\log(3a_i)-r_iL|
 \le q_i(8L/B_0^\ell+2/N_i^2+2^{50}),
 \tag{E49}
\end{equation}
where $N_i\ge2$ is their integer monomial. The additive shift costs at most $q_i h$. Since $L\le2L_0'$ and $\log_2L_0'>p_0b+4096$, the desired input becomes
\begin{equation}
 |q_i\log a_i-r_iL_0'|\le D(8L/B_0^\ell+2^{51})
 < H=L_0'/D^{p_0-1},\quad h<H,\quad L_0'>200D^4 H .
 \tag{E50}
\end{equation}

Indeed the two contributions relative to $H$ are at most $16/2^{4096}$ and $2^{51}/2^{4096}$. In FLLT lines 8782--8810 the unit determinant of the two integer monomials gives the endpoint cases. If the rational slope exceeds $1/2$ the gap is at least $1/(2D)$, whereas $\log(3a_i)\le L/2$ and the error per denominator is below $L/(2D)$. We shall use $D'=D$ and from here onwards $L=L_0'=\log M$. The height $\mathcal L$ of an individual tree label in the introduction and appendix is a different function.

\subsection{The last arithmetic input}
The system has integral positions, rational point coordinates and designated inverses. A position of weight $\omega$ has maximum conjugate absolute value at most $\exp(1)T^\omega$. Relations have formal degree at most $K$ and coefficient sum at most $2^K$, counting allowed constants as variables. A projection multiplier and its products with the point coordinates occupy positions of the same weight. The product of the inverted polynomials has a prescribed degree allowance $m_d$. The position weights plus $1+m_d$ times the projection weight must be at most $K$. All inverse identities are exact. The common denominator is the value
\begin{equation}
 \mathcal M=\Gamma^{1+m_d}\prod_l f_l(x)\ne0
 \tag{I3}
\end{equation}
where $\Gamma$ is the projection multiplier and the $f_l$ are the polynomials to be inverted. Each integral position permits one relation, possibly zero. Every subproduct in (I3) must satisfy the same formal degree and coefficient requirements with $m_d$ in place of $K$.

At a sufficiently large prime the chain supplies sets of non-Archimedean valuations and a point map $\pi$ to the residue field. A valuation here is a logarithmic size, additive on products, bounded on sums by the larger size, zero on nonzero scalars and $-\infty$ at zero. At each stage the test (F25) below forces both smallness on the next set and vanishing at $\pi$ when a round remains. Here $s=1$, $n=2$, $P=p$ and $a=6$. In a system of $a$ positions, depth $n$, and $s$ rounds put
\begin{equation}
 b_w=(s+2)(a+1)n,\quad e=\rho^m,\quad
 \begin{cases}
 \rho=K^{4s+11},\quad m=20b_w&\text{in A},\\
 \rho=2^{512}K^{2s+2},\quad m\text{ as in (V3)}&\text{in B}.
 \end{cases}
 \label{sc}
\end{equation}

The displayed scales are for A and B. For $B^+$ the only test used is constructed directly in Section~\ref{direct}. In A and B fix the denominator before choosing $T$. Choose the prime after fixing the solution and before constructing the test.
Use the logarithm $v$ of the non-Archimedean valuation, with $v(0)=-\infty$. For a row $X$, $\lambda(X)=v(X_0)$ and $\|X\|=\max_{0\le a<n}p^{-a}v(X_a)$. A first component of zero is allowed. S, \textsf{\small Atlas/\allowbreak{}Basic.lean} 142--147 and 209--230 and \textsf{\small OneDenominator/\allowbreak{}Defs.lean} 171--195 give the following test for a component polynomial $\mathcal P$ of weight at most $KP$. At every valuation of the current stage and every $\alpha,\epsilon\ge0$ prove
\begin{equation}
 \left[\|Y_l\|\le(\omega_l+n)\alpha+\epsilon\ \text{for all }l\right]
 \Longrightarrow
 K\lambda(y)+v(\mathcal P)/P\le(K-1)\alpha+K\epsilon .
 \tag{F25}
\end{equation}
Here $y$ is the row for $T$. The multiplier contributes $K\lambda(y)$ after division by $P$ because its last ghost component equals $y_0^{KP}$. A successful test implies $v(\mathcal P)\le-Kh_*P$ on the next set, and $\pi(\mathcal P)=0$ at stage zero of our one-round chain. The log bound $h_*$ applies to every row, including inverses. All relation errors have size at most $-Kh_*$. These statements also specify the exact input needed from B.
\section{The covering curve and the second chain}
\begingroup
\emergencystretch=2em

LT line numbers refer to Lu--Tang v3, \texttt{Markov.tex}.
S line numbers refer to Sernau revision \texttt{6b1a33c1}, under
\texttt{src/New/WittVanishing} except that \texttt{Mordell} lies
under \texttt{src/New/Corollaries}.

Take (E50) for both orderings. In A and B the final test is (F25). For $B^+$ we use only its valuation calculation, replacing the graphs and clearing argument below. We now work entirely in the second system. The $s$ on the curve is a coordinate function, unrelated to the round count.
\subsection{Reversal and the four signs}

Label $(1,0),(0,1)$ with $a_i,b_i$, opposite $M$. Insert the sum of the two endpoint vectors
with label $3xy-u$ across the retained values $x,y$ from the opposite
entry $u$. Stop at the primitive address $(q_i-r_i,r_i)$ from (E50),
with value $u_i$. Undo these exchanges starting with the two parents
ordered by size. For length one take $M$ and the other entry.
By LT 310--325, 359--414 and 3151--3161,
\begin{equation}
 \begin{aligned}
 \log u_i&\le H+2D'h,\qquad b_i^0=9u_i^2,\qquad C_i=b_i^0-2,\\
 Q\log6 &\le W=\sum_i q_i\log b_i^0
 \le8D'(D'+1)H\le8(D')^3H,\\
 L_i(z_i)&=9M^2-2,\qquad 2L\le q_i\log z_i+10q_i\log b_i^0,\\
 z_iz_i^*&=P_i=\left((C_i+2)/(C_i-2)\right)^2\le81/25 .
 \end{aligned}
 \tag{C1}
\end{equation}
Here $Q=\max q_i$. Reversal applies since $L>D'h$. Also
$z_i/\sqrt{P_i}>\sqrt{\lambda_i}$ for the larger root of
$\lambda_i+\lambda_i^{-1}=C_i$.
By (E50),
$L>200(D')^4H>20QW$. A zero derivative would give
$\log z_i\le10q_i\log b_i^0$ by comparing the leading term of
$Z^{q_i+1}L_i'(Z)$ with the others, contrary to (C1).

For clarity, the reversal formula used in (C1) has the following explicit form. For ordered parents $x>y$ put $U_*=9x^2-2$, $V_*=9y^2-2$, $h_0=8/(C_i-2)$. Use
\begin{align}
 z_i&=\frac{\lambda_i(U_*-h_0)-(V_*-h_0)}{\lambda_i-\lambda_i^{-1}},\tag{C1a}\\
 U(Z)&=h_0+Z+P_i/Z,\qquad V(Z)=h_0+\lambda_i^{-1}Z+\lambda_i P_i/Z .\tag{C1b}
\end{align}
Exchange the opposite entry $C_i$ first if the path is nonempty, then undo the insertions in the reverse order. Squaring $3xy-u$ and using the Markov equation gives the shifted exchange $U V-8-C_i$. This constructs $L_i$ as a Laurent polynomial, a polynomial allowing negative integer powers. Starting with the new parent vectors $(1,0),(0,1)$, write the final vector as $(q_i-p_i,p_i)$, with $p_i=0$ for a path of length zero. The extreme coefficients of $L_i(\sqrt{P_i}\,Z)$ at exponents $\pm q_i$ and the ratios of the adjacent coefficients to these extremes are, by LT (3.3),
\begin{equation}
 P_i^{q_i/2}\lambda_i^{\mp p_i},\qquad
 \frac{h_0}{\sqrt{P_i}}\big(q_i-p_i+p_i\lambda_i^{\pm1}\big).
 \tag{C1c}
\end{equation}
The two Laurent polynomials agree on a unique geometric component
through the point, since the gradient of their difference is nonzero
there. On its smooth complete curve each branch has an integer order
of vanishing, negative at a pole. The poles of the common value are
exactly the zeros and poles of either argument. Their orders satisfy
$q_1|\operatorname{ord} Z_1|=q_2|\operatorname{ord} Z_2|$.

Here is the use of distinctness in LT 3284--3347. Counting the four
sign pairs with weights $|\operatorname{ord} Z_1|$ gives equal row
sums and equal column sums since the total order of a function is zero.
A missing pair forces equal signs everywhere or opposite signs everywhere.
Set $T_i=Z_i/\sqrt{P_i}$. In the opposite case replace $T_2$ by
$\lambda_2/T_2$ and its reverse path index $p_2$ by $q_2-p_2$.
Call the resulting argument and index $V_*,p'_2$.
Then $T_1^{q_1}/V_*^{q_2}$ is constant. At a common pole the leading
terms cancel identically. The next terms have nonzero factors by LT
(3.3), even for $q_i=1$. Their pole orders force $q_1=q_2=q$.
Thus $T_1=\gamma V_*$ with $\gamma>0$ by evaluation. The extreme
terms give $P_1=P_2$, hence $C_1=C_2$ and
$\lambda_1=\lambda_2=\lambda$. Matching adjacent terms gives
\begin{equation}
 \begin{aligned}
 \gamma&=\lambda^{(p_1-p'_2)/q},\\
 q-p_1+p_1\lambda&=\gamma(q-p'_2+p'_2\lambda),\\
 p_1(q-p_1)&=p'_2(q-p'_2).
 \end{aligned}
 \tag{C2}
\end{equation}
In the complementary case $p_1+p'_2=q$ with $q>1$, set
$r=2p_1/q-1$, $\theta=(\lambda-1)/(\lambda+1)$. Then
$\operatorname{arctanh}(\theta r)=r\operatorname{arctanh}\theta$.
Since $|r|<1$, oddness and strict convexity on the positive interval
force $r=0$. Thus the indices agree and $\gamma=1$ except for
opposite signs at $q=1$. Equal signs now give identical ordered
parents and path. Opposite signs require the product of the positive
normalized arguments to equal $\lambda$, though it exceeds $\lambda$.
The exception at $q=1$ requires product one. This proves all four signs.

\subsection{Why both root orders matter}

Choose $i$ with $q_i=Q$, and let $j'$ be the other index. Take
the cover
\begin{equation}
 e_1=8,\qquad e_2=\lceil 8Q/q_{j'}\rceil,\qquad
 L_i(A^{e_1})=L_{j'}(S^{e_2}).
 \tag{C2a}
\end{equation}
Here $A,S$ are the two new functions. Select the positive roots at our point. The inequalities $8Q\le e_2q_{j'}<9Q$ keep the two boundary orders comparable. This step differs from the cubic root on one side in LT \S9.4.
The component through the positive roots maps onto the original
component on the complete curves. Indeed both arguments are
nonconstant and adjoining the roots gives a finite field extension.
Each order extends and is multiplied by a positive integer, so each
sign pair survives. The lifted point is smooth by the chain rule.
Normalizing a nonzero coefficient to one makes the corresponding
factor invariant under automorphisms fixing the original coefficients
and the point.

Write $\deg A$ for the total pole order of the first root and similarly
for any function. At a boundary branch, meaning a zero or pole of
either root,
\begin{equation}
 8Q|\operatorname{ord} A|=e_2q_{j'}|\operatorname{ord} S|,
 \qquad 8Q\le e_2q_{j'}<9Q .
 \tag{C3}
\end{equation}
Summing absolute orders gives $\deg S\le\deg A$.
After clearing Laurent powers the polynomial has degrees at most
$16Q$ in $A$ and $18Q$ in $S$, giving $\deg S\le16Q$, $\deg A\le18Q$.

At a zero or pole of $Z$, cancellation of the extreme term gives
$ZL_i'(Z)/L_i(Z)=\mp q_i$ up to a function of order at least
$|\operatorname{ord} Z|$, with the minus sign at a zero.
By (C3), $e_2|\operatorname{ord} S|\ge8|\operatorname{ord} A|$.
Thus $R=(dS/S)/(dA/A)$ has limiting values
$\pm8Q/(e_2q_{j'})$ with contact order at least
$8|\operatorname{ord} A|$. Both values occur.
Each fiber of $R$ counts $\deg R$ with multiplicity, whence
\begin{equation}
 2\deg R\ge8\sum_{\rm boundary}|\operatorname{ord} A|=16\deg A .
 \tag{C4}
\end{equation}
At poles of $R$, neither $S$ nor $A$ has a zero or pole.
The factor $-S/(A(S+6)^2)$ cannot cancel any such pole.
Hence $t=A$, $s=1/(S+6)$ satisfy
\begin{equation}
 \deg(ds/dt)\ge8\deg A\ge4(\deg t+\deg s),\qquad
 \deg t+\deg s\le N=34D'.
 \tag{C5}
\end{equation}

The argument for (C3)--(C5) only needs two Laurent polynomials of respective extreme exponents $\pm q_i$, the four sign pairs and the nonconstant coordinates. In particular, it does not use integrality or estimates on the interior coefficients. The Markov paths enter in verifying those hypotheses and in controlling the height of the selected point.
For reduction use the proof in S, \texttt{Mordell/Reduction}, lines
42--81 and 101--135. Take absolutely irreducible equations for
$(t,s)$ and $(t,ds/dt)$. Write $G$ for the first equation.
Clear denominators in the second after substituting $-G_t/G_s$.
Divisibility by $G$, absolute irreducibility of both equations and
their two partial degrees persist off finitely many primes.
Take $p>N!$ as in S, so $t$ is separating, meaning $dt\ne0$.
For either equation the degree in the first variable divided by the
degree in the second equals the degree of the second function divided
by $\deg t$. A further extension multiplies both degrees by the
same integer. The ratios themselves survive, giving (C5) after
reduction for every coefficient map above sufficiently large $p$.

\begin{plate}{Taking a root on each side}{The boundary orders in (C2a)--(C4)}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,6.15){Balancing the coefficients of the orders};
\foreach \y/\w/\cl/\a/\b in {4.93/1.54/pine/Q/7,3.91/.66/ochre/q_{j'}/3,2.16/12.32/pine/8Q/56,1.14/12.54/ochre/19q_{j'}/57}{
\node[anchor=east] at (1.64,\y){$\a$};
\fill[\cl] (1.9,\y-.16) rectangle (1.9+\w,\y+.16);
\node[anchor=west] at (2.03+\w,\y){$\b$};}
\node[anchor=west] at (6.45,4.45){$e_2=\lceil56/3\rceil=19$};
\end{tikzpicture}
\plnote{With $Q=7$ and the other label $3$, the illustration compares coefficients $7,3$ before taking the roots and $56,57$ afterwards. In general $8Q\le e_2q_{j'}<9Q$, whatever the initial disparity.}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,7.88){The four signs at the boundary};
\draw[ink!55,->] (2,3.8)--(13.3,3.8) node[right]{$\operatorname{ord} A$};
\draw[ink!55,->] (7.6,.42)--(7.6,7.06) node[right]{$\operatorname{ord} S$};
\draw[plotline] (4.35,.61)--(10.85,6.99);
\draw[hot] (4.35,6.99)--(10.85,.61);
\foreach \x/\y/\a/\b/\c in {2.35/6.25/-/+/-,12.85/6.25/+/+/+,2.35/1.45/-/-/+,12.85/1.45/+/-/-}{
\node at (\x,\y){$(\a,\b)$};
\node at (\x,\y-.7){$R\to\c56/57$};}
\end{tikzpicture}
\plnote{Each ray represents a possible pair of orders, with the signs written in the order $A,S$. Positive order means a zero and negative order a pole. At a branch $R=(dS/S)/(dA/A)$ tends to the signed ratio of the orders.}
\caption{Both limiting values occur. Contact to order at least $8|\operatorname{ord}A|$ gives the lower bound on $\deg R$. The small labels illustrate the calculation without assuming a collision.}
\label{fig:cover}\end{plate}

\subsection{Integrality, heights and field discriminant}

The absolute affine log height $\mathfrak h$ of a tuple is the mean of $\log\max(1,|x_1|_v,\ldots,|x_j|_v)$ over places $v$ of its number field, weighted by local degrees and divided by the field degree, with the usual product formula normalization. In projective height omit the 1. For use below set $X=2^{32}D'$.
Take $A_*=z_i^{1/8}$ and $S_*=z_{j'}^{1/e_2}$ and evaluate $t,s$
at these roots. Adjoin both roots and $\sqrt{A_*S_*}$ to the two
quadratic fields. Then $d_F=[F:\mathbb Q]\le576Q$. Write
$x=\log A_*$, $y=\log S_*$. If $y\le\log12$, then
$2L\le9Q\log12+10W<40QW$, impossible. Put
\begin{equation}
 \begin{aligned}
 d_i&=(C_i-2)^2(C_i+2)^3,\qquad d_0=d_1d_2,\qquad \log d_0\le5W,\\
 w&=d_0(S_*+6)/\sqrt{A_*S_*},\qquad f=ts(1-6s),\qquad
 w^2 f=d_0^2 .
 \end{aligned}
 \tag{C6}
\end{equation}
LT (3.1) clears $z_i$ by $(C_i-2)^2(C_i+2)$, also clearing its
conjugate. Since $1/z_i=z_i^*/P_i$, $d_i$ clears both $z_i$ and
$1/z_i$. For $a^e=z_i$, raising $d_i a^{\pm1/2}$ to power $2e$ proves
integrality. One may take the half powers in a larger field.
The products giving $w,wt,ws$ lie in $F$, hence are integral in $F$.

For an embedding, $|A_*|$ is $e^x$ or $P_i^{1/8}e^{-x}$, each with
half the embeddings, and similarly for $S_*$. This uses the restriction
to each quadratic field individually, even if they coincide. Since
$y>\log12$, every $|S_*+6|>1$. The entire affine height of $s$ comes
from finite places. The contribution of $t$ at infinity gives at
least $x/2$, and $\mathfrak h(s)\ge\mathfrak h(S_*)-\log7$.
Also $z_i>P_i$ since $\lambda_i>P_i$. Each signed half power of either
root has modulus at most $e^{x/2}$ or $e^{y/2}$ respectively. Thus
\begin{equation}
 \begin{aligned}
 \mathfrak h(t,s)&\ge(x+y)/2-\log7,\\
 \log\operatorname{house}(w,wt,ws)
 &\le(x+y)/2+5W+\log7<\beta=\mathfrak h(t,s)+10W+10 .
 \end{aligned}
 \tag{C7}
\end{equation}
House means the largest modulus over all embeddings and listed entries.

For an extension by $a^e=z_i$, the monic minimal polynomial of
$d_i a$ divides $Z^e-d_i^e z_i$ over the old integer ring since
the quotient is monic and has integral roots. Differentiating at
$d_i a$ shows that the minimal polynomial derivative divides
$e(d_i a)^{e-1}$. The relative discriminant divides the power-basis
discriminant, the relative norm of that derivative up to sign.
The mean of $\log|a|$ is $\log P_i/(2e)$ by restriction of embeddings.
Thus the increase in logarithmic root discriminant is at most
\begin{equation}
 \log e+(e-1)\left(\log d_i+\frac{\log P_i}{2e}\right)
 \le7eW .
 \tag{C8}
\end{equation}
This also applies when the extension degree drops. For
$d_0\sqrt{A_*S_*}$ the increase is at most
$\log2+\log d_0+\log P_i/32+\log P_{j'}/(4e_2)<8W$.
LT 3483--3492 bounds the starting value by $4W$.
With $X=2^{32}D'$ these estimates yield
\begin{equation}
 \phi=8(1+\log d_F)+\frac{\log|\operatorname{disc} F|}{d_F}<X^3W .
 \tag{C9}
\end{equation}

The integral equation before factoring in LT 3457--3472 has log
norm at most $13W$ at each embedding. Substitution of the powers
preserves the bound. Replacing $S$ by $1/s-6$ and clearing powers
of $s$ costs at most $18Q\log7$. The factor estimate there adds at
most $34Q\log2$. The sum is below $100W$. Normalize one coefficient
to one, then apply S, \texttt{Gluing/PartitionOfUnity} 47--68, to the
remaining coefficient tuple. This gives the integral $G$ of total
degree at most $N$ and log coefficient house
$\le100W+\phi<\eta=X^5 W$.

\subsection{The small multiplier and the order of choice}

Choose $0\le c\le N$ integral with $G_{\rm top}(-c,1)\ne0$.
There are at most $N$ bad choices. In $G(v-cs,s)$ with $v=t+cs$
the leading coefficient of $s$ is this constant. Put $d=\deg G$.
At a place let $U$ be the maximum coefficient modulus after dividing
by the leading coefficient. Thus $U\ge1$. If
$|s|>\max(1,|v|)$, each other monomial has modulus at most
$U|s|^{d-1}\max(1,|v|)$ by total degree. Comparing with $|s|^d$
and using $t=v-cs$ gives
\begin{equation}
 \max(1,|t|,|s|)\le (N+1)^{4\,{\bf1}_{\infty}}U\max(1,|v|).
 \tag{C10}
\end{equation}
The exponent is four at infinite places and zero elsewhere.
This also holds if $|s|\le\max(1,|v|)$. The product formula removes
the leading coefficient from the mean of $\log U$. The transformed
coefficients are integral with log house at most
$\eta+(N+2)\log(N+1)$. Hence
\begin{equation}
 \mathfrak h(t,s)-4\eta\le\mathfrak h(v)
 \le\mathfrak h(t,s)+\log(N+1).
 \tag{C11}
\end{equation}

Assume $\beta>\max(X^U W,X^{P_*})$, where $U$ now denotes
the relative exponent and $P_*$ the absolute exponent in (I1). Set $a_0=4N$,
$\lambda_0=1$, $\lambda_1=v^{a_0}$. Both are nonzero since $v>0$
at the chosen real embedding. Use the log radius
$\log\max_i|\lambda_i|$ at every place, adding
$\tau_0=-a_0\mathfrak h(v)+\phi$ at infinity.
The finite radii are in the required value groups and the mean log
radius is $\phi$. S, \texttt{Atlas/OrderWithModulus} 77--102, gives
$\theta\ne0$ within these radii. At a finite place $w^{a_0}\lambda_i$
is integral for both indices by (C6) and $wv=wt+cws$.
Consequently $C=w^{a_0}\theta$ is integral. At infinity both
$w$ and $wv$ have log modulus at most $\beta+\log(N+1)$, so
\begin{equation}
 \begin{aligned}
 \log\operatorname{house}(C)
 &\le a_0(\beta+\log(N+1)-\mathfrak h(v))+\phi<X^{10}W,\\
 \tau_0&\le-(a_0-.01)\beta .
 \end{aligned}
 \tag{C12}
\end{equation}
Indeed $\beta-\mathfrak h(v)\le4\eta+10W+10$ and
$a_0(4\eta+10W+10+\log(N+1))+\phi<X^{10}W<.01\beta$.

Fix $K=10^8N^2$. In A and B the common denominator
$\mathcal M=w^4 f=w^2d_0^2$ is fixed before choosing $T$ and has
log house at most $2\beta+10W<K\beta/(1000N)-1$.
For $B^+$ fix $w$ alone as denominator, as justified in Section~\ref{direct}. Choose $T$ by the scale argument below, with
$500N\le R_T=\beta/\log T\le1000N$. At each place choose the larger
$|\lambda_i|$. On that chart $\theta/\lambda_i$ is integral at a
finite place or has log modulus at most $\tau_0$ at infinity.
Since $\tau_0<0$, $\mathfrak h(\theta)\le a_0\mathfrak h(v)$.
The tuple of both charts $(1,\theta/\lambda_i)$ thus has height
at most $3a_0\mathfrak h(v)$. As $\tau_0\ge-a_0\mathfrak h(v)$,
\begin{equation}
 (K-1)\log T+\tau_0>2+\phi+3a_0(\beta+\log(N+1)).
 \tag{C13}
\end{equation}
Indeed $(K-1)\log T>99000N\beta$ and
$\mathfrak h(v)<2\beta$. The partition lemma in S, \texttt{Gluing/\allowbreak PartitionOfUnity}
147--153, splits $T^{K-1}$ as $N_0+N_1$ with integral
$B_i=N_i\theta/\lambda_i$ satisfying
\begin{equation}
 \begin{aligned}
 CT^{K-1}&=w^{4N}\big(B_0+B_1(t+cs)^{4N}\big),\\
 \log\operatorname{house}(B_i)&\le (K-1)\log T-(4N-.01)\beta+1 .
 \end{aligned}
 \tag{C14}
\end{equation}
A bound on log house includes a zero entry by convention.

\subsection{Six positions and the size hypotheses}

For S, \texttt{OneDenominator/Defs} 120--143 and 200--217, we use
six integral positions and at most six relations here. The two
point coordinates and the inverse of $f$ have separate index sets.
Use the positions $T,w,wt,ws,B_0,B_1$ with respective weights
\begin{equation}
 1,\qquad
 \lceil R_T\rceil\ \text{three times},\qquad
 \lceil K-1-(4N-.01)R_T\rceil\ \text{twice}.
 \tag{C15}
\end{equation}
All weights are positive. Adding $4\lceil R_T\rceil$ leaves each
at most $K$, since $R_T\le1000N$ and $N\ge34$.
The denominator polynomial $f$ has degree three and coefficient sum
in absolute value seven. Its homogenization with the extra projection
factor gives precisely $\mathcal M$. Use the two projection product
relations, (C6), $G(t,s)=0$, (C14), and one zero relation.

In the definition of \texttt{smallPolysOver} in S,
\texttt{src/Lib/Elimination/Ball} 36--47, each specialized constant
counts toward formal degree. Thus $CT^{K-1}$ costs $K$,
and the right side of (C14) costs at most $12N+1$ including $c$.
The formal coefficient sum is at most $2^{4N}+2$. The equation
$G$ costs at most $N+1$ with at most $(N+1)^2$ terms.
The other three nonzero relations cost at most five with coefficient
sums at most eight. All formal degrees are at most $K$, all sums
at most $2^K$, and the constants have log house at most $X^{10}W$.
The position bounds follow from (C7), (C14) and the allowed additive
one in log house.

\subsection{Independence and the two orders in the auxiliary function}

Request the chain at a prime $p>1000N$ above the threshold for
(C5) and larger than every prime dividing either norm of $C,d_0$. Its coefficient map induces
a reduction to the algebraic closure of the residue field.
A Witt row here has two relevant components, numbered zero and one.
Write $G_0$ for the reduced equation, $g_t,g_s$ for its partials.
The next component of the equation is
$G_1=c_1+g_t^p t_1+g_s^p s_1$ by S,
\textsf{Mordell/\allowbreak AuxiliaryFunction} 79--103 and 221--227.
The three polynomial coefficients have degrees at most $pN$.

In the function field of the reduced curve, any relation
$b_tg_t^p+b_sg_s^p=0$ with both degrees $<4p$ is trivial.
Indeed $g_s\ne0$ by separability and $g_t\ne0$ by (C5).
Otherwise $(ds/dt)^p$ is a quotient of these polynomials.
If their degrees are at most $d$, they have a common pole bound
given by $d$ times the sum of the pole divisors of $t,s$.
For a quotient $u/v$ with common pole bound $D_0$, the order at
each place is at least $-D_0-\operatorname{ord}v$ there.
Thus $D_0+\operatorname{div}(v)$ is an effective bound for the
poles of the quotient with the same degree as $D_0$, since a
principal divisor has degree zero. This would imply
\begin{equation}
 4p(\deg t+\deg s)\le p\deg(ds/dt)\le d(\deg t+\deg s)
 \quad\text{with }d<4p .
 \tag{C16}
\end{equation}

Choose the two orders separately,
\begin{equation}
 \begin{aligned}
 l_0&=\lfloor p/(100N)\rfloor,\qquad \kappa=2\lfloor p/8\rfloor,\\
 j_0&=4Np,\qquad n_0=j_0-\kappa,\qquad
 g=Nl_0,\qquad m_0=\kappa+g+1 .
 \end{aligned}
 \tag{C17}
\end{equation}
Suppose $a c_1+b_tg_t^p+b_sg_s^p=0$ on the curve with
$\deg a\le m_0$ and $\deg b_i\le m_0+2p+1$. Use the derivation
$D_0=g_s\partial_t-g_t\partial_s$ tangent to $G_0=0$.
The Witt chain rule in S, \textsf{Mordell/\allowbreak AuxiliaryFunction} 139--156,
gives $D_0c_1=\sum_{i=t,s}g_i^p i^{p-1}D_0i$.
Differentiate the relation, multiply by $a$ and subtract the original
relation times $D_0a$. The coefficients of $g_i^p$ become
\begin{equation}
 aD_0 b_i-b_iD_0a+a^2i^{p-1}D_0 i,\qquad i=t,s .
 \tag{C18}
\end{equation}
Their degrees are at most $2p+2m_0+N+1<4p$ since
$m_0\le .26p+1$ and $p>1000N$. By (C16) both vanish on the curve.
If $a$ is nonzero there, the first identity gives
$d(-b_t/a)/dt=t^{p-1}$. This is impossible. The function field has
degree $p$ over its subfield of $p$th powers by comparison with the
rational field in $t$ and its Frobenius image. Since $dt\ne0$, the
powers $1,t,\ldots,t^{p-1}$ form a basis over that subfield.
A derivative has zero $t^{p-1}$ term. Thus $a$ vanishes there and
(C16) finishes. Dividing each coefficient by $G_0$ and iterating
gives independence modulo $G_0^{l_0}$ at the same degree bounds.

The direct source is S, \textsf{src/Lib/Curve/PlaneModel/Bezoutian}
53--72, 130--132 and 236--240. Give $t_0,s_0$ weight one and
$t_1,s_1$ weight $2p+1$ in the algebra of the chain. Its filtration
is the span of evaluated monomials of weight at most the specified
integer. In the source lemma take the equations $G_0^{l_0},G_1$
and the triple $1,t_1,s_1$. The degree requirements are exactly
\begin{equation}
 g+(2p+1+pN)\le n_0,\qquad \kappa+g+1=m_0,\qquad
 n_0+\kappa=j_0 .
 \tag{C19}
\end{equation}
The first follows from $g\le p/100$ and $\kappa\le p/4$.
The algebra map $\pi$ sends the first entry of the triple to one.
The lemma therefore supplies $Y$ of weight at most $n_0$ with
$\pi(Y)\ne0$ and, for $\deg\varphi\le j_0$ in $t_0,s_0$,
\begin{equation}
 \varphi Y=Y_{\rm low}+G_1 Q_1+G_0^{l_0}Q_0,\qquad
 \operatorname{wt}(Y_{\rm low})\le n_0,\quad
 \operatorname{wt}(Q_i)\le 8Np .
 \tag{C20}
\end{equation}
The packaged theorem at \textsf{Mordell/\allowbreak AuxiliaryFunction} 188--193
uses the same integer for the two orders and imposes
$10N^2\kappa\le p$ for this weight. The direct proof above supplies
the needed different orders. It also covers $\pi$ away from the two
zero sets by the first cases in \texttt{Bezoutian} 246--251.

\begin{plate}{Where the two orders go}{Dividing the available weight in the auxiliary function}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,6.3){The exact split in (C17)};
\draw[ink,<->] (1,5.25)--(14.4,5.25) node[midway,fill=white]{$j_0=4Np$};
\fill[mist](1,3.3) rectangle(10.65,4.48);
\fill[ochre!19](10.65,3.3) rectangle(14.4,4.48);
\node at (5.83,3.89){low weight $n_0$};
\node at (12.52,3.89){$\kappa$};
\draw[guide,dashed](10.65,3.3)--(10.65,.84);
\draw[guide,dashed](14.4,3.3)--(14.4,.84);
\fill[pine!22](7.4,1.5) rectangle(10.65,2.64);
\fill[ochre!19](10.65,1.5) rectangle(14.4,2.64);
\node at (9.025,2.07){$g+1$};
\node at (12.52,2.07){$\kappa$};
\draw[ink,<->] (7.4,1)--(14.4,1) node[midway,fill=white]{$m_0$};
\node at (4.1,2.08){$g=N\lfloor p/(100N)\rfloor$};
\end{tikzpicture}
\plnote{Read the bars as sums. The same $\kappa$ that is removed from $j_0$ enters $m_0$. The two further terms $g+1$ must still fit in the construction. Lengths are schematic.}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,6.53){The saving in the coefficient of $R_T$};
\draw[ink,->](1.55,1.28)--(14.9,1.28);
\foreach \i/\tick in {0/0,1/.05,2/.10,3/.15,4/.20,5/.25}{\draw[guide] (1.55+2.5*\i,1.28)--(1.55+2.5*\i,5.19);
\node[below=4pt] at (1.55+2.5*\i,1.28){$\tick$};}
\fill[pine] (1.55,3.75) rectangle (14.05,4.31);
\fill[ochre] (1.55,2.17) rectangle (4.05,2.73);
\node[anchor=west] at (1.42,5.49){limiting saving $\kappa/p\to1/4$};
\node[anchor=west] at (4.35,2.45){loss $.01$ in (C14)};
\node at (8,.29){one axis division equals $.05$};
\end{tikzpicture}
\plnote{The coefficient comparison uses the difference between $\kappa/p$ and $.01$. Taking $\kappa=2\lfloor p/8\rfloor$ leaves room for rounding. In (C24) the argument retains $.23$ and checks the other coefficient separately.}
\caption{The orders play different roles in the test. The upper panel is an identity. The lower panel is the large-prime comparison, with the finite inequalities in (C19)--(C24).}
\label{fig:orders}\end{plate}

\subsection{All valuations in the chain test}

Put $\mathcal P=f_0^{\kappa/2}Y$. Its ordinary component weight
with second digits of weight $p$ is at most
$n_0+3\kappa/2<Kp$. The inverse entry makes $f_0$ a unit, so
$\pi(\mathcal P)\ne0$. See S, \texttt{Atlas/Basic} 142--147,
172--173, 209--230 and \texttt{Atlas/BoundedValuation} 45--53,
124--143. Use $v$ here for the logarithm of a valuation and
$\lambda(Z)=v(Z_0)$. Nonzero residue constants have log value zero.

At a tested valuation with bound $h_*=0$, the raw bounds immediately
give (F25). For $h_*>0$, the error in (C6) has first log value
at most $-Kh_*<0$. Since $d_0$ reduces to a nonzero constant,
$2\lambda(w)+v(f_0)=0$ and $\lambda(w)$ is finite.
Under the antecedent of (F25) put
\begin{equation}
 b_w=(\lceil R_T\rceil+2)\alpha+\epsilon,\qquad
 \nu=b_w-\lambda(w)\ge0 .
 \tag{C21}
\end{equation}
The three projection rows have size at most $b_w$, so the actual
products $wt,ws$ obey this bound too by the error estimates and
the Witt addition bound. For either $i=t,s$, first
$v(i_0)\le\nu$. From $(wi)_1=w_0^pi_1+w_1i_0^p$ it follows that
\begin{equation}
 p\lambda(w)+v(i_1)\le\max(pb_w,pb_w+p\nu),
 \qquad v(i_1)\le2p\nu .
 \tag{C22}
\end{equation}
Thus $v(Y_{\rm low})\le n_0\nu$. The raw bounds give the two error
products in (C20) values at most $(8Np-pK)h_*$ and
$(8Np-l_0K)h_*$. Both are negative since $l_0>p/(200N)$.
Therefore $v(\varphi Y)\le n_0\nu$.

Raise the first component of (C14) to the $p$th power and multiply
by $\mathcal P$. The error has nonpositive value by the raw degree
bound. Take $\varphi=1$ and $(t_0+c s_0)^{4Np}$ in (C20).
The combined contribution from $w_0^{4Np} f_0^{\kappa/2}$ is
$n_0\lambda(w)$, which together with $n_0\nu$ gives $n_0 b_w$.
Since $C$ reduces to a nonzero constant, division of the log bound
by $p$ yields
\begin{equation}
 \begin{aligned}
 &(K-1)\lambda(Y_T)+v(\mathcal P)/p\\
 &\quad\le\max\{0,(K+2-(4N-.01)R_T)\alpha+\epsilon+(n_0/p)b_w\}.
 \end{aligned}
 \tag{C23}
\end{equation}
Add $\lambda(Y_T)\le3\alpha+\epsilon$. For the second term of the
maximum, the resulting factors of $\alpha,\epsilon$ are bounded by
\begin{equation}
 K+5+12N-.23R_T<K-1,\qquad 2+4N<K ,
 \tag{C24}
\end{equation}
using $\kappa/p>.24$ and $R_T\ge500N$. The zero term also suffices.
This proves (F25) at every valuation of stage zero. In A and B there is one round, so $\pi(\mathcal P)=0$, a contradiction. For $B^+$ the contradiction follows from the direct application in Section~\ref{direct}.

\subsection{Checking the scale and closing the height estimate}

The symbol $b_w$ again counts the $3\cdot7\cdot2=42$ Witt indices,
which are indexed as in S, \texttt{OneDenominator/\allowbreak SolutionAtPrime} 169--176.

Use $(m,U,R,\delta)=(840,25250,15,0)$ in A, $(146,1190,4,512)$ in B and $(146,896,3,512)$ in $B^+$. In A and B set $\rho=2^\delta K^R$. In $B^+$ set $\rho=2^\delta X^{2R}$. In every case take
$e=\rho^m$, $\mathcal H=\beta/(1000N)$, $J=\mathcal H/e$.
Since $X=2^{b+32}$, $K<X^2$, $1000N<X$,
\begin{equation}
 \begin{aligned}
 \log_2\rho&\le r_h=2R(b+32)+\delta,\\
 J&>X^{U-1}W/\rho^m>\rho X^{10}W>10\phi .
 \end{aligned}
 \tag{C25}
\end{equation}
The middle inequality uses
$(U-11-2R(m+1))b>\delta(m+1)$, with left factor $9$ in A
and $3$ in B and $B^+$. Also $d_F<X$ and $1+\log d_F\le d_F$. For
$z=2^{\lceil\log_2(K^3e)/64\rceil}$ the ceiling costs one in
$\log_2 z$. Hence
\begin{equation}
 \begin{aligned}
 \log_2 J
 &>(P_*-1)b-mr_h\\
 &>65536(mr_h+6(b+32))+2^{22}(1+b+32)\\
 &\ge2^{22}\log_2\!\big(z(1+\log d_F)\big).
 \end{aligned}
 \tag{C26}
\end{equation}

For a direct check take $b\ge25723500$, hence $r_h<30.001b$ in A and $r_h<8.001b$ in both revised cases. Dividing the difference between the two strict comparison lines in (C26) by $b$ leaves over $10^8$ in A and $8\cdot10^6$ in B and $B^+$.
Also $z\ge2^{22}$ since $K>2^{2b}$.

Apply S, \texttt{DigitHeight/Scales} 62--92, giving
$W_s\ge K^3e$ and $W_s^{65536}\le J$. The full integer ring has
small interpolants since $W_sJ\ge\phi$ and $J\ge10\phi$ by
\texttt{Range} 61--84 and \texttt{Interpolant/Subrings} 37--45.
The denominator condition for \texttt{DigitHeight/Scales} 183--185
is met before choosing the base, since
\begin{equation}
 \log\operatorname{house}(\mathcal M)
 \le K\mathcal H-1\le W_s J\le J^2 .
 \tag{C27}
\end{equation}
Take a coprime $t_0$ with $J\le W_s^4\log t_0\le2J$ and set
$T=t_0^{eW_s^4}$. Here $t_0$ is the integer base.
Then $\mathcal H\le\log T\le2\mathcal H$ as required in (C14).
The exponent in the scaled solution is $eW_s^4$. The largest
denominator exponent is $\mathcal B eW_s^4\le W_s^5$, with
$\mathcal B=K^3$ in A or $2K^2$ in B. For $B^+$ use $\mathcal B<X^3<K^3$ from Section~\ref{direct}. The comparisons
$2^{12}\cdot42\le K$ and $2^{113}\cdot84\le\rho$ are immediate from $K>2^{2b}$.
For A, $e=\rho^{20\cdot42}$ supplies the last power condition in
\texttt{FiltrationLiouville/Points} 43--68. The constant allowance
$J/\rho$ in \texttt{OneDenominator/\allowbreak SolutionAtPrime} 191--215
covers (C15) and all relations. Thus
\texttt{OneDenominator/Rounds} 336--350 applies.
In B this step requires the amended theorem at $m=146$.

The contradiction in (C24) now implies
$\beta\le\max(X^U W,X^{P_*})$. At the real embedding,
$x\le d_F\mathfrak h(t,s)$. Substituting in (C1) gives
\begin{equation}
 \begin{aligned}
 2L&\le8Qx+10W,\\
 L&\le X^2\beta+10W
 \le X^{U+6}H+X^{P_*+3}.
 \end{aligned}
 \tag{C28}
\end{equation}
Here $8Qd_F<X^2$ and $W\le8(D')^3H$.

More explicitly, the $X^2$ term follows by keeping the $\beta$ and $W$ terms separately, then bounding the maximum by the sum. In each of the six cases (I1) and the table after (E18) give
\begin{equation}
 (p_0-1)b>(U+6)(b+32)+1,\qquad C-2>(P_*+3)(b+32)+1 .
 \tag{C29}
\end{equation}
Since $H=L/D^{p_0-1}$ and $\log_2 L>C-1$, each summand in (C28) is below $L/2$. This contradicts the initial assumption for that row. This deduction depends on the last vanishing argument, specified next for B and $B^+$.
\endgroup

\begin{plate}{How the height comparison excludes large collisions}{Two independent inequalities must hold at the same point}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,6.4){From the large integer to a point on the cover};
\foreach \x/\t/\u in {1.65/{M}/{\log M=L},7.6/{H}/{L/D^{p_0-1}},13.55/{\beta}/{\max(X^U W,X^{P_*})}}{
 \node[font=\LARGE] at (\x,5.02) {$\t$};
 \node at (\x,3.94){$\u$};}
\draw[pine,very thick,->] (2.65,5.02)--(6.6,5.02) node[midway,above=6pt]{precision};
\draw[pine,very thick,->] (8.6,5.02)--(12.55,5.02) node[midway,above=6pt]{upper bound};
\draw[ochre,thick,->] (13.55,3.32)--(13.55,2.26)--(1.65,2.26)--(1.65,3.32);
\node[fill=white,text=ochre] at (7.6,2.26){$L\le X^2\beta+10W$};
\node at (7.6,.91){$\displaystyle L\le\underbrace{X^{U+6}H}_{\text{relative term}}+\underbrace{X^{P_*+3}}_{\text{absolute term}}$};
\end{tikzpicture}
\plnote{The first system reduces the scale from $L$ to $H$. The bound below $\beta$ is the upper estimate on the cover from the last vanishing argument. The real embedding brings the inequality back to the original integer.}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,6.7){The two separate tests in (C29)};
\fill[mist] (1,1.15) rectangle(7.25,6.05);
\draw[guide,dashed] (7.25,1.15)--(7.25,6.05);
\draw[ink,->] (1,1.15)--(14.34,1.15);
\foreach \x/\a in {1/0,7.25/{L/2},13.5/L}{\node[below=4pt] at (\x,1.15){$\a$};}
\draw[plotline,->] (1,4.91)--(6.51,4.91);
\draw[hot,->] (1,2.68)--(5.6,2.68);
\node at (3.8,5.55) {$X^{U+6}H$};
\node at (3.8,3.32) {$X^{P_*+3}$};
\node[anchor=west] at (7.82,4.91){$(U+6)(b+32)+1<(p_0-1)b$};
\node[anchor=west] at (7.82,2.68){$(P_*+3)(b+32)+1<C-2$};
\end{tikzpicture}
\plnote{The relative term is small by precision alone. The absolute term requires a large enough starting height. Since each is strictly below $L/2$, their sum cannot reach $L$.}
\caption{The contradiction in (C28)--(C29). The arrows in the lower panel show strict comparisons, with illustrative lengths. Even unlimited precision in the first test would leave the second test to check.}
\label{fig:heights}\end{plate}

\section{The revised one-denominator chain for B}\label{variant}
We use a smaller homogenization degree, retain the original order losses and sharpen the probability and height estimates. Related choices of a centered grid and a balanced intersection tree occur in \cite[\S\S10.2, 11.5]{FLLT}. We give the constants and argument for the one-round application above. The inputs we retain include the structural comparison of distributions with vanishing ideals, the height inequalities for pairs of filtrations, the interpolation lemma on a line and the algebraic ideal identities in the indicated files of S. In this section a filtration is a nested family of spaces indexed by real thresholds. A meet is an intersection and a join is the span of the spaces. Relative dimension measures how much of a space remains outside a specified subspace.

\begingroup
\emergencystretch=2em
\newcommand{\vsrc}[1]{\textsf{#1}}
\noindent
The conclusion here is conditional on the unchanged mathematical lemmas
of Sernau's \texttt{abc-lean} at commit
\texttt{\small 6b1a33c1a32933e35fb9584b09ac00f74f4eea16}.
File references give line numbers in that revision under
\texttt{src/New/WittVanishing}. Files without a directory name are in
\texttt{OneDenominator}. The two Witt arithmetic files cited separately
are in \texttt{src/Lib/WittJet}.  

\subsection{Statement and order of choice}

Use positive integers $a,n,s,K$, the full ring of integers of the number
field $F$, and the system and solution requirements of
\vsrc{Defs}, lines 120--143 and 200--216. In particular each relation is
represented by an integer polynomial of degree at most $K$ and sum of
absolute values of coefficients at most $2^K$, counting allowed constants
as variables. All subproducts of the inverted polynomials satisfy the
corresponding condition with the prescribed denominator degree. Integral
positions have positive weights $\omega_l$ and log house at most
$\omega_l\log T+1$. House means the largest absolute value over complex
embeddings. One position has value $T$ and weight one. Pad to $a$
positions using zero values, weight one and zero relations. The original
weight-one position already ensures the required allowance for the
denominator at each added position.

Use the following choices and inequalities from part B. Here $b_w$ counts
the Witt indices, also called blocks. Each block is one coordinate
together with one component index from $0$ through $n-1$.
\begin{align}
 b_w&=(s+2)(a+1)n,\quad \mathcal B=nK^2,\quad r_0=2^{96},
 \quad \rho=2^{512}K^{2s+2},\tag{V1}\\
 c&=1+\lceil\log_2(1+2b_w)\rceil,\quad
 g=\lceil 3(n+2)(a+1)/2\rceil,\tag{V2}\\
 m&=2b_w+u+c+g+7s+4,\quad e=\rho^m,\quad J=\mathcal H/e.
 \tag{V3}
\end{align}
Use $(s,u)=(1,1)$. Then $b_w=42$, $c=8$, $g=42$, and $m=146$. The integer
$u$ here is distinct from the distinguished position indexed by $u$ in
the source. The exact numerical checks needed below are
\begin{align}
 2^{12}b_w&\le K,\qquad 2^{113}b_wn\le\rho,\qquad m\ge2(n+2),
 \tag{V4}\\
 r_0&\ge\max\{b_w^2+10b_w,20b_w+2\},\qquad 6n^2+2<2^{256},
 \tag{V5}\\
 2^{30}\big[22r_0\mathcal B(20\mathcal B+3)^s+10b_w\big]&\le\rho,
 \tag{V6}\\
 L_p=2^{120}b_wn&\le\rho,\quad
 2^{60} L_p^{4b_w}\le\rho^u,\quad 2b_w+u\le10b_w.
 \tag{V7}
\end{align}

Here $a=6$, $n=2$, $K=10^8N^2>2^{1000000}$. These imply (V4)--(V5). For (V6) divide by $K^4$ and use $20\mathcal B+3\le46K^2$. The resulting left side is at most $2^{30}(22r_0\cdot2\cdot46+420)<2^{512}$. For (V7), $L_p<2^{127}$ and $60+4b_w\log_2 L_p<21400<\log_2\rho$.
Fix the nonzero denominator value $\mathcal M$ before choosing $T$.
Assume $\log\operatorname{house}(\mathcal M)\le K\mathcal H-1$.
Use $d_F=[F:\mathbf Q]$ and
$\phi=8(1+\log d_F)+\log|\operatorname{disc}F|/d_F$. Assume the
following bounds, where $\Lambda$ bounds the log houses of formal
constants.
\begin{align}
 z&=2^{\lceil\log_2(K^3e)/(32n)\rceil}\ge 2^{21}n,\tag{V8}\\
 J&\ge\max\{[z(1+\log d_F)]^{2^{21}n},\ \rho\Lambda,\
                      2(n^2+1)\phi\}.\tag{V9}
\end{align}
Here (V8) follows since
$\log_2 e\ge 2n\log_2\rho>2n\cdot10^6$.
The comparison of the proposed heights with (V9) is a separate
input to this lemma.

Under these hypotheses an integer $T$ with
$\mathcal H\le\log T\le2\mathcal H$ works
for every such system with this denominator. After the system and
solution are fixed, one can take a prime above any prescribed bound.
The resulting chain has the conclusion of \vsrc{Defs}, lines 182--195.

To see the scales, apply \vsrc{DigitHeight/Scales}, lines 62--96 and
183--185. With $L_0\ge z$ from that file, one gets
\begin{align}
 W_s=L_0^{32n}&\ge K^3e,\qquad W_s^{65536}\le J,\tag{V10}\\
 \log\operatorname{house}(\mathcal M)&\le K eJ-1<W_sJ\le J^2 .
 \tag{V11}
\end{align}
The last inequality supplies the hypothesis for a coprime integer $t_0$
with $J\le W_s^4\log t_0\le2J$. Take $T=t_0^{eW_s^4}$.
Both conditions of \vsrc{Interpolant/Subrings}, lines 44--45, hold
with threshold $\phi$ by (V9) and $W_sJ\ge\phi$. Thus the full ring
has the required interpolants by \vsrc{Range}, lines 61--89.
The maximum exponent of $t_0$ in a denominator and its log size satisfy
\begin{align}
 \rho^m W_s^4&\le\mathcal B eW_s^4\le W_s^5,\tag{V12}\\
 D_{\log}&=\mathcal B eW_s^4\log t_0\ge\rho^m J.\tag{V13}
\end{align}
Here $n\le b_w\le K$ ensures $\mathcal B\le K^3$.
In \vsrc{FiltrationLiouville/Points}, lines 43--123, replace $20b_w$
by $m$ in the lower bound on the maximum exponent and the two resulting
power estimates. They follow by monotonicity from (V12)--(V13) for
each integer exponent from zero through $m$. In particular $\rho\le W_s$.
These estimates cover the uses at exponents zero and one, the grid
estimate below and the final comparison. The constant allowance is
$J/\rho$ in \vsrc{SolutionAtPrime}, lines 194--215, so (V9) suffices.
Replace the lower bound on $\rho$ at line 203 by (V6) and
$6n\mathcal B<\rho$. The latter follows from (V1) and (V5).

\subsection{Two graphs and the degrees of their coordinates}

A form is a polynomial whose monomials all have the specified weighted
degree. Write $X_{\varnothing}$ for the homogenizing coordinate, of
weight one, to keep it distinct from the integer $T$.
Retain all projective numerators and their common denominator $d'$,
of weight $K$ and size at most $2K$ by \vsrc{SolutionAtPrime},
lines 56--77, 147--171 and 256--268. Size here means a bound on
degree and on the base-two logarithm of the sum of absolute values
of integer coefficients before specializing constants.
The denominator includes $X_{\varnothing}$ as a factor.
There are $s+1$ copies of the $a+1$ original homogeneous coordinates
and $a+1$ extra coordinates. All copies agree on each graph.
Both graphs have first extra coordinate
\begin{equation}
 X_u^{\mathcal B}+(d')^{nK}.
 \tag{V14}
\end{equation}
Each remaining extra coordinate is zero on the first graph. On the
second, homogenize the corresponding relation to ordinary degree $nK$
and substitute the projective numerator forms and $d'$. This gives
$(d')^{nK}$ times the original relation at the fractions. The identity
is polynomial after clearing, as in \vsrc{SolutionAtPrime}, lines
307--315. Since $nK\ge K$, the original size bound can be raised to
$nK$ before homogenizing. The homogeneous degree after substitution
is $nK\cdot K=\mathcal B$, and the size is bounded by
\begin{equation}
 2nK(2K+1)\le6\mathcal B .
 \tag{V15}
\end{equation}
The two terms of (V14) have sizes at most $\mathcal B$ and
$2\mathcal B$, so their sum satisfies the same bound. These are the
only changes to the proof of \vsrc{SolutionAtPrime}, lines 270--303.

At $(1,Y)$, where $Y$ is the integral solution, $d'$ takes the value
$\mathcal M$. Scaling each coordinate of weight $\omega$ by
$T^{-\omega}$ puts the solution on both graphs and gives first extra
coordinate $1+\mathcal M^{nK}/T^{\mathcal B}$. Indeed
\begin{equation}
 nK\log\operatorname{house}(\mathcal M)
 \le \mathcal B\log T-nK\le \mathcal B\log T-1 .
 \tag{V16}
\end{equation}
Thus $\mathcal M^{nK}$ has house below $T^{\mathcal B}/2$ and is coprime
to $T^{\mathcal B}$. This supplies the required numerator. We may
exclude primes dividing $T$, $\mathcal M$ or
$T^{\mathcal B}+\mathcal M^{nK}$. Each active coordinate of weight
$\omega$ has denominator dividing $t_0^{\omega e W_s^4}$.
The first copy of $X_u$ has value one, so its denominator costs zero.
This proves the changed hypotheses of \vsrc{SolutionAtPrime}, lines
233--247, 366--442 and 471--508. All coordinate weights are in
$[1,\mathcal B]$.

\subsection{Clearing the Witt components}

Write $P=p^{n-1}$. Component $j$ of a row of weight $\omega$
has form degree $\omega p^j/P$. A bar on a row denotes its zeroth
component raised to $P$, the last ghost component in characteristic
$p$. The normalized degrees of $\overline X_{\varnothing}$ and the
following three forms are respectively one and $\mathcal B$.
Here $Z$ is the first extra coordinate.
\begin{equation}
 \upsilon=\overline X_u^{\,\mathcal B},\qquad
 \delta=\overline{d'}^{\,nK}=(d'_0)^{nKP},\qquad
 \zeta=\overline Z .
 \tag{V17}
\end{equation}
Work in the ring of fractions of jet polynomials whose denominators
are nonzero at the selected solution point. Here $d'_0$ is invertible
since its value at the point is the reduction of $\mathcal M/T^K$.
For any entry $z$ with $d'z$
one of the numerator rows, apply \vsrc{Isobaric}, lines 128--155, with
power one and extra exponent $n-1$. The Teichm\"uller row $[x]$ has
first component $x$ and all later components zero. This gives
\begin{equation}
 \big([(d'_0)^n]z\big)_j=(d'_0)^{np^j}z_j
 \quad\text{of form degree } nKp^j/P\qquad (0\le j<n).
 \tag{V18}
\end{equation}
In fact $[d'_0]-d'$ has zeroth component zero, so its $n$th power
vanishes through length $n$. Each surviving term of the expansion
of $[d'_0]^nz$ contains $d'z$ and $n-1$ additional factors of row
weight $K$. For a test monomial of unnormalized weight $q\le KP$,
multiply the cleared components from (V18) by
$(d'_0)^{n(KP-q)}$. Its degree becomes
$nKq/P+nK(KP-q)/P=\mathcal B$ and the full multiplier is $\delta$.
Thus $\delta\mathcal P$ is the image of a form $f$ of degree
$\mathcal B$ as required in \vsrc{ReductionToForms}, lines 206--238.

A tube at stage $i$ consists of valuations with log value at most zero
on polynomials and at most $3v(\delta)$ on the cleared ideal
$\mathfrak v_i$ of that stage. In log notation,
\begin{equation}
 h_*=-n v(d'_0)\ge0,\qquad v(\delta)=-Kh_*P .
 \tag{V19}
\end{equation}
By \vsrc{Ball}, lines 131--143, division by $(d')^j$ costs at most
$(j+n-1)(-v(d'_0))$ in row size. This gives $h_*$ for a single
denominator and at most $2Kh_*$ for $j=nK$. The graph error component
of index $q<n$ raised to $p^{n-1-q}$ belongs to $\mathfrak v_0$
by its form degree $\mathcal B$ and order at least one along its graph.
The ideals increase with $i$. Thus the two error rows have size at
most $-3Kh_*$. Their Witt difference equals $(d')^{nK}$ times
the relation up to sign. Division leaves size at most $-Kh_*$.

The weight test has the original multiplier of power $K$ since
the last ghost component of the distinguished row is its zeroth
component raised to $P$. The source clearing argument with
$\epsilon=0$ and exponent $K-1$ still applies by (V4).
Raising the power of $\overline X_u$ from $K$ to $\mathcal B$
can only decrease its absolute value on a tube. Thus a test on
stage $i$ gives
\begin{equation}
 v(\upsilon f)\le v(\overline X_{\varnothing}\delta),\qquad
 \delta^3\upsilon f\in
 \overline{\mathfrak v_i+(\overline X_{\varnothing}\delta^4)} .
 \tag{V20}
\end{equation}
The bar over the ideal denotes integral closure, meaning elements
satisfying a monic equation with the term of index $j$ taken from the
$j$th ideal power. The second assertion follows from the same
valuation criterion as \vsrc{ReductionToForms}, lines 378--396.
Outside the tube some member of $\mathfrak v_i$ exceeds
$|\delta|^3$, which bounds $|\delta^3\upsilon f|$.
This makes $f$ a generator of $\mathfrak v_{i+1}$. On its next tube,
$v(\mathcal P)\le2v(\delta)\le-Kh_*P$.
The arguments used here are \vsrc{ReductionToForms}, lines 253--290
and 402--520. Actual vanishing still requires the last ideal to
vanish at the point.

\subsection{A smaller pool on the original digit grid}

A filtration assigns nested subspaces to real levels. For two
subspaces the relative dimension is the dimension of the first
modulo its intersection with the second, normalized by total dimension.
In the common distributive lattice of \vsrc{JetDuality/Cell}, lines
380--392, steps act as events and relative dimension measures the
part of one event outside another. The covering and union inequalities
are used there only on the families for which the source proves
them. No independence of arbitrary subspace events is needed.

Retain \vsrc{JetDuality/Margins}, lines 44--75 and 133--199, including
its lower bound on $p$. In the notation of the digit argument let
$\sigma$ be the standard deviation of one digit, $\Delta_g$ the unit
of degrees at this prime and $N_g$ the cutoff in digit values.
\begin{equation}
 \sigma=\rho\Delta_g,\quad N_g=\sigma/2^{30},\quad
 v_*=\rho^{-(2b_w+u)} .
 \tag{V21}
\end{equation}
The degree range in units is $N_g/\Delta_g=\rho/2^{30}$.
In each of the $b_w+1$ pools take $L_p$ columns of jointly uniform
residues modulo $p^n$, as allowed by the uniform-variable construction
of \vsrc{JetDuality/Cell}, lines 447--455. The old grid has
$\rho^2$ intervals. Its central $L_p\rho$ intervals start at index
$(\rho^2-L_p\rho)/2$, an integer by (V1) and (V7).
The consecutive endpoints in absolute digit values are
\begin{equation}
 \frac{(2i-L_p\rho)\Delta_g}{2^{30}},
 \qquad 0\le i\le L_p\rho .
 \tag{V22}
\end{equation}
Their extremes are $\pm L_pN_g$ and their spacing is
$2\Delta_g/2^{30}<\Delta_g/16$. In particular the selected corner
indices still lie on the finite grid used before the prime was chosen.

For a block of depth $q+1$, the two rows in its own pool read the
first $q+1$ and first $q$ digits of $X$, called $x,h$.
In the shared pool the rows $y,w$ read all $n$ digits and the first
digit of $V$. Include the sum of every row. The columns of each row
come from a jointly uniform tuple, so the variance of the sum equals
the sum of their variances by the inner product identity of
\vsrc{JetDuality/Cell}, lines 366--379. Each entry contributes at most
$n\sigma^2$. The total variance of all entries and sums is at most
\begin{equation}
 2(b_w+1)\cdot2L_p n\sigma^2\le8b_w n L_p\sigma^2 .
 \tag{V23}
\end{equation}

To check the cover, restrict to a nonempty event on which all entries
and sums lie in specified half-open intervals from (V22), and more
than $b_w$ of the $w$ entries are below $-8N_g$. For each block
one can choose a column where the lower endpoint of $h$ is less
than that of $x$ plus $\Delta_g/16+2N_g$. Otherwise the sum of
$h$ would be at least the sum of $x$ plus $2L_p N_g$, impossible
within the half-open range. This is the averaging step of
\vsrc{JetDuality/Cell}, lines 48--66 and 148--190, with $L_p$
columns. Choose distinct shared columns with lower endpoint of
$w$ below $-8N_g$. If $A,A'$ denote the chosen lower endpoints
of $x,y$, the upper endpoints give
\begin{align}
 x+h+w&<2A-6N_g+4\Delta_g/16\le2A-2N_g,\tag{V24}\\
 x+y&<A+A'+\Delta_g/8.\tag{V25}
\end{align}
These comparisons mean containment of steps as in the source.
For each fixed choice of column indices, with distinct indices in the shared pool, the selected tuple of residues is jointly uniform. Apply the comparison for that fixed choice and then take the union over choices. The indices picked from the data need not have a uniform conditional law. By
\vsrc{JetDuality/Cell}, lines 279--319 and 414--435, the relative
dimension of this part is bounded by that of the corresponding cell,
and that cell probability depends only on the corner. This uses the
source inequality passing from $x+h+w$ to the sheared digit condition.

There are at most $L_p^{2b_w}$ column choices, including the injection
into the shared pool, and $(L_p\rho)^{2b_w}$ choices of lower endpoints.
The other intervals in the cover add no factor. The covering lemma
sums over the chosen columns and their two endpoints per block,
as in lines 423--440 of the same file.
The one-digit lower bound is $2^{-46}$. By the count in lines
456--459 the probability of more than $b_w$ low entries is at least
$2^{-46}-b_w/L_p$. If all cells had probability below $2v_*$,
Chebyshev's inequality applied to (V23) and the union bound would give
\begin{align}
 2^{-46}
 &\le\frac{16b_w n L_p\sigma^2}{(L_pN_g)^2}
       +2L_p^{4b_w}\rho^{2b_w}v_*+\frac{b_w}{L_p}\notag\\
 &\le 2^{-56}+2^{-59}+2^{-120}<2^{-46},
 \tag{V26}
\end{align}
using (V7). A single corner therefore gives probability at least
$2v_*$ for every jointly uniform tuple at this step.

Keep the exceptional high-weight bound $\rho^{-10b_w}$ of
\vsrc{JetDuality/Margins}, lines 181--199. Since the corner lies
on the original grid, \vsrc{JetDuality/Cell}, lines 246--272,
leaves relative dimension at least $2v_*-\rho^{-10b_w}\ge v_*$
outside the subspace called \texttt{highSpan}. Carry $v_*$ as the
lower bound in \vsrc{JetDuality/Main}, lines 123--160, and in
\vsrc{JetDuality/Annihilator}, lines 351--358 and 412--432.
The interval of integration there still has length $1/(8\rho)$.
Consequently the last clause of \vsrc{JetDuality/Defs}, lines
314--316, can use
\begin{equation}
 \operatorname{relVal}(\text{order zero at the point},U)
 \ge v_* /(8\rho)
 \tag{V27}
\end{equation}
whenever $U$ annihilates a polynomial nonzero at that point.
Here $\operatorname{relVal}$ of filtrations integrates the relative
dimensions of their steps. The translation to other origins at lines
318--350 preserves the same bound. The losses $10b_w$ in degree and
order in the two preceding clauses are unchanged.

The order of choice matters. First the corner works for every
uniform tuple by the symmetry in \vsrc{JetDuality/Cell}, lines
294--319. The change of origin thus gives all points at a fixed prime
and degree unit. At each stage for which the required digit estimates
hold, the unit can grow arbitrarily large. Finiteness gives one corner
recurring for unbounded units. The same finite choice in the source
ultrafilter, the rule used there to select simultaneous sets of stages,
gives one corner for almost all stages. This is exactly the argument
in \vsrc{FiltrationLiouville/ModPrimes}, lines 69--107. In particular
the upper bound on the absolute corner in units remains
$\rho^2/2^{30}\le W_s^{16}$.

\subsection{Distribution heights, graph interpolation and cuts}

Write the height allowance at level $j$ as $\rho^jJ$. A residual
height deducts the prescribed contribution of denominators.
At a point, a distribution is the intersection of one condition on
the mean weight, $b_w$ individual weight conditions and at most
$b_w$ order conditions. Each has residual height at level one for a
common denominator allowance. For weight conditions this is
\vsrc{FiltrationLiouville/ModPrimes}, lines 385--411. For each
order condition the estimate at lines 453--463 uses
$16b_wn+2<\rho$, a consequence of (V4).

The steps of these families and of the common denominator weight
belong at each stage to one distributive lattice with the additivity
required at lines 331--360 and 426--438. The intersection of two
families stays in that lattice, because each step is the intersection
of the two steps. With both inputs at level $j$, the bound for
the next intersection is $4\rho^jJ\le\rho^{j+1}J$.
Pair the conditions, pair the resulting intersections, and continue,
padding by repetitions to a power of two. Idempotence and associativity
leave the same distribution. Its residual height is at most
$\rho^cJ$ by (V2). This includes an empty set of order conditions,
which gives the window of allowed weights. Taking zero denominator
allowance proves the ordinary height bound at the same level.

The grid in \vsrc{Negligible}, lines 385--438, now has integer side
$B_g=\rho^{3(n+2)/2}$ since $\rho$ is a square. By (V1), (V5),
$s\ge1$ and (V12),
\begin{align}
 6n\mathcal B+2/\rho&\le(6n^2+2)K^2
                 <2^{256}K^{s+1}=\sqrt{\rho},\tag{V28}\\
 (6n\mathcal B\rho+2)^{n+2}&<B_g\le\rho^m\le W_s .
 \tag{V29}
\end{align}
One may take $p\ge B_g$. At a grid point the integer arguments and
formal constants have log house at most $J/\rho$ since
$\rho\le W_s$ and $W_s^{65536}\le J$. Equation (V15) and
$6\mathcal B<\rho$ give
\begin{equation}
 6\mathcal B(J/\rho+1)\le(6\mathcal B+1)J/\rho\le J.
 \tag{V30}
\end{equation}
Thus \vsrc{SolutionAtPrime}, lines 444--469, still supplies denominator
order zero for the grid points. The interpolation lemma frees one
of the $a+1$ input coordinates at a time, spending two units of order
each time. The initial order is $2(a+1)\le b_w$. For any active set
of blocks its size times this order plus $10b_w$ is at most $r_0$
by (V5). The active set contains every earlier component in each
of its rows, as the duality lemma requires. The grid distributions
therefore annihilate the graph ideal at graph order $r_0$ in units,
provided the degree condition checked below holds.

A join is the span of its terms. The grid and one extra distribution
of weight at least $\rho/2^{30}$ give
\begin{equation}
 B_g^{a+1}+1\le\rho^g+1\le\rho^{g+1}.
 \tag{V31}
\end{equation}
The extra term has height at level one and annihilates all forms
in the tested degree. Every grid term has height at level $c$.
The finite join estimate of \vsrc{FiltrationLiouville/ModPrimes},
lines 307--323, now costs $g+1$ levels. By interpolation this join
contains the order-zero distribution at the solution in the active
blocks. In the terminology of \vsrc{Negligible}, lines 291--319 and
473--512, each graph ideal is negligible at level $c+g+1$.
This means there is an annihilating filtration family of that height
level approximating the order-zero distribution to relative error at
most $\rho^{c+g+1}J/D_{\log}$ at almost all stages.

For precision, the cut of a negligible ideal uses
\vsrc{FiltrationLiouville/ModPrimes}, lines 724--778.
Given level $j\ge c$, adjoining the large-weight part costs one
level. Intersecting with the window at level $j+1$ gives level
$j+2$. In the Liouville step started at any level $i\ge c$,
the weight condition uses only $i\ge1$, the order condition needs
$i\ge c$, and the residual height of the order-zero distribution
is needed at $i+2$. The two intersections and their join have height
at level $i+2$. The source inequality at lines 749--760 bounds the
scaled relative error in the limit by
\begin{equation}
 (1+3\rho/2^{30})\rho^iJ+15\rho^{i+3}J
 <16\rho^{i+3}J<\rho^{i+4}J .
 \tag{V32}
\end{equation}
The strict bound passes to almost all stages. This gives four more
levels after the two for the window, hence six in total.

\subsection{Powers, top degree and the last ideal}

Use a degree unit $\Delta_g$ large enough that the source bound on
powers of integral closures holds for all $s$ dependence ideals.
The ideals are fixed before this choice, by \vsrc{Negligible},
lines 109--133. Put
\begin{equation}
 m_i=2r_0(20\mathcal B+3)^i\Delta_g,\quad
 r=r_0\Delta_g,\quad L=11\mathcal Bm_s .
 \tag{V33}
\end{equation}
Thus $m_i\ge2r$ and (V6) gives
$L\le(\rho/2^{30}-10b_w)\Delta_g$. Every coordinate weight is at
least one, so this covers ordinary jet degree in the normalized
grading and every smaller weighting as in \vsrc{Negligible},
lines 196--224.

For $\eta=\zeta^6\delta^3\upsilon$ consider the ideal
$\mathfrak n_i=(\eta\mathfrak v_i)^{m_i}$. Its generating products
have degree $11\mathcal Bm_i$. At $i=0$ the binomial argument of
\vsrc{Rounds}, lines 147--162, places it in the sum of the two graph
ideals of order $r$. For $i<s$ use the source round powers
$A_i=20\mathcal Bm_i$ and $E_i=A_i+2m_i$, so
$m_{i+1}=E_i+m_i$. As $m_i\ge\Delta_g$, the integral closure bound
with index $A_i+m_i$ gives the needed ideal containment at power
$E_i$. Also $\overline X_{\varnothing}\mid\delta$ and
$\zeta-(\upsilon+\delta)\in\mathfrak v_i$ by (V14), (V17) and
the graph error argument. These are exactly the inputs of
\vsrc{ReductionToForms}, lines 329--363, and \vsrc{Rounds}, lines
218--245. Modulo $\mathfrak n_i$, each new product equals
$(\overline X_{\varnothing}\delta^4)^{A_i}$ times an element
divisible by $\zeta^{6E_i}$ and congruent to a multiple of
$\upsilon^{E_i}$.

The degree left after transferring that first factor to the cofactor
in degree $L$ is
\begin{align}
 11\mathcal Bm_{i+1}-(1+4\mathcal B)A_i
 &=\mathcal B(7E_i-m_i)\notag\\
 &\le\mathcal B(7E_i-2r).
 \tag{V34}
\end{align}
The move to the unused copy costs at most $r$ in pole order, with
the remainder in the next graph ideal. It applies by the graph
homogeneity and the bounds on weights proved above, as in
\vsrc{SolutionAtPrime}, lines 724--775. The multiplier has zero pole
order. Consequently the remaining multiple has pole order at most
$6E_i-r$ modulo $\mathfrak n_i$ in the sense required by
\vsrc{Rounds}, lines 180--208 and 252--277.

In units put $G_i=6E_i/\Delta_g$. Then
\begin{align}
 r_0&\le G_i\le11m_{i+1}/\Delta_g\le\rho/2^{30},\tag{V35}\\
 0&\le G_i-r_0+10b_w,\qquad
 G_i-r_0+10b_w+2\le G_i-10b_w .
 \tag{V36}
\end{align}
These are the weight and order thresholds of the cut in
\vsrc{Negligible}, lines 345--377. The first coordinate of $Z$
is active and has full pole weight, which supplies the required
weight sum of at least one. The cut therefore costs six levels.
Taking the sum with the new graph ideal costs one more. The same
sum rule costs one level for the two starting graphs. Thus at
$i=s$ the level and relative error bound are
\begin{align}
 j_{\rm end}&=c+g+2+7s,\tag{V37}\\
 \rho^{j_{\rm end}}J/D_{\log}
 &\le\rho^{-(2b_w+u+2)}<v_* /(8\rho).
 \tag{V38}
\end{align}
Here (V13) is used with $m=j_{\rm end}+2b_w+u+2$ and $\rho>8$.
In particular this replaces the old final comparison at
\vsrc{FiltrationLiouville/ModPrimes}, lines 588--603.
At the last round every block is active. By (V27) no annihilated
form of degree $L$ in $\mathfrak n_s$ can be nonzero at the
solution. These forms generate $\mathfrak n_s$. The ideal of the
point is prime and $\eta$ is nonzero there by (V16)--(V17), so
$\mathfrak v_s$ vanishes there as well. This is the final implication
in \vsrc{Rounds}, lines 284--292 and 336--350. For $i<s$ the form
$f$ in (V20) belongs to $\mathfrak v_s$ and $\delta$ is a unit.
Evaluation at the point therefore gives $\pi(\mathcal P)=0$ as
in \vsrc{ReductionToForms}, lines 531--565. The prime may exceed
any fixed threshold by the same simultaneous choice of stages.
\endgroup

\section{Clearing only the two coordinates used by the test}\label{direct}
We prove the last application for $B^+$. The universal denominator in (I3) was designed for arbitrary tests. Inspection of (C20)--(C24) shows that the required test uses only the two components of each of $t,s$. There is a direct way to define the two graphs for that test. The following argument replaces (V14)--(V20) for this application.
This refinement applies just to the one-round proof. In (V1)--(V13)
take $n=2$, $s=u=1$, $a=6$, $m=146$, $b_w=42$ and put
\begin{equation}
 \rho=2^{512}X^6,\qquad \mathcal M=w,\qquad
 \omega=\lceil R_T\rceil,\qquad
 \mathcal B=2K(\omega+1).
 \tag{D1}
\end{equation}
Choose $\rho$ and $\mathcal M$ before $T$. The degree $\mathcal B$
can be chosen afterwards. In fact $\log\operatorname{house}(w)
\le\beta<K\mathcal H-1$ and
$K\le\mathcal B\le 2K(1000N+2)<X^3<K^3$
uniformly over the permitted interval for $\log T$. For (V6) and (V28)
use
\begin{equation}
 2^{30}\big[22\cdot2^{96}\mathcal B(20\mathcal B+3)+420\big]
 <2^{137}X^6<\rho,\qquad
 12\mathcal B+2/\rho<\sqrt\rho .
 \tag{D2}
\end{equation}
The remaining numerical conditions (V4)--(V13) follow as before
with $r_h=512+6(b+32)$ in (C25)--(C26), $U=896$, $P_*=90000000$.
In particular $W_s\ge K^3 e$ still holds.

Write $H_0'$ for the homogeneous row of weight one, with value $1/T$
at the solution. Write $\widehat Y$ for the row of each position in (C15),
with value $Y/T^{\omega_Y}$ there. Thus $\widehat T$ has value one.
Define the dehomogenized positions and the two functions by
\begin{equation}
 Y=\widehat Y/(H_0')^{\omega_Y},\qquad
 t=\widehat{wt}/\widehat w,\qquad s=\widehat{ws}/\widehat w,\qquad
 d'=H_0'\widehat w .
 \tag{D3}
\end{equation}
Retain the copies and the extra rows of (V14). On both graphs the
first extra coordinate equals
$\widehat T^{\mathcal B}+(d')^{2K}$.
The six remaining extra coordinates are zero on the first graph.
On the second use $(d')^{2K}$ times the three equations
$w^2 f-d_0^2$, $G(t,s)$ and
$CT^{K-1}-w^{4N}(B_0+B_1(t+cs)^{4N})$, followed by three zeros.
These are homogeneous polynomials of degree $\mathcal B$.
The largest possible denominator exponent of $\widehat w$ is $4N$
and that of $H_0'$ is bounded by
\begin{equation}
 \max\{2\omega,K-1,\omega_{B_0}+4N\omega\}
 \le K+.01R_T+4N<2K .
 \tag{D4}
\end{equation}
Counting constants as variables, formal degree is at most
$\mathcal B+K$ and coefficient sum at most $2^K$ for the three
relations. This directly gives the required size bound $6\mathcal B$ in place of the calculation in (V15). Indeed $2nK(2K+1)>6\mathcal B$ at this smaller degree. The distinguished extra value is
$1+w^{2K}/T^{\mathcal B}$, with
$2K\log\operatorname{house}(w)\le(\mathcal B-2K)\log T$.
The original coprimality, size and prime exclusions in (V16) therefore
apply with the new denominator. In particular exclude primes dividing the norms of $w,C,d_0,T$ and $T^{\mathcal B}+w^{2K}$, along with those excluded by the curve construction.

Use (V17) with $\delta=(d'_0)^{2Kp}$ and $P=p$. In the local ring
of jet polynomials at the selected solution the denominators in (D3)
are units. Identity (C6) at the solution and the exclusion of primes
dividing the norm of $d_0$ give $\pi(f_0)\ne0$. Apply (C16)--(C20)
in the filtered algebra generated just by the four components of $t,s$.
Only these components occur in $\mathcal P=f_0^{\kappa/2}Y$.
Writing $W=\widehat w$, $V=\widehat{wt}$ for this calculation gives
\begin{equation}
 W_0^2t_0=W_0V_0,\qquad
 W_0^{2p}t_1=W_0^p V_1-W_1V_0^p .
 \tag{D5}
\end{equation}
The same formulas hold for $s$. Thus a monomial of ordinary component
weight $q\le Kp$ in $\mathcal P$ is cleared by $W_0^{2q}$.
Multiplying further by $W_0^{2(Kp-q)}((H_0')_0)^{2Kp}$
gives precisely the multiplier $\delta$ and normalized degree
$\mathcal B$. This is the only test function needed in the single round.

On a tube of the initial ideal put $h_*=-2v(d'_0)$,
$\alpha=-v((H_0')_0)$. These are nonnegative.
The difference of graph errors has size at most $-3Kh_*$
as in (V19). Dividing by $(d')^{2K}$ costs at most
$(2K+1)h_*/2$ by S, \texttt{src/Lib/WittJet/Ball} 131--143.
All three errors therefore have size at most $-Kh_*$.
Division by $\widehat w$ costs at most $-2v(W_0)\le h_*$, giving
the raw size bound on $t,s$ used in (C20) and on $\mathcal P$.
For each position (D3) instead gives size at most
$(\omega_Y+1)\alpha$. This suffices even when $h_*=0$, since then
$\alpha=0$. For $h_*>0$ the projection products are exact, so
(C21)--(C24) with $\epsilon=0$ give
\begin{equation}
 K\lambda(Y_T)+v(\mathcal P)/p\le (K-1)\alpha .
 \tag{D6}
\end{equation}
In fact the position bounds just obtained are at least as strong as
those used there. With $Y_T=\widehat T/H_0'$, (D6) implies
$K v(\widehat T_0)+v(\mathcal P)/p\le-\alpha$. Replacing $K$ here
by $\mathcal B$ preserves the inequality, giving (V20).
Explicitly, multiply the resulting inequality by $p$ and add $v(\delta)$. Since $\upsilon=\widehat T_0^{\mathcal Bp}$ the result is $v(\upsilon f)\le v((H_0')_0^p\delta)$ for the cleared form $f$. Apply the same valuation criterion as in (V20). In the grid calculation use (D2) directly in place of the equality in (V28). In the step moving a cofactor to the unused copy, the coordinates still agree on the two copies and have weights at most $\mathcal B$. The rest of the ideal argument (V21)--(V38) uses the graph sizes,
the designated numerator, $\overline{H_0'}\mid\delta$ and
$\zeta-\upsilon-\delta$ in the initial ideal, all preserved above.
Hence the cleared form vanishes at the point, contradicting
$\pi(\mathcal P)\ne0$. This proof does not claim the general
one-denominator theorem for arbitrary tests at the new degree.

This finishes the proof of Theorem~\ref{thm} under the stated inputs. Every contradiction occurs at the alleged pair itself. An argument producing a smaller collision would require a separate analysis of where the descent terminates.

\begin{plate}{Clearing just the components the test needs}{The two-coordinate calculation for $B^+$}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,6.55){Multiplication $W t=V$ in length two, in characteristic $p$};
\foreach \x/\a/\b in {2.3/{W_0t_0}/2.3,8.2/{W_0^pt_1}/10.6,13/{W_1t_0^p}/10.6}{
 \node[font=\large] at (\x,5.37){$\a$};
 \draw[plotline,->] (\x,4.91)--(\x,4.26) to[out=-90,in=90] (\b,3.31);}
\node at (10.6,4.42){$+$};
\node[font=\large] at (2.3,2.8){$V_0$};
\node[font=\large] at (10.6,2.8){$V_1$};
\node at (2.3,1.55){$W_0^2t_0=W_0 V_0$};
\node at (10.6,1.55){$W_0^{2p}t_1=W_0^pV_1-W_1V_0^p$};
\node[text=pine] at (2.3,.59){weight one};
\node[text=pine] at (10.6,.59){weight $p$};
\end{tikzpicture}
\plnote{For $t=\widehat{wt}/\widehat w$ the second component mixes the two input levels. Substituting the formula for $t_0$ into the second equality and multiplying through gives (D5). The same calculation applies to $s$.}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,6.63){One common power for the entire test};
\foreach \y/\w/\a in {5.1/3.2/{q_1},3.67/7.2/{q_2},2.24/11.4/{q_3}}{
 \fill[pine] (1,\y-.23) rectangle(1+\w,\y+.23);
 \fill[ochre!25] (1+\w,\y-.23) rectangle(14.2,\y+.23);
 \node[above=3pt] at (1+.5*\w,\y+.23){$2\a$};}
\draw[ink,<->] (1,1.14)--(14.2,1.14) node[midway,fill=white]{$2Kp$};
\node[text=pine] at (3.2,.32){clearing};
\node[text=ochre] at (11,.32){extra exponent $2(Kp-q_i)$};
\end{tikzpicture}
\plnote{For any monomial of weight $q_i\le Kp$ the green part clears its denominators. The remaining exponent gives the same power of $W_0$ for every term. The additional factor $((H'_0)_0)^{2Kp}$ is common as well.}
\caption{The bars use illustrative weights. Restricting to the one test in (D1)--(D6) changes the final height cost without extending the general chain theorem to arbitrary tests.}
\label{fig:graph}\end{plate}

\heading{Why return to the first system}
Even with zero graph cost, the term $H_c$ of (E15) alone forces $23.037H_c>2^{58}$ in the decisive mode. Many positions in one row have the same weight in the count of choices despite very different uses in the final polynomial. In the remainder of the proof we keep all these positions and ask how much precision each actually needs.

\section{Two stronger bounds for the tangent minima}\label{sec:parents}

We return to the first system. A lower bound on the product of the first two tangent minima reduces the range over which the rank estimate must be uniform. We obtain such a bound on two regions by retaining the signs of the minors through one more exchange. The proof uses intermediate estimates from Fang, Li, Liao and Tang \cite[\S2]{FLLT}, denoted by F in this section. Line numbers refer to their version 3 source.

Order the two triples as in F, lines 1794--1834, and write
\begin{equation}
\begin{gathered}
 (a,b,m),\quad (u,v,m),\qquad u<a\le b<v<m,\\
 L=\log(3m)>2^{1000},\qquad A=\log(3a)/L,\qquad U'=\log(3u)/L .
\end{gathered}\tag{PB1}
\end{equation}
For the new calculation suppose $M\ge 2^{2^C}$ with $C$ given by the corresponding row of \eqref{mainbound}. At $x_0=(a,b,m,u,v)$ let $E_1,E_2$ be the first two successive minima in the integral kernel of the two differentiated Markov equations, with norm $\max_j|\xi_j|/(x_0)_j$. Put $\eta=\log(E_1E_2)/L$ as in (E6). We will prove
\begin{equation}
 2/5\le A<1/2,\qquad 7/22\le U'\le7/20
 \quad\Longrightarrow\quad \eta>.21530 .
 \tag{PB2}
\end{equation}
The other region is given in (TB1) below. All letters for the minors and their combinations are local to this section. In particular $C$ here is F's mixed minor.

\subsection{The signed identities}

Suppose $\eta\le.21530$. Starting with the original parents, form
\begin{equation}
 f=3ab-m,\quad g=3uv-m,\quad z=3fa-b,\quad w=3fz-a,\quad x=3fw-z .
 \tag{PB3}
\end{equation}
Each new root is the sum of the squares of the two retained entries divided by the old root, so every entry is positive. F already uses $x$ in the case $Q+3fC=0$ at lines 2520--2539. We will use it when this combination is nonzero. Set
\begin{equation}
 B=2^{14}E_1E_2,\qquad F_0=\log f/L,\qquad G_0=\log g/L,\qquad h=.215301 .
 \tag{PB4}
\end{equation}
For clarity we specify the inputs from F. Choose the two independent columns attaining $E_1,E_2$. Write $dy$ for the row of derivatives on these columns and $\wedge$ for the determinant of two rows. With $A_S=a^2d(2b/a-3m)$ and $A_T=u^2d(2v/u-3m)$ put
\[
 P=8(dm\wedge A_S)/m^2,\qquad Q=8(dm\wedge A_T)/m^2,\qquad
 C=8(A_S\wedge A_T)/m^3,
\]
\[
 R=mC+3a^2Q-3u^2P,\qquad H=3R-4(Q-P),\qquad r=Q+3fC .
\]
By F, lines 1836--1870, 1928--2082 and 2096--2151, the five minors $P,Q,C,R,H$ are integral and
\begin{equation}
\begin{gathered}
 m/(9f)<a^2\le m/(5f),\qquad m/(9g)<u^2\le m/(5g),\\
 \max(|P|,|Q|,|R|,|H|)\le B,\quad 0<|C|\le 2B/f,\quad
 m\le2^{14}fB^4,\quad m>9f^3 .
\end{gathered}\tag{PB5}
\end{equation}
Here $\eta<.2222$ suffices. In particular F excludes $C=0$ by the norm identity at lines 1907--1916 when $H\ne0$, and by the auxiliary descent at lines 2004--2076 when $H=0$. The upper bound on $m$ in (PB5) uses both signs at its odd prime powers.

Use F's half-integers $s,k,j$ at lines 2168--2193 and put $S=2s$, $K=2k$, $J=2j$. Thus
\[
\begin{aligned}
 32wCQ&=f(S+3wK)-Jz,\\
 4wQH&=3f^2S+wK-Ja,\\
 H^2&=3as-6QH-k-4C^2-12fCQ .
\end{aligned}
\]
For the size bounds we use F, lines 2195--2225, in the form
\[
 \frac{\sqrt m}{9f^{3/2}}\le z\le\frac{\sqrt m}{f^{3/2}},\qquad
 |S|\le104B^2\sqrt{f/m},\quad |K|\le64B^2/f^2,\quad
 |J|\le2^{20}(2^{16}B^2f^3/m+B^2/f^2).
\]
Also, by F, lines 2423--2435,
\[
 3a^2r=R+3u^2P+C(3az+f),\qquad
 r\ne0\ \Longrightarrow\ |P|\ge|r|g/(4f).
\]
We will prove the nonvanishing of $r$ needed here, since F's separate nonvanishing argument at lines 2437--2450 assumes $\eta<.213$.

\heading{Conventions for size estimates}
We call $t$ an upper exponent for $Y$ if $|Y|\le\exp(tL)$, including when $Y=0$. Write $\varepsilon=10^{-7}$. In each displayed comparison factors up to $2^{200}$, including small coefficient sums and the factor $3$ in $e^L=3m$, cost less than $\varepsilon$ in the exponent. In particular $B<e^{hL}$. By (PB5), $0<1-2A-F_0<(\log3)/L$ and likewise for $U',G_0$. In the region of (PB2) this gives
\begin{equation}
 .138790<F_0<.20,\qquad .299999<G_0<.363637 ,
 \tag{PB6}
\end{equation}
where the lower bound on $F_0$ uses $1-4h-\varepsilon>.138790$.

\subsection{The swapped equation and the next exchange}

We use $|CP|\ge2^{-10}g/f$. A proof under (PB5)--(PB6) is given in (PB23)--(PB24) below, independently of the next deductions. Interchanging the triples exchanges $P,Q$ and negates $C,R,H$. With $Z=3gu-v$, the swapped half-integer $k'$ of F, lines 2456--2483, satisfies
\[
 vk'=gs_0+2PHZ-(16u+12vg^2/m)CP,\qquad |s_0|\le40vB^2/m.
\]
If $k'=0$, the two contributions to the coefficient of $CP$ have the same sign, so F gives
\begin{equation}
 16\le\frac{120B^2g^2}{m|CP|}+\frac B{g|C|}+\frac{6Bg^2}{m|C|}.
 \tag{PB7}
\end{equation}
The right side has upper exponent $\max(2h+G_0+F_0-1,h-G_0,h+2G_0-1)+\varepsilon<0$. Thus $|k'|\ge1/2$. Retaining $|CP|$ in the second term of the bound for $|k'|$ gives
\begin{equation}
 |k'|\le44gB^2/m+12g^2|CP|/m+B^2/g^2+8B|C|/g .
 \tag{PB8}
\end{equation}
Indeed $Z/v\le1/(4g^2)+2g/m$ and $u/v\le1/(2g)$. The sum of all terms except the second is below $1/4$ since
$\max(G_0+2h-1,2h-2G_0,2h-F_0-G_0)+\varepsilon<-.008$.
Consequently
\begin{equation}
 m\le48g^2|CP|,\qquad (\log|C|)/L>.057420,\qquad F_0<.15789 .
 \tag{PB9}
\end{equation}
For the second bound use $1-h-2G_0-\varepsilon$, and for the third use $f\le96B^2g^2/m$.

If $r=0$, then $3u^2|P|\le B+|C|(3az+f)$ and $3az+f\le4m/f^2$. Thus $|P|\le3Bg/m+24Bg/f^3\le27Bg/f^3$. This would imply $mf^4\le2592B^2g^3$, whereas $2h+3G_0-1-4F_0+\varepsilon<-.033$. Hence
\begin{equation}
 1\le |r|\le4|P|f/g\le4Bf/g .
 \tag{PB10}
\end{equation}

The exchanges (PB3) preserve pairwise coprimality by F, lines 1848--1854, and give
\begin{equation}
 aw=f^2+z^2,\qquad zx=f^2+w^2,\qquad \gcd(f,x)=1 .
 \tag{PB11}
\end{equation}
Whenever $f^5<m$, as follows here from (PB9), the bounds following (PB5) give
\begin{equation}
\begin{gathered}
 \frac{\sqrt m}{81 f^{5/2}}\le w\le\frac{6\sqrt m}{f^{5/2}},\qquad
 x\le2^9\left(\frac{f^{7/2}}{\sqrt m}+\frac{\sqrt m}{f^{7/2}}\right),\\
 |S|\le104B^2\sqrt{f/m},\qquad |J|,|K|\le2^{40}B^2/f^2 .
\end{gathered}\tag{PB12}
\end{equation}
For $w$ use the bounds on $z$ and $a$ in the first equality of (PB11). Then the two terms bounding $x$ have coefficients at most $9$ and $324$ respectively. In the first signed identity following (PB5) put $z=3fw-x$ and $Q=r-3fC$. This gives
\begin{equation}
 Jx=32wCr-fS-3fw(K-J+32C^2).
 \tag{PB13}
\end{equation}
Divide the sum of $|Jx|,32|wCr|,|fS|$ by $fw$. By (PB5), (PB10) and (PB12) the quotient is at most
\[
 2^{60}B^2\left(\frac{1}{fg}+\frac{f^3}m+\frac1{f^4}\right)<1 .
\]
The two contributions from $|Jx|$ have coefficient at most $81\cdot2^{49}$. The largest exponent before constants is $\max(2h-F_0-G_0,2h+3F_0-1,2h-4F_0)<-.008$. Since $K-J+32C^2$ is an integer,
\begin{equation}
 K=J-32C^2,\qquad Jx+fS=32wCr .
 \tag{PB14}
\end{equation}
Dividing by $32w$ and using $|r|\ge1$ gives $|C|\le2^{60}B^2(f^4/m+1/f^3)$. The second term is less than $|C|/2$ by (PB9) and $2h-3F_0+\varepsilon<.015$. Hence
\begin{equation}
 m|C|\le2^{61}B^2f^4,\qquad F_0>.15670,\qquad G_0>.36304 .
 \tag{PB15}
\end{equation}
The last two inequalities follow in turn from $(1+.057420-2h-\varepsilon)/4>.15670$ and $(1+.15670-2h-\varepsilon)/2>.36304$, using (PB9).

\subsection{A square and a cubic divisibility}

Define $t=(4rH-J-K)/f$. This is twice F's $t_0$ at lines 2582--2594. The second signed identity after (PB5), with $a=3fz-w$, gives $t=12CH+3(fS-Jz)/w$. By (PB14), $fS-Jz=32wCr-3fwJ$. In particular $t$ is integral. Put
\begin{equation}
\begin{aligned}
 t&=12CH+96Cr-9fJ,\qquad y=t-96Cr,\\
 D&=3Ct-9rJ,\qquad 12CH=9fJ+y,\\
 fD&=rt-6CJ+96C(C^2-r^2).
\end{aligned}\tag{PB16}
\end{equation}
For the last equality use $ft=4rH-J-K$ and eliminate $H$ and $K$. The third signed identity after (PB5), multiplied by $144C^2$, reads
\[
 (9fJ+y)^2+72CQ(9fJ+y)+72C^2K+576C^4+1728fC^3Q-216C^2aS=0 .
\]
Insert $Q=r-3fC$, $a=9f^2w-3fx-w$ and $K=J-32C^2$. This yields
\begin{equation}
\begin{aligned}
 0&=81f^2 V+fP_1+P_0,\\
 V&=J^2-24C^2J-64C^4-24C^2wS,\\
 P_1&=18Jy+648CrJ-216C^2y+1728C^3r+648C^2xS,\\
 P_0&=y^2+72Cry+72C^2J-1728C^4+216C^2wS .
\end{aligned}\tag{PB17}
\end{equation}
The following table gives upper exponents, rounded upwards.
\begin{equation}
\begin{array}{c|ccccc}
 &C&r&S&J,K&x\\\hline
 &.058605&.010160&.009560&.117210&.052630\\[3pt]
 &w&t&y&D&V\\\hline
 &.108260&.068780&.068790&.019130&.029360
\end{array}\tag{PB18}
\end{equation}
For the first six entries take, in order,
\[
 h-F_0,\quad h+F_0-G_0,\quad 2h+(F_0-1)/2,\quad 2h-2F_0,\quad
 (7F_0-1)/2,\quad (1-5F_0)/2,
\]
adding $\varepsilon$ to each. Here $7F_0>1$. For $t$ the numerator in its definition costs at most $\max(.010160+h,.117210)+\varepsilon$ in the exponent. Subtract $.15670$ and use (PB16) for $y$. For $D$ the upper bound is
\[
 \max(.010160+.068780,\ .058605+.117210,\ 3\cdot.058605,\
 .058605+2\cdot.010160)-.15670+\varepsilon .
\]
The largest sums for products in $P_1$ and $P_0$ are $.186000$ and $.235030$, respectively. Thus one may take $.18601$ and $.23504$ for the two upper exponents. Dividing by $f$ and $f^2$ as in (PB17) gives the bound on $V$.

By (PB16)--(PB17), $C\mid D^2-81r^2V$. But the upper exponent for the difference is at most $\max(2\cdot.019130,2\cdot.010160+.029360)+\varepsilon<.057420$. By (PB9),
\begin{equation}
 D^2=81r^2V .
 \tag{PB19}
\end{equation}
Now $C^2\mid D^2-81r^2J^2=9C^2t^2-54CrJt$, so $C\mid54rJt$ and $C\mid6Dt$. Multiplying by $r$ and using $rt\equiv fD\pmod C$ gives $C\mid6fD^2$. On the other hand, $Dx\equiv9rfS\pmod C$ by (PB14). Multiplying by $6D^2$ gives $C\mid6D^3x$. Since $\gcd(f,x)=1$,
\begin{equation}
 C\mid6D^3 .
 \tag{PB20}
\end{equation}
It follows that $D=0$, since $3\cdot.019130+\varepsilon<.057420$. We have $Ct=3rJ$ and $rt=6CJ-96C(C^2-r^2)$. Eliminating $t$ gives $(2C^2-r^2)J=32C^2(C^2-r^2)$, hence
\begin{equation}
 (2C^2-r^2)K=-32C^4 .
 \tag{PB21}
\end{equation}
Reducing $8(2C^2)^2$ modulo $2C^2-r^2$ shows that this divisor divides $8r^4$. But $r\ne0$ and $4\cdot.010160+\varepsilon<2\cdot.057420$, so
\begin{equation}
 0<8r^4<2C^2-r^2 .
 \tag{PB22}
\end{equation}
This proves (PB2) subject only to the estimate used in (PB7).

\heading{The product estimate before the swap}
We prove $|CP|\ge2^{-10}g/f$ under (PB5)--(PB6), without the gap hypothesis at F, lines 2489--2492. When $r\ne0$ this follows from $|P|\ge |r|g/(4f)$ and $|C|\ge1$. When $r=0$ we have $Q=-3fC$. Reduce the first two signed identities after (PB5) modulo $f$. The first gives $f\mid Jz$, whence $f\mid J$, and the second gives $f\mid wK$, whence $f\mid K$.

If $F_0>.16$ the estimates following (PB5) give
\begin{equation}
 (|J|+|K|)/f\le2^{40}B^2(f^2/m+1/f^3)<1 ,
 \tag{PB23}
\end{equation}
since $2h+.40-1<-.16$ and $2h-.48<-.049$. Thus $j=k=0$. The first two identities give $s=-48wC^2$ and $H=24Cf$. The third gives $3as=108C^2f^2+4C^2>0$, a contradiction.

If $F_0\le.16$, then $f^5<m$, so (PB11)--(PB13) hold directly. The term $32wCr$ is zero. The sum of $|Jx|$ and $|fS|$ divided by $fw$ has upper exponent $\max(2h+.48-1,2h-4\cdot.138790)+\varepsilon<-.089$. Thus $K-J+32C^2=0$ and $f\mid32C^2$. As $az\ge m/(27f^2)>B$, the equation for $r$ after (PB5) gives
\begin{equation}
 3u^2|P|\ge2|C|az,\qquad
 |CP|\ge\frac{10C^2g}{81f^2}\ge2^{-10}g/f .
 \tag{PB24}
\end{equation}
Here the middle inequality uses $u^2\le m/(5g)$. This completes the proof of (PB2).

\subsection{The second region}

We next show
\begin{equation}
 7/17\le A\le 5/12,\qquad 3/10\le U'\le4/13
 \quad\Longrightarrow\quad \eta>.21530 .
 \tag{TB1}
\end{equation}
Again assume $\eta\le.21530$. By (PB1), (PB3)--(PB5) and F, lines 1864--1868,
\begin{equation}
 .166666<F_0<.176471,\qquad G_0>.384615 .
 \tag{TB2}
\end{equation}
In particular $f^5<m$. If $r=0$ then $f\mid J,K$ as before, so (PB23) gives the same contradiction. Hence
\begin{equation}
 1\le|r|\le4|P|f/g,\qquad G_0<.391773,\qquad g>f^2 .
 \tag{TB3}
\end{equation}
Indeed $G_0\le h+F_0+\varepsilon$ and $2F_0<G_0$. In (PB8) the three terms apart from $12g^2|CP|/m$ still sum to less than $1/4$ since $\max(G_0+2h-1,2h-2G_0,2h-F_0-G_0)+\varepsilon<-.1$.
If $k'=0$, use (PB7) with $CP\ne0$ by (TB3). Its last two terms sum to less than one since $h-G_0<-.16$ and $h+2G_0-1<-.00115$. Thus $m|CP|\le8B^2g^2$, giving $m\le32B^2fg\le128B^3f^2$. This is impossible since $3h+2F_0<.99885$. Therefore $|k'|\ge1/2$ and
\begin{equation}
 m\le48g^2|CP| .
 \tag{TB4}
\end{equation}

Use (PB11)--(PB13) again. The three upper exponents before constants are bounded by $\max(2h-F_0-G_0,2h+3F_0-1,2h-4F_0)<-.039$. Thus
\begin{equation}
 K=J-32C^2,\qquad Jx+fS=32wCr .
 \tag{TB5}
\end{equation}
Set $X=B/f$. By (TB3), $|r|\le4X$, and $|C|\le2X$, $|J|+|K|\le2^{41}X^2$. The integer $t$ of (PB16) satisfies $|t|\le2^{42}|r|X$ by its definition and $X/f<1$. Consequently
\begin{equation}
 |fD|=|rt-6CJ+96C(C^2-r^2)|\le2^{50}X^3<f ,
 \tag{TB6}
\end{equation}
since $3h-4F_0<-.0207$. This time we get $D=0$ directly. As in (PB21), $2C^2-r^2$ divides $8r^4$ and is nonzero since $C\ne0$. Hence $2C^2\le r^2+8r^4$, giving $|C|\le3r^2$. By (TB4) and (TB3),
\begin{equation}
 m\le144g^2r^2B\le2304B^3f^2 .
 \tag{TB7}
\end{equation}
Again $3h+2F_0<.99885$, which proves (TB1).

\heading{Use in the rank calculation}
By the descent recursion of F, lines 11--21 and 2992--3002, the closed rectangles with word pairs
$(0100,101111110)$ and $(01010,10110)$ are respectively
\[
 [5/12,3/7]\times[7/22,8/25],\qquad
 [7/17,5/12]\times[3/10,4/13].
\]
In each, the larger coordinate must be $A$. Thus in mode 0 the lower endpoints for $E$ in those two rectangles, originally $699901/3300000$ and $.20899$, can both be replaced by $.215299$. Interchanging the triples preserves the norm, and the bounds apply also at every shared endpoint. All other rectangles retain their previous lower endpoints.

\begin{plate}{Ordered insertion at $19/31$}{The word $\mathsf{RLRLLR}$ and the four Vieta exchanges of (PB3)}
\begin{tikzpicture}[x=1cm,y=-1cm,text=ink,inner sep=0pt,outer sep=0pt,
   lab/.style={font=\sffamily\small\bfseries,text=pine,anchor=west},
   col/.style={font=\sffamily\small,text=ink!80!white},
   endpt/.style={font=\normalsize},midpt/.style={font=\large\bfseries,text=pine},
   pass/.style={draw=ink!25!white,line width=.55pt},
   insert/.style={draw=pine,line width=.95pt,-{Stealth[length=2.0mm,width=1.5mm]}}]
\path[use as bounding box] (0,0) rectangle (16,17.4);
\node[lab] at (.05,.25) {01\quad Insert the ordered product};
\node[anchor=west] at (.05,1.04)
 {$X=RL=\begin{pmatrix}2&1\\1&1\end{pmatrix}$};
\node[anchor=west] at (4.53,1.04)
 {$Y=R^2L^2=\begin{pmatrix}5&2\\2&1\end{pmatrix}$};
\node[anchor=west] at (9.6,1.04) {$R=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad L=R^{\mathsf T}$};
\node[anchor=west] at (.05,1.99)
 {At the mediant insert $XY$. Keep $(XY,Y)$ for $\mathsf R$ and $(X,XY)$ for $\mathsf L$.};
\node[col] at (.84,2.84) {Left};
\node[col] at (4.10,2.84) {Mediant};
\node[col] at (7.36,2.84) {Right};

\node[col] at (9.05,2.84) {Symbol};
\node[col,anchor=east] at (15.83,2.84) {Upper right entry of $XY$};
\draw[pass] (.05,3.21) -- (15.94,3.21);
\fill[mist] (.06,10.72) rectangle (15.94,11.70);
\foreach \i/\leftend/\middleend/\rightend/\val in
{0/0/{1/2}/1/5,1/{1/2}/{2/3}/1/29,2/{1/2}/{3/5}/{2/3}/433,
3/{3/5}/{5/8}/{2/3}/37\,666,4/{3/5}/{8/13}/{5/8}/48\,928\,105,
5/{3/5}/{11/18}/{8/13}/63\,557\,570\,729,
6/{11/18}/{19/31}/{8/13}/9\,329\,254\,482\,520\,315\,202}{
 \pgfmathsetmacro{\yy}{3.83+1.23*\i}
 \node[endpt] at (.84,\yy) {$\leftend$};
 \node[midpt] at (4.10,\yy) {$\boldsymbol{\middleend}$};
 \node[endpt] at (7.36,\yy) {$\rightend$};
 \node[anchor=east] at (15.83,\yy) {$\val$};
}
\foreach \i/\side/\sgn in {0/R/-1,1/L/1,2/R/-1,3/L/1,4/L/1,5/R/-1}{
 \pgfmathsetmacro{\yy}{3.83+1.23*\i}
 \draw[insert] ({4.10+.91*\sgn},{\yy+.34}) -- ({4.10+2.30*\sgn},{\yy+.87});
 \draw[pass] ({4.10-3.26*\sgn},{\yy+.40}) -- ({4.10-3.26*\sgn},{\yy+.83});
 \node[font=\sffamily\small\bfseries,text=ochre] at (4.10,{\yy+.615}) {\side};
}
\foreach \i/\name in {0/x,1/w,2/f,3/z,4/a,5/b,6/m}{
  \node[text=ochre] at (9.05,{3.83+1.23*\i}) {$\name$};
}
\node[lab] at (.05,12.30) {02\quad Sort the parents and exchange the roots};
\node[anchor=west] at (.05,13.03) {The last pair has $b=63\,557\,570\,729$ on the left and $a=48\,928\,105$ on the right.};
\foreach \i/\first/\second/\old/\fresh/\amount in
{0/a/b/m/f/433,1/f/a/b/z/37\,666,2/f/z/a/w/29,3/f/w/z/x/5}{
 \pgfmathsetmacro{\yy}{13.92+.71*\i}
 \node[anchor=west] at (.45,\yy) {$(\first,\second,\old)$};
 \draw[insert] (2.79,\yy) -- (4.34,\yy);
 \node[anchor=west] at (4.91,\yy) {$(\first,\second,{\color{ochre}\fresh})$};
 \node[anchor=west] at (8.60,\yy)
   {$ {\color{ochre}\fresh}=3\first\second-\old$};
 \node[anchor=east] at (15.83,\yy) {$\amount$};
}
\draw[pass] (.05,16.54)--(15.94,16.54);
\node[text=pine] at (8,17.04)
 {$f^2+w^2=zx\qquad 433^2+29^2=188\,330=37\,666\cdot5$};
\end{tikzpicture}
\caption{The arrows carry the inserted matrix to its new endpoint. The other endpoint stays fixed. Starting at the last line of the insertion gives a numerical check of the signs in (PB11) for one triple.}
\label{fig:siteplate}\end{plate}

\section{A smaller depth and a longer range of orders}\label{rankchange}

We now change the first system of the preceding argument. The two tangent estimates just proved let us decrease the depth in mode 0. A separate change lets the order of the recovered coefficients exceed the endpoint used to count source monomials. We give both changes because the second one affects the degree needed in the last cut.

Here F denotes Fang, Li, Liao and Tang \cite{FLLT}, with line numbers in their \texttt{Markov59.tex}. Use both orders of the two triples. We keep the descent, six terminal labels $\tau$, three equations $F(X)$ and nine columns in (E6)--(E7). Write $b_{\rm base}$ for the integer base, to reserve $b$ below for a binary exponent. Thus $T=L/\log b_{\rm base}$, $2^{200}\le T\le 2^{201}$, $L=\log(3m)>2^{1000}$ and
\begin{equation}
 \begin{gathered}
 c=10^9,\qquad \theta=.1327,\qquad \epsilon=.00035,\qquad n=d+1,\qquad P=p^d,\\
 (q_1,q_2,q_3)=(2\tau_3,2\tau_6,1),\qquad
 \xi_j=q_j+i,\qquad r_j=\lceil T(\xi_j+10^{-8})\rceil,\\
 \begin{array}{c|c|c|c|r|r|r|r}
 \text{mode}&\text{range}&E&i&d&g&q&a_T\\ \hline
 0&\eta<.4&\eta-10^{-6}&E+2\cdot10^{-6}&2561000&108&61&132825923\\
 1&\eta\ge .4&.39999&.40001&2400000&120&35&144700000
 \end{array}
 \end{gathered}\tag{RA1}
\end{equation}
The subscript in $a_T$ distinguishes the Taylor order from the real labels. The integer $q$ includes one specialization of seven rows. The depth $d$, the order $a_T$, and the degree bound proved below depend only on the mode, determined by the original tangent lattice. They can be fixed before the base and the nine columns. As in F 3093--3165, the column costs $\rho_j$ have sum $r\le r_0+10^{-7}$ with $r_0=1-i-E$. Write $\rho_j=r s_{\pi(j)}$ in the pivot order $\pi$. The probability vector $s$ is supported on $\mathcal J=\{3,\ldots,9\}$ in mode 0 and on $\mathcal J=\{1,\ldots,9\}$ in mode 1. When $r=0$ choose any such vector.

\subsection{Two endpoints in the rank estimate}
Use F's boxes with offsets $h_\ell$, half-widths $b_\ell$, strip half-widths $D_j$ and centre parameter $R$. Write $\mathcal F=\{3,\ldots,9\}$ and $\mathcal F_X=\{3,\ldots,6\}$. Put
\begin{equation}
 \begin{aligned}
 t_{\rm start}&=\left\lfloor c\left(3R+\sum_{\ell=7}^9(h_\ell-b_\ell)-\tfrac12\right)\right\rfloor-1,\\
 t_*&=7R+\sum_{\mathcal F}h_\ell+D_1+\theta,\qquad t_1=\lceil ct_*\rceil+10,\\
 t_{\rm end}&=t_1+a_T-\theta c.
 \end{aligned}\tag{RA2}
\end{equation}
The support calculation uses $t_1$ and the induction ends at $t_{\rm end}$. A source polynomial $Q(Y,X)$ has row weights $H_\ell$ with $w_\ell=H_\ell/P$ in the order $X_1,\ldots,X_6,Y_1,Y_2,Y_3$. The assertion replacing (E8) is
\begin{equation}
 \begin{gathered}
 \sum_\ell H_\ell<2^{40}P,\qquad
 t_{\rm start}\le\sum_{\ell=7}^9 w_\ell\le65c,\\
 \sum_{\mathcal F}H_\ell\le(t_1-\theta c-1)P
                       =(t_{\rm end}-a_T-1)P,\\
 H_1+H_2\le36cP,\qquad
 \text{level on the first two rows}\le2.0035dcP .
 \end{gathered}\tag{RA3}
\end{equation}
Its translate $S=Q(Y+F(X),X)$, with Witt addition, has weight below $2^{58}P$ and equation weights $w'_j$ in normalized units with sum at most $65c$. Let $\mathcal M$ bound $\sum_j\rho_jJ_{\pi(j)}/P$ for the increment monomials of $Q(Z_Y,X+Z_X)$, where $J_\ell$ are their row weights. For each step $t\mapsto t+v$ the replacement for (E9), with the same $0\le A_0<2^{240}$ for all monomials at that step, is
\begin{equation}
 \begin{aligned}
 \sum_{\ell=1}^6\tau_\ell w_\ell-i\sum_{\ell=7}^9w_\ell
      +i(t+v)+\mathcal M-A_0/T&\le -5000,\\
 \sum_j(r_j-d)w'_j-(v+1)\max_j r_j&\ge A_0 .
 \end{aligned}\tag{RA4}
\end{equation}

\heading{Data of the count}
Put $B_*=cP$, $a_*=d e^{-R}$ and $\omega=(\tau,-i,-i,-i)$. Write $A$ for the matrix with rows $\omega,\mathbf 1_{\mathcal F},s$. At a fixed centre use $h'=h$ and $C'=\max_{\mathcal J}h_\ell+D_2$. For a moving centre in mode 0 use $h'=h-(s-s^0)/2$ and $C'=s\cdot h'+D_2$ with $s^0$ as in F 4746--4758. Write $z_\ell=R+h'_\ell-H_\ell/B_*$. Let $\mathcal A$ be the region $|z_\ell|\le b_\ell$, $|(Az)_j|\le D_j$. Keep the original discrete enlargement of these inequalities in F 4200--4206. Set
\begin{equation}
 \begin{aligned}
 \mathcal T&=ER-\tau\cdot h'_X-i\sum_{\mathcal F_X}h'_\ell+
       \xi\cdot h'_Y-r_0 C'-\epsilon-i\theta-D_0-iD_1,\\
 \Omega&=\xi\cdot(R\mathbf 1+h'_Y)-\mathcal T .
 \end{aligned}\tag{RA5}
\end{equation}
For a nonnegative $\Delta_1$ to be fixed below we eliminate every output monomial with $\xi\cdot z_Y\ge\mathcal T-\Delta_1$ in its own deficit coordinates. Every survivor therefore has $\sum_j\xi_j w'_j>c(\Omega+\Delta_1)$.

Use F 4221--4270 for the mass comparison. In particular, on an entry of the shear with nonzero coefficient, the mass $\exp(-\mathcal L/B_*+a_*r_*\cdot z)$ cannot decrease. Here $\mathcal L$ is total level and $r_*$ consists of the six tilt degrees and their three upper degrees for $F(X)$. A strict excess of source mass over bad output mass therefore gives some threshold at which more source columns than bad output rows remain. Bad rows below the threshold vanish on those columns. The kernel supplies nonzero $Q$. We next check the changes to this strict comparison.

\subsection{A smaller loss in the source integral}
At fixed row weights apply (E11) to the two retained rows. The positive exponents are independent floored exponentials before conditioning, with the first components absorbing the remaining weights. The level deletion is an increasing event. The nonnegative slack conditions are decreasing, so conditioning does not increase its probability. They have positive probability since the positive exponents can all vanish. Thus the relative loss at every tuple and also in their tilted sum is bounded by
\begin{equation}
 \exp\{d[-.0035\lambda+\lambda^2/(1-\lambda)]\}<.001,\quad
 \lambda=.0017,\quad d\ge2400000 .
 \tag{RA6}
\end{equation}
Charge less than $1/999$ in logarithmic loss in addition to F's full $.001$ for rounding, translation and their original level deletion.

For the continuous lower bound of F 4320--4356 put
\[
 u_\ell=e^{z_\ell-h'_\ell-R},\qquad x'_\ell=e^{b_\ell-h'_\ell-R},
 \qquad t'_\ell=a_*e^{-h'_\ell}.
\]
Normalize $\mathbf1_{\mathcal A}\exp[-\sum_\ell t'_\ell(\cosh z_\ell-1)]$ to a probability $\mu$. The region is centrally symmetric and contains a neighbourhood of zero. Before replacing any widths, apply
$\log(1-u)\ge-u-u^2/[2(1-x')]$ for $0<u\le x'<1$. After extracting $\exp(-\sum t'_\ell)$ and the kernel just normalized, the linear terms in $u_\ell$ and the tilt leave the odd exponent $a_*r_*\cdot z-\sum_\ell t'_\ell\sinh z_\ell$. It has mean zero. Jensen's inequality for the exponential therefore bounds the additional logarithmic loss by
\begin{equation}
 \sum_\ell\frac{d(x'_\ell)^2}{2(1-x'_\ell)}
           \mathbb E_\mu e^{2(z_\ell-b_\ell)}
 \le \sum_\ell\frac{d(x'_\ell)^2}{(2+4b_\ell)(1-x'_\ell)} .
 \tag{RA7}
\end{equation}
Every marginal is even and log concave by the slice argument in F 4379--4398, hence nonincreasing on the positive half. The average of the increasing function $\cosh(2z)$ on this half is at most its uniform average, by integrating the product of the oppositely signed differences of the density and function at two points. With $B=b_\ell$ this gives
\[
 \mathbb E_\mu e^{2(z_\ell-B)}
 \le e^{-2B}\frac{\sinh(2B)}{2B}
 =\frac{1-e^{-4B}}{4B}\le\frac1{1+2B}.
\]
For the last inequality $1+2B-(1-2B)e^{4B}$ has zero value and first derivative at zero and second derivative $32Be^{4B}\ge0$.

Set $x_\ell=e^{b_\ell-h_\ell-R}$. Use (RA7) with $x_\ell$ at the fixed centre. At the moving centre $x'_\ell\le e^{1/2}x_\ell$ and the widths of the boxes have not changed. Since $x_\ell<.004$ and $e<2.719$, the difference between the charges is at most
\begin{equation}
 C_{\rm add}=\sum_{\ell\in\mathcal F}
       \frac{1.735\,d x_\ell^2}{(2+4b_\ell)(1-2x_\ell)} .
 \tag{RA8}
\end{equation}
Indeed $e/(1-2x)-1\le1.735/(1-2x)$ in this range. This bound is constant on the rectangle.

\heading{Integral widths}
At the original centre write $t=a_*e^{-h_\ell}$ and $s_1=b_\ell/12$. In addition to the bounds of F 4420--4440, Jensen's inequality on twelve equal positive subintervals gives
\begin{equation}
 \int_{-b_\ell}^{b_\ell}e^{-t(\cosh z-1)}\,dz
 \ge 2s_1\sum_{\nu=1}^{12}
 \exp\!\left[-t\left(
 \frac{\sinh(\nu s_1)-\sinh((\nu-1)s_1)}{s_1}-1\right)\right].
 \tag{RA9}
\end{equation}
Use this option when $h_\ell\ge1$ or the upper enclosure of $\phi=t(2\sinh(b_\ell/2))^2/2$ is below 6. Drop summands whose positive exponent cost has upper endpoint at least 20. Take the largest certified lower width. With these widths $I_\ell$ set $W_{j\ell}=A_{j\ell}I_\ell/(2D_j)$ and $K(s)=\det(1+WW^{\mathsf T})$. The lower bound $\prod I_\ell/\sqrt{K(s)}$ increases with each width by F 4407--4415. For a moving centre use the same contraction of the original widths as in F 4641--4656. No contraction was made in the probability calculation (RA7).

\subsection{Rectangle certificate and step lengths}
Use the table at F 2--1556, leaving both descent depths in every row unchanged. In mode 0 subtract $379283$ from each integer encoding $10^7R$. Also change the lower endpoint $E_0$ for $E$ on exactly the following two closed rectangles.
\begin{equation}
\begin{array}{cc|cc|cc}
 u&v&A&U'&\text{old }E_0&\text{new }E_0\\\hline
 0100&101111110&[5/12,3/7]&[7/22,8/25]&699901/3300000&.215299\\
 01010&10110&[7/17,5/12]&[3/10,4/13]&.20899&.215299
\end{array}\tag{RA10}
\end{equation}
The words $u,v$ here are the two branch labels in the certificate. On each rectangle the first interval lies strictly above the second. Thus the preceding tangent bounds apply to every represented collision, including boundary points. For the other order of the branches continue to use the bounds of F on every unmodified rectangle. The partition is unchanged.

Use the fixed and moving comparisons at F 4561--4694, passing to the vertices before completing the square in the moving comparison. Their use of convexity is preserved because (RA7) at the original centre and (RA8) are constant on each rectangle, and the original widths chosen using (RA9) are also fixed there. Denote the resulting lower score before the step charge and the two logarithmic losses by $S_0$. Take
\begin{equation}
 \Delta_1=\min\{.22,(S_0-.0021)/a_*^{\rm hi}\},\qquad
 S_0-a_*\Delta_1-.001-1/999>0 ,
 \tag{RA11}
\end{equation}
where $a_*^{\rm hi}$ is the upper enclosure for $a_*$. The test $S_0>.01$ on every rectangle makes $\Delta_1$ positive. Thus the mass comparison is strict and gives $Q$ with (RA3) and the stated translated support by the original strip bounds of F 4815--4843 applied with $t_1$.

Let $\bar q$ be the maximum of the three $q_j$ over all slope vertices. For $x=t_1-t$ use the following step, shortened if needed to end exactly at $t_{\rm end}$.
\begin{equation}
 v=\min\left\{
 \left\lfloor\frac{11c}{\bar q+.400011}\right\rfloor,\
 \min_{\lambda\in\{E_0+.000002,.40001\}}
 \left\lfloor\frac{(.000325+\Delta_1)c+\lambda x}
                   {\bar q+2\lambda+.000001}\right\rfloor
 \right\}.
 \tag{RA12}
\end{equation}
In particular $x$ may be negative. The fractional linear function has a positive denominator and derivative of constant sign or zero, for either sign of $x$. The displayed interval contains $i$ in both modes.

\heading{Finite checks}
The certificate retains F's rational intervals rounded out to multiples of $10^{-24}$ and its exact partition test in each mode. In the new step calculation use rational arithmetic. Starting with $x=t_1-t_{\rm start}$ iterate $x\gets x-v$ for $q-1$ steps without shortening. Check nonnegativity at each step. The last column gives the minimum of $-x$ after these steps over the whole mode.
\begin{equation}
 \begin{array}{c|r|r|r|r|r}
 \text{mode}&\text{boxes}&\lfloor 10^6\min S_0\rfloor&
 \text{moving}&q-1&\min(-x)\\\hline
 0&1124&11914&365&60&125923\\
 1&4&5392702&0&34&35566199
 \end{array}
 \tag{RA13}
\end{equation}
For the two rows of (RA10) the scores exceed $.424226$ and $1.886712$, respectively. The maximum $t_1$ is $86726747910$. The original stopping rule tested separately in the certificate gives 64 and 34 as its step limits. For (RA12) the increases required by (RA1)--(RA2) are $125923$ and $12000000$, so the last column suffices. Stop at the first crossing, with the indicated shortening. Zero increments before crossing would repeat forever at the same $x$ and cannot occur. Both new endpoints are below $2^{40}$.

\begin{plate}{Two rectangles in the slope partition}{How (PB2) and (TB1) change the mode 0 rank test at $d=2\,561\,000$}
\begin{tikzpicture}[x=1cm,y=-1cm,text=ink,inner sep=0pt,outer sep=0pt,
   lab/.style={font=\sffamily\small\bfseries,text=pine,anchor=west},
   col/.style={font=\sffamily\small,text=ink!80!white},
   guide/.style={draw=ink!25!white,line width=.47pt},
   axis/.style={draw=ink!68!white,line width=.66pt},
   seg/.style={line width=1.3pt,-{Stealth[length=2.6mm,width=2.1mm]}}]
\path[use as bounding box] (0,0) rectangle (16,17.45);
\node[lab] at (.05,.22) {01\quad Locate the two closed rectangles of (RA10)};
\node[anchor=west] at (.05,.98)
 {$A=\log(3a)/\log(3m),\qquad U'=\log(3u)/\log(3m)$};
% Both scales are 275 cm per unit. The lower left corner is (.408,.298).
\begin{scope}[shift={(1.65,8.64)}]
 \draw[axis,-{Stealth[length=1.9mm]}] (0,0)--(6.94,0);
 \draw[axis,-{Stealth[length=1.9mm]}] (0,0)--(0,-6.62);
 \node at (7.34,0) {$A$};
 \node at (0,-7.03) {$U'$};
 \foreach \xx/\yy/\labeltext in {1.035294/2.665385/{7/17},2.383333/6.05/{5/12},5.657143/6.05/{3/7}}{
  \draw[guide] (\xx,0) -- (\xx,-\yy);
  \node[font=\small] at (\xx,.455) {$\labeltext$};
 }
 \foreach \yy/\xx/\labeltext in {.55/2.383333/{3/10},2.665385/2.383333/{4/13},5.55/5.657143/{7/22},6.05/5.657143/{8/25}}{
  \draw[guide] (0,-\yy) -- (\xx,-\yy);
  \node[anchor=east,font=\small] at (-.32,-\yy) {$\labeltext$};
 }
 \filldraw[fill=pine!25!white,draw=pine,line width=1.12pt]
   (2.383333,-5.55) rectangle (5.657143,-6.05);
 \filldraw[fill=ochre!17!white,draw=ochre,line width=1.12pt]
   (1.035294,-.55) rectangle (2.383333,-2.665385);
 \draw[pine,line width=.85pt] (5.657143,-5.80) -- (7.85,-5.80);
 \draw[ochre,line width=.85pt] (2.383333,-1.62) -- (7.85,-1.62);
\end{scope}
\node[lab] at (9.89,2.84) {I\quad Bound from (PB2)};
\node[anchor=west] at (9.89,3.51) {$\mathtt{0100}\ \times\ \mathtt{101111110}$};
\node[anchor=west] at (9.89,4.25) {$E_0\colon\ \frac{699901}{3300000}\ \longrightarrow\ .215299$};
\node[lab,text=ochre] at (9.89,7.02) {II\quad Bound from (TB1)};
\node[anchor=west] at (9.89,7.69) {$\mathtt{01010}\ \times\ \mathtt{10110}$};
\node[anchor=west] at (9.89,8.43) {$E_0\colon\ .20899\ \longrightarrow\ .215299$};
\draw[guide] (.05,9.70) -- (15.94,9.70);
\node[lab] at (.05,10.29) {02\quad Recompute the lower score $S_0$};
\node[anchor=west] at (.05,11.03)
 {Only the lower endpoint $E_0$ changes in each comparison. Both new scores exceed $.01$.};
\draw[axis] (1.69,15.27) -- (15.55,15.27);
\foreach \xx/\value in {2.60/0,5.80/.5,9.00/1,12.20/1.5,15.40/2}{
 \draw[guide] (\xx,15.13) -- (\xx,15.27);
 \node[font=\small] at (\xx,15.70) {$\value$};
}
\foreach \row/\yy/\oldx/\newx/\oldvalue/\newvalue/\paint in
 {I/12.53/2.493923/5.315051/{-.016575}/{.424226}/pine,
 II/14.28/2.724847/14.674962/{.019507}/{1.886712}/ochre}{
 \node[lab,text=\paint] at (.32,\yy) {\row};
 \draw[seg,\paint] (\oldx,\yy) -- ({\newx-.17},\yy);
 \draw[draw=\paint,fill=white,line width=1pt] (\oldx,\yy) circle [radius=.112cm];
 \fill[\paint] (\newx,\yy) circle [radius=.116cm];
 \node at (\oldx,{\yy+.51}) {$\oldvalue$};
 \node[text=\paint] at (\newx,{\yy-.51}) {$\boldsymbol{\newvalue}$};
}
\draw[draw=ink,fill=white,line width=1pt] (1.33,16.68) circle [radius=.112cm];
\node[col,anchor=west] at (1.76,16.68) {Original endpoint};
\fill[ink] (6.24,16.68) circle [radius=.116cm];
\node[col,anchor=west] at (6.67,16.68) {New endpoint};
\node[col,anchor=east] at (15.55,16.68) {Rounded down to six places};
\end{tikzpicture}
\caption{The first rectangle fails the test in (RA11) at the old endpoint. The new scores use the same depth in both comparisons. The smallest score among all $1\,124$ rectangles in mode 0 is now at least $.011914$ and occurs elsewhere.}
\label{fig:boxplate}\end{plate}

\subsection{The prices and the extra derivatives}
For each actual step put
\begin{equation}
 A_0=\left\lfloor T\{c(\Omega+\Delta_1-10^{-6})
                   -v(\bar q+i+2\cdot10^{-8})\}\right\rfloor .
 \tag{RA14}
\end{equation}
Using $\sum q_j=1+\sum\tau_\ell$, the expression for $\Omega$ is
\[
 R(1+\textstyle\sum\tau_\ell+3i-E)+\tau\cdot h'_X+
 i\sum_{\mathcal F_X}h'_\ell+r_0C'+\epsilon+i\theta+D_0+iD_1 .
\]
With $R\in[9,13]$, $h'_\ell\in[-1,6.5]$, $C'\in[-1,3.5]$, $0\le r_0\le.61$, $i\ge.205102$ and $\sum\tau_\ell\le4$, we have $11.18<9+14i-.61\le\Omega<130$. The cap in (RA12) pays at most $11c$ inside the braces, so $0\le A_0<2^{240}$. Use $r_j-d\ge T\xi_j$, $\max r_j\le T(\bar q+i+2\cdot10^{-8})<3T$ and the strict output inequality after (RA5). The extra unit in $v+1$ costs less than $3T<10^{-6}cT$. This proves the second price in (RA4).

For the first price take $\mathcal M=cr(R+C'+9/B_*)$ from the third strip as in F 4836--4843. In the identity
\[
 R(\textstyle\sum\tau_\ell-3i)+\tau\cdot h'_X-i\sum_{\ell=7}^9 h'_\ell
 + D_0+i t_*+r_0(R+C')-\Omega=-\epsilon
\]
use $t=t_1-x$. The first strip and (RA14) bound the first left side of (RA4), divided by $c$, by
\begin{equation}
 -\epsilon-\Delta_1-ix/c+(\bar q+2i+2\cdot10^{-8})v/c+.00002
 \le -.000005 .
 \tag{RA15}
\end{equation}
Indeed $R+C'<17$, so the excess above $r_0$ costs at most $17\cdot10^{-7}$. The other costs are $10^{-6}$ from (RA14), at most $100/c$ for the strip and endpoint roundings and $1/(Tc)$ for the floor. The allowance also covers the log label error of F 4892--4895. The final inequality follows from (RA12) at $\lambda=i$, since $\epsilon-.000325-.00002=.000005$. Both tests remain valid on shortening $v$, using (RA14) afresh.

In F 8117--8256, the second price still supplies $u_0^{A_0P}$ for every term requiring division. Indeed a nonlinear remainder uses at least two units of increment weight per unit contributed. In the high part, of weight at least $t$, fewer than $v$ units can come from such remainders at total increment weight below $t+v$. Less than one further unit comes from the error rows in the terms still requiring division. On the close set the first price now gives at F 8218 the bracket
\begin{equation}
 -5000T+2^{42}(n+2+2^{28}T/L)+2^{240-80}<-10T .
 \tag{RA16}
\end{equation}
Here $n<2^{22}$ and $L>2^{1000}$. In particular the two error terms added to $-5000T$ sum to less than $T$. The rough bound outside the close set and the ordered triangular substitutions still use $t+v<2^{40}$, the same $\mathcal M$ and the same total level allowances. The loss $2^{341}+2^{320}<2^{400}$ per step fits in the induction of F 8125--8256.

Over the algebraic closure of the residue field choose the seven frozen rows with nonzero specialization $f$ of $Q$, before choosing any valuation. With $|J|$ denoting increment weight divided by $P$, the coefficients of $D_J f$ for $|J|<a_T+1$ use additional weight at most $t_{\rm end}-a_T-1$ by (RA3). The total is strictly below $t_{\rm end}$. Thus F 8260--8280 gives, with the early ideal and factor of that argument,
\begin{equation}
 \delta_e(D_J f)^\chi\in\mathcal V_q\quad (|J|<a_T+1),
 \qquad \deg_w f\le36cP,\qquad \operatorname{level}(f)\le2.0035dcP .
 \tag{RA17}
\end{equation}
If fewer than $q-1$ steps are used, the intervening sets are nested. The specialization costs the final round. We shall use $|J|<a_T$ at the last cut, leaving the unit of order required in transferring these generators back to the early system.

\subsection{A single polynomial on the full family of discs}
Use unnormalized weights $w(J)=P|J|$ here, and put
\begin{equation}
 \begin{gathered}
 \gamma=36cP,\quad \Theta=a_TP,\quad A'=a_T-1000,\quad \Theta'=A'P,\\
 N_1=\left\lceil2^{20}(2d+1)36c/a_T\right\rceil,\qquad
 p>\max\{D,(N_1+2)^{2d+1}\}.
 \end{gathered}\tag{RA18}
\end{equation}
The value of $D$ below is fixed independently of the prime. A disc in F 8497--8507 has centre $x$, size bound $\log\nu(x_{\ell j})\le p^j\sigma$, and radius $e^{-\rho}$, with $\sigma,\rho\ge0$. On the family of all such discs satisfying $\max_J(\log\nu(D_J f(x))-\rho w(J))\le\gamma\sigma-\Theta\rho$, we need a common nonzero scalar polynomial.

Apply the four elimination inputs of F 8521--8554 as follows. First take the two positions of index zero and position $(1,1)$, a lower set omitting $2d-1$ positions. The initial eliminant ratio is below $p$ by (RA18). Removing $(1,1)$ then gives a nonzero first-coordinate polynomial in the ideal of derivatives of orders below $2d\gamma/N_1<1000P$. On the specified family each such derivative has type $(\gamma,\Theta')$ and level at most $2.0035dcP$ since translation does not increase level. The latter bound is integral and at least $d\Theta'$. The matrix estimate F 8555--8669 followed by reduction to order one gives a nonzero $R$ of type $(\kappa_0,1)$ with
\begin{equation}
 \kappa_0=2(2d+4)(2d+1)\frac{36c}{A'}
             \frac{(2.0035dc/A')^{2d}}{(d!)^2}\le K=2^k .
 \tag{RA19}
\end{equation}
Here $R$ now denotes a polynomial. Use
\begin{equation}
 \begin{gathered}
 b=\max(25723500,k+200),\qquad D=2^b,\\
 \begin{array}{c|r|r|r}
 \text{mode}& A'& k& b\\\hline
 0&132824923&27441759&27441959\\
 1&144699000&25123665&25723500
 \end{array}
 \end{gathered}\tag{RA20}
\end{equation}
Since $K<p$, $R$ uses only the first positions and has ordinary degree at most $K$. The constant coefficient in its disc estimate gives $\log\nu(R(x_{10},x_{20}))\le K\sigma-\rho$ simultaneously on the whole family. The denominator bound used later follows from $2^{17}K<D$.

For a rational check of (RA19), integrate $\log x$ from $5/2$ to $d+1/2$ and use midpoint concavity, keeping $2!$ exactly. As $(1+1/(2d))^{2d+1}>e$ and $4e^5/(5/2)^5>6$, this gives $(d!)^2\ge 6d(d/e)^{2d}$. Substitute $e<2.718281828459046$, from the series through degree 21 with tail at most $23/(22\cdot22!)$. To reproduce the upper comparison, form
\[
 \frac{2(2d+4)(2d+1)36c}{6dA'}
 \left(\frac{2.718281828459046\cdot2.0035c}{A'}\right)^{2d}
\]
by binary powering, rounding both inputs and every product upwards to 192 significant binary digits or retaining the exact rationals. Each result is at most $2^k$ in its row.

\section{Three ranges of orders at a common corner}\label{sec:three}
\subsection{Three kinds of positions}
A corner is a list of lower thresholds for the order and weight filtrations. We reduce the logarithm of the number of choices needed to retain a positive share of the detected dimension. Keep F for Fang, Li, Liao and Tang and S as in Section~\ref{inputs}. This replaces the corner argument at (E15). The polynomial test, including its multiplier, must obey three degree bounds.

Take $p_0,U_{\rm rel},P_*$ from the last three columns of (I1), reserving $U$ for the grid. Set $\ell=p_0+1$ in place of its first column. Use $k$ and $a_T$ from the preceding section. Put
\begin{equation}
\begin{aligned}
 b&=\max(25723500,k+200),\quad D=2^b,\quad J_f=400+\lceil(p_0 b+4096)/\ell\rceil,\\
 r_e&=1234+606q,\quad r=b+J_f+605q+940,\quad \rho=2^r,\quad N=\rho/2^{30},\\
 r_h&=27479259\ \text{or}\ 25145453 \quad\text{in modes 0 and 1 respectively},\\
 N_e&=2^{r_e},\qquad N_h=2^{r_h},\qquad N_f=N/16,\qquad D_c=2^{b-J_f+700}.
\end{aligned}\tag{MC1}
\end{equation}
Keep $J_e,\beta_e,\beta_f,\chi,B_0$ as in (E14). Both quotient calibrations survive since $B_0^\ell\ge 2^{4096} D^{p_0}$ and $\lceil6T\rceil B_0<\beta_f$. The degree bound $2^{230}B_0<\beta_f$ and the arity of a division are unchanged. Fix the digit index given below before selecting a prime.

Partition the retained positions $S$ as follows. The early part includes all four auxiliary rows. The full final rows are $\widetilde H,\widetilde{\widehat X}_1,\widetilde{\widehat X}_2$. The first-component part includes the two spare positions.
\begin{equation}
\begin{array}{c|l|c|c|c}
 &\text{positions}&\text{count}&\text{floor}&s_i\\\hline
 S_e&\text{early}&w_E=(g-2)d+g+4&N_e&2^{r_e+34-r}\\
 S_h&\text{positive final}&w_H=3d&N_h&2^{r_h+34-r}\\
 S_0&\text{first final}&w_0=13+2\ell&N_f&1
\end{array}\tag{MC2}
\end{equation}
These counts follow from F 5062--5078 with the two extra scalar auxiliaries of (E21)--(E27). Put $w=w_E+w_H+w_0$ and $w_f=n(g+17+2\ell)$. Use the total cap $(N_f-10w_f)\D$ and the caps $(N_e-10w_f)\D$ and $(N_h-10w_f)\D$ on $S_e,S_h$, respectively. Component $j$ weighs $p^j/P$ with $P=p^d$.

\subsection{A simultaneous choice of short intervals}
Separate prime choices for different periods would give no common corner. Take the single stage ultrafilter over $\mathbb Q$ in S, \texttt{Lift/FiltrationCone/GenericReduction} 42--81. At stage $(l,\mathfrak p)$ the degree-one unramified prime is $p$. The outer filter tends to infinity in $l$ and the inner one in $p$ for each such $l$. Impose
\begin{equation}
 l\ge12n\rho,\quad p\ge\rho^{10w_f} l!,\quad a\ge n,\quad
 \D=p^a l!/\rho,\quad \sigma=\rho\D,\quad q_i=s_i\sigma/2^{34},\quad R'=p^{a+1}.
 \tag{MC3}
\end{equation}
Here $q_i$ denotes the stage floor, distinct from a label in (E6). Include all fixed lower bounds on $p$ and exclusions in F 8429--8434. The power $a$ can grow after the prime is fixed. All windows below lie in $(1/l!,p/l!]$ since $\rho L_e=2^{r_e+33}$ for $L_i=s_i/2$. On side $i\in\{e,h,0\}$ start with the one-digit indicator $W_i$ of $(L_i,3L_i]$. Use $m_0=2^{300}$ distinct labels in each of three shared pools and each of $w$ private pools. All labels are independent uniform residues modulo $p^l$. They give one tuple on the same spectral module with normalized dimension one. Restriction to any fixed ordered pair of distinct labels is balanced and permutation transports steps and intersections (S, \texttt{ModP/SpectralMeasure/Laws} 120--131, \texttt{WittVanishing/JetDuality/Cell} 294--319).

The digit filtrations on this tuple admit a common splitting, so their numerical readings can be compared in one probability law. Take a finite list of steps in the resulting distributive lattice. Give each nonzero join-irreducible the dimension of that element minus that of its unique predecessor. Modularity gives the correct mass below each step. Intersection values determine the law. Extending to rational thresholds and using left continuity gives the readings, including atoms. The tail bounds give finiteness almost surely. The two inclusions
\begin{equation}
 [x\ge a]\cap[y\ge b]\subseteq[x\bx y\ge a+b]\subseteq[x\ge a]+[y\ge b]
 \tag{MC4}
\end{equation}
give numerical addition on this splitting. Integrating between two readings gives squared distance equal to their mean squared difference (S, \texttt{Foundations/Filtration/Sum} 71--85 and \texttt{Metric} 127--132, 208--210).

Use the same two independent uniform ternary symbols $U_1,U_2$ for all assignments. Each period has mass $\log 3$, so
\begin{equation}
 \operatorname{digitPoint}(W_i,U_t)=\operatorname{info}(U_t),\qquad
 \|\operatorname{info}(U_t)\|^2=\log3 .
 \tag{MC5}
\end{equation}
Independence gives joint full norm (S, \texttt{Lift/FullNorm/Rules} 409--420 and\allowbreak{} \texttt{Lift/DigitPoint/\allowbreak SmallIntegers} 189--196). Fix one finite pattern determining the symbols. At each stage add their residues to a uniform pair independent of this pattern. The result is uniform conditional on the pattern. For each assignment $ee,hh,00,e0,0e,h0,0h$, give the two inputs their respective weights. The coordinate projections are onto and every used input has its output weight. The two contractions of S, \texttt{Lift/DigitPoint/\allowbreak DigitFiltration} 608--666, 707--719, 764--785, exchange the reduced information points with the uniform readings in the limit. They add the weighted noise and project onto the translated pair or the pattern. They fix zero and commute with adding constants.

Since the contractions return the points, both preserve their distance. A monotone contraction preserving the pair distance preserves that meet and join. Applying this with each of two constants gives the same assertion for clipping to a closed interval (S, \texttt{FiltrationLiouville/ReductionWithNoise} 41--59, 130--189). This uses the two maps within each assignment. Their common limit for the clipped distances follows from (MC5).

For the $W_i$ reading $Z$ in units of $\sigma$ let $f(Z)=-1-2^{28}\min(-2^{-28},\max(-2^{-27},Z))$. Thus $0\le f\le1$. Let $A_i$ be the pool mean of $f$ and $D_{ij}$ the mean squared difference for distinct labels. Each $D_{ij}$ is $2^{56}$ times the squared clipped distance. Requiring the seven distances within $2^{-330}$ of their common limit makes every $D_{ij}$ differ by less than $1/m_0$ from the same number in $[0,1]$. These conditions have a common finite intersection in the stage ultrafilter. Expanding with diagonal terms separated gives, for $i=e,h$,
\begin{equation}
 \mathbb E (A_i-A_0)^2=D_{i0}-\frac{m_0-1}{2m_0}(D_{ii}+D_{00})<4/m_0 .
 \tag{MC6}
\end{equation}
Here $A_0$ is a pool average. No independence of the real readings has been used.

Divide $W_0$ by $\sqrt{\log3}$ for a centred unit reading $Z_0$. Truncate at $\pm2^{20}$ to obtain $Z'_0$. The normalized profile is dominated by $W_0$ and has full norm (S, \texttt{Lift/FullNorm/Rules} 69--81). For one digit and input, bound one, parameter 8, the radius $2^{18}+5+16<2^{20}$ in \texttt{WittVanishing/DigitHeight/ProjectionsAndTails} 140--175 gives limiting distance at most $2e^{-8}<1/2$. Use the $00$ projection with this smaller output and require distance below $1/2$ on one more stage set. Thus $1/2\le\mathbb E Z_0Z'_0\le2^{20}\mathbb E|Z_0|$. Each signed part has mean at least $2^{-22}$. By Cauchy--Schwarz the probability below $-2^{-27}$ is at least $(2^{-22}-2^{-27})^2>2^{-46}$. This gives score one in the original units. Therefore
\[
 \Pr(A_0\ge2^{-49})\ge2^{-46}-2^{-49},\qquad
 \Pr(|A_i-A_0|\ge2^{-50})<2^{102}/m_0=2^{-198}.
\]
On mass above $2^{-47}$ every shared pool has fraction at least $2^{-50}$ with $Z<-2^{-28}$. For $v=(\text{row},j)$ let $x_v,h_v$ read the first $j+1,j$ digits of its private label, and $y_v,u_v$ the first $n,1$ digits of a shared label, using the following raw profiles on their respective sides.

Put $K=2^{86}$. For one pool write $L=L_i$ and split its period into $K$ equal lengths. The following $K$ possible profiles are fixed before any stage is chosen.
\begin{equation}
\begin{aligned}
 t_j&=L+2Lj/K,\qquad B_j(\mu)=\mu\,\mathbf1_{(L,t_j]}(\mu),\\
 a_j&=1/t_j-1/t_{j+1}\quad(1\le j<K),\qquad a_K=1/t_K .
\end{aligned}\tag{MC7}
\end{equation}
Each $a_j$ is positive and their sum is at most $1/L$. On $(t_{k-1},t_k]$ the sum $\sum a_j B_j$ equals $\mu/t_k$. Its squared distance from $W_i$ is at most $4\log(3)/K^2<8/K^2$. The same distance holds in the first flat by the spectral product formula. For the numerical reading the probability of error at least $2^{-29}$ is at most $8\cdot2^{58}/K^2$. Losing more than a fraction $2^{-51}$ of any pool costs at most $3\cdot2^{-60}$ by Markov's inequality. On each surviving low column at least one $B_j$ has reading below $-L2^{-29}$, because all coefficients are positive. In stage units this implies
\begin{equation}
u_v<-2^{-30}s_i\sigma=-16q_i.\tag{MC8}
\end{equation}
Pigeonhole in each pool separately. A single $j$ per side works for at least $m_0 2^{-51}/K=2^{163}$ columns, more than are needed. Only these raw $B_j$ enter the actions. A scalar multiple of the old band on its old support would not satisfy the Witt action hypothesis.

\heading{Simultaneous range bounds} Every column reading $x,h,y$ has second moment at most $n(s_i\sigma)^2$. Each private row sum for $x$ or $h$ has second moment at most $m_0n(s_i\sigma)^2$ by orthogonality of the original symbols. Over all candidates, failure of absolute row sums below $m_0q_i$ or absolute entries below $2^{250}s_i\sigma$ costs respectively at most
\begin{equation}
2wKn\,2^{68}/m_0<2^{-92},\qquad (2w+3)Km_0 n\,2^{-500}<2^{-60}.\tag{MC9}
\end{equation}
Good mass exceeds $2^{-48}$. Averaging gives a label in each private pool with $h_v-x_v<2q_i$. Choose distinct second labels from the successful shared pools.

\begin{plate}{How the same low reading selects an interval}{From the constant indicator to an admissible profile in (MC7)--(MC8)}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,6.7){Four possible right endpoints};
\foreach \i/\t/\a in {1/1.5/{1/6},2/2/{1/10},3/2.5/{1/15},4/3/{1/3}}{
 \pgfmathsetmacro{\x}{3.78*\i-3.38}
 \begin{scope}[shift={(\x,0)}]
 \fill[mist] (.3,1.6)--(.3,2.7)--(.3+.67*\i,{1.6+1.1*\t})--(.3+.67*\i,1.6)--cycle;
 \draw[guide](0,1.6)--(3.23,1.6);
 \draw[plotline](.3,2.7)--(.3+.67*\i,{1.6+1.1*\t});
 \fill[pine] (.3+.67*\i,{1.6+1.1*\t}) circle(2.5pt);
 \draw[pine,fill=white] (.3,2.7) circle(2.5pt);
 \node at (1.6,5.57){$t_{\i}=\t$};
 \node at (1.6,.99){$a_{\i}=\a$};
 \end{scope}}
\end{tikzpicture}
\plnote{Set $L_i=1$ to display one period. Each profile equals $\mu$ on its interval. Extending the right endpoint changes the support, while the value on the common part stays fixed. Only the selection argument uses the weighted sum.}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,7.55){The weighted sum approaches the indicator from below};
\draw[ink,->](1,1)--(14.5,1) node[right]{$\mu$};
\draw[ink,->](1,1)--(1,6.54);
\draw[ochre,thick,dashed](1,5.96)--(13.8,5.96);
\foreach \i/\t in {1/1.5,2/2,3/2.5,4/3}{
 \pgfmathsetmacro{\x}{1.4+3.1*(\i-1)}
 \pgfmathsetmacro{\y}{1+4.96*(\t-.5)/\t}
 \fill[mist] (\x,\y)--(\x,5.95)--(\x+3.1,5.95)--cycle;
 \draw[guide,dashed](\x+3.1,1)--(\x+3.1,5.96);
 \draw[plotline](\x,\y)--(\x+3.1,5.96);
 \draw[pine,fill=white](\x,\y) circle(2pt);
 \fill[pine](\x+3.1,5.96) circle(2pt);
 \node[below=4pt] at (\x+3.1,1){$\t$};}
\node[below=4pt] at (1.4,1){$1$};
\node[left=4pt] at (1,5.96){$1$};
\fill[ochre] (6.05,5.34) circle(3pt);
\draw[ochre,->](6.05,3.38)--(6.05,5.04);
\node at (6.05,2.91){$\mu=7/4,\quad \mu/t_2=7/8$};
\end{tikzpicture}
\plnote{On piece $d'$ the active coefficients telescope to $1/t_{d'}$. With $K$ equal pieces the error is bounded by $2/K$. The actual selection uses $K=2^{86}$ and three rescaled periods.}
\caption{The gap above each ramp controls the squared error. The proof chooses one interval per class on a common set of prime stages.}
\label{fig:interval}\end{plate}

\subsection{Sharing a total}
For each fixed choice take the full independent tuple $(X_v,V_v)$ including all unused pairs, sheared to $(X'_v,V_v)=(X_v+o_i V_v,V_v)$ in row $i$ at the point $o$ of F 6533--6582. The four auxiliary rows have zero centre. Invertibility gives the law just used for the selected entries. Write $x_v(c)$ for the negative order on the prefix of $X'_v+cV_v$, $x_v=x_v(0)$. Write $G(v)$ for the group containing $v$. Use one group for each of $S_e,S_h,S_0$ after removing the first positions of the two designated $Z$ rows of F 6383--6384, 7289 as singletons, one early and one final. All unused pairs are singletons.
Define, before shifting,
\begin{equation}
\begin{aligned}
 t_b&=x_b(0)\bx y_b,\qquad T_{G(v)}=\mathop{\textstyle\boxplus}_{b\in G(v)}t_b,\\
 R_v&=\mathop{\textstyle\boxplus}_{b\in G(v),\,b\ne v}t_b,\qquad
 \bar x_v(\chi)=x_v(\chi)\bx R_v,\qquad \bar y_v=y_v.
\end{aligned}\tag{MC10}
\end{equation}
An empty sum is zero. For integral centres the product splitting with one shear on each pair gives $x_v(c)\bx y_v=t_v$, so
$\bar x_v(c)\bx y_v=T_{G(v)}$.
At the arithmetic lift the zero-centre total may equally be read before the $o$ shear. Apply the shift below \emph{once} to the resulting order. Summing shifted totals would give the wrong coefficient of $t$.

\heading{Distribution law} Check S, \texttt{DistributionModel} 62--116 on the full tuple, with the old gradings $n_b(z)$. The shorter paths here are relative to \texttt{WittVanishing/JetDuality} or \texttt{ModP/SpectralMeasure}. Section~\ref{sec:line} verifies splitting across different profiles. The starting law comes from \texttt{WittAction/DigitExtension} 160--242. Each grading splits all $t_c$. For $c=b$ use the representation at $z$ and for $c\ne b$ use the one at zero. See \texttt{DistributionModel} 143--145 and \texttt{src/Lib/CatZero/Opposite} 106--112 for closure under addition. It therefore splits $R_v$ and also the modified orders in all the cases required of the original orders. The upper grading and periodicity persist. It remains to check motion at \emph{every} Witt centre.

Write $y=p^{-a}x_v(\chi)$, $u=p^{-a}R_v$, and let $N_t$ be the orbit map of $n_v(z)$ at nonzero parameter $t^{p^{n-1}}$. It is nonexpanding by \texttt{Orbit/LinearTorus} 110--111 and S, \texttt{ModP/ParabolicBundle/\allowbreak HNFiltration/Basic} 199--201, and fixes every $\lambda u$ for $\lambda\ge0$ by \texttt{Orbit/Splitting} 206. For $y'=N_t y$ the original orbit law gives $N_{t^{-1}}y'=y$ by inverse Teichmüller multiplication about $z$. Thus distances from $y$ and $y'$ to $\lambda u$ agree. For $s=N_t(y\bx u)$, comparison to the same ray gives
\begin{equation}
\ip{y'}u=\ip yu,\qquad
 \ip su\ge\ip yu+\|u\|^2,\qquad
 \operatorname{dist}(s,y')\le\|u\|.\tag{MC11}
\end{equation}
Indeed expand squared distances, divide by $2\lambda$ and let $\lambda$ tend to infinity for the first two claims. For the last use $\operatorname{dist}(y\bx u,y)=\|u\|$. Superadditivity and the norm identity of \texttt{src/Lib/CatZero/Basic} 227--257 now give
\begin{equation}
2\ip s{y'\bx u}\ \ge\ 2\ip s{y'}+2\ip su\ \ge\ \|s\|^2+\|y'\bx u\|^2.\tag{MC12}
\end{equation}
Their squared distance is zero. This proves the modified orbit law without requiring an orbit map to preserve arbitrary sums. The usual corner translation of the model then applies.

\heading{Consequence} Every projection and translation assertion used in F 6591--6686 for an arbitrary distribution model applies with $\bar x$. An unread position can contribute an invariant total to $R_v$ without acquiring a new test of its own. The proof uses simultaneous splitting at each fixed shear and the general model laws between shears.

\subsection{Comparing the two last-point tests}
Put $\pi_v=p^j$ for component $j$, $x_v=x_v(0)$, $\ell_v=x_v(\pi_v)$, $\bar\ell_v=\ell_v\bx R_v$. Let $h_v$ be the shorter prefix of length $j$, zero if $j=0$, and $u_v$ the lowest digit on the second coordinate. All are unshifted. In this section $h_v$ denotes a filtration, distinct from the allowances in the shifted steps below. Fix the labels in the pools above, using distinct second labels.

\heading{Two splittings} The original unshifted profiles form a common flat. There is a second flat containing all $x_v,\ell_v,t_v$. To obtain it repeat the construction in S, \texttt{Distributive} 41--65 on the \emph{original} pairs. Each triple has a flat by the single-block identity at lines 117 ff. For the product take sums of one member from each block flat. Uniformity gives the sum of their inner products, hence a flat containing each factor by putting zero elsewhere. This flat contains $\bar x_v(0),\bar\ell_v,T_{G(v)}$ by closure. The new orders share variables. Applying the independence lemma directly to them would be invalid.

By \texttt{Distributive} 100--112 and the two flats, writing $\bar x_v=\bar x_v(0)$,
\begin{equation}
\bar x_v\bx\bar\ell_v=(x_v\bx\ell_v)\bx 2R_v
       = x_v\bx h_v\bx u_v\bx 2R_v .\tag{MC13}
\end{equation}
Use the second flat on the left, then the original digit flat on the right. Put
\begin{equation}
\begin{aligned}
 X&=\bigcap_v[\bar x_v\ge A_v\D],\qquad V=X\cap\bigcap_v[y_v\ge B_v\D],\\
 H_T&=\sum_v[T_{G(v)}\ge(A_v+B_v+1/8)\D],\\
 H&=H_T+\sum_v[\bar\ell_v\ge A_v\D-2q_i],\\
 H'&=H_T+\sum_v[\bar x_v\bx\bar\ell_v\ge2A_v\D-2q_i] .
\end{aligned}\tag{MC14}
\end{equation}
Distribute $X\cap H$ in the second flat. Each last-point summand intersected with $X$ belongs to the corresponding summand in $H'$ by addition of the two lower thresholds. Therefore $V\cap H\subseteq X\cap H\subseteq H'$ and $d_0(V,H)\ge d_0(V,H')$. We have never required $y_v$ and $\ell_v$ to split together.

\heading{Bins} In the first flat use $\delta=1/16$ and round down to multiples of $\delta$, in units of $\D$. Bin each $y_v$ at $B_v$, each singleton $x_v$ at $A_v$, and each remaining total $T_G$ at $C_G$. For $v\in G$ put $A_v=C_G-B_v-\delta$. Then
\begin{equation}
0\le\bar x_v-A_v\D<2\delta\D,\quad y_v\ge B_v\D,\quad
 T_{G(v)}<(A_v+B_v+2\delta)\D .\tag{MC15}
\end{equation}
For a singleton the first error is even below $\delta\D$. When $h_v-x_v<2q_i$ and $u_v<-16q_i$, the right side of (MC13) has value
\begin{equation}
2\bar x_v+(h_v-x_v)+u_v
 <2A_v\D+4\delta\D-14q_i<2A_v\D-2q_i.\tag{MC16}
\end{equation}
Thus these samples contribute to $d_0(V,H')$. The subtraction in (MC16) is numerical in the first flat only. Each fixed choice of labels transfers to the original stage tuple by uniform restriction and permutation invariance as in S, \texttt{WittVanishing/JetDuality/Cell} 285--319.

\subsection{The selected dimension}
Here $d_0(U,H)$ denotes normalized dimension modulo $U\cap H$. Use $d$ for the integral of this directed quantity over the time index. The strict margin in (MC16) is $4\delta\D=\D/4<q_i$ in all three groups. The individual ranges in $\D$ units have length $2^{251}s_i\rho$ and require $2^{255}s_i\rho$ bins, using half-open intervals. A group total multiplies this by at most $2w<2^{30}$. Pay for $m_0^{2w}$ label choices, $K^3$ interval lists, one weight per position, two singleton orders and three totals. With $90+258+52=400$ the bound is
\begin{equation}
 H_c=600w+(w_E+2)(r_e+289)+(3d+1)(r_h+289)+(w_0+2)(r+255)+400 .
 \tag{MC17}
\end{equation}
Thus some choice gives $d_0(V,H)>2^{4-H_c}$. The 52 bits cover the mass loss with four to spare. Each of $|A_v|,|B_v|$ is below $(2w+1)2^{250}\rho+1<\rho N$. After division by $\rho$ all shifts including the weight averages are below $2^{281}$. At each good stage retain a choice recurring for unbounded $a$. All lists and normalized bins are in fixed finite sets, so a single choice works on a member of the same ultrafilter (F 7085--7127). Scaling by $p^a$ preserves the unshifted profile comparison. We have not interchanged a countable intersection with this choice.

Apply each shift once, after the sums in (MC10). For a set of active positions $I$ put
\begin{equation}
\begin{aligned}
 \bar x_v^t(c)&=\bar x_v(c)-(A_v+\rho t)\D,\quad y_v^t=y_v-(B_v+\rho t)\D,\\
 D_I(z,h)_t&=\bigcap_{v\in S}[y_v^t\ge0]\cap
                 \bigcap_{v\in I}[\bar x_v^t(z_i-_{\rm W}o_i)\ge-h_v\D].
\end{aligned}\tag{MC18}
\end{equation}
In a subscript $q_i$ of a term indexed by $v$, $i$ denotes the class of $v$ in (MC2). Here $i$ in $z_i$ indexes the row, subtraction is Witt subtraction, and $h$ denotes allowances. At time $t=-1/(8\rho)$ take the target $\mathfrak H$ of Section~\ref{sec:line}. Its last-point loss $q_i+\D/8$ is below $2q_i$ and the total threshold has margin $3\D/4$ above $(A_v+B_v)\D$. Both terms are contained in $H$. Only the terminal weights remain, of combined dimension at most $4w_fn\sigma^2/(R')^2\le\rho^{-10w_f}$ by (MC3), (MC9) and the shift bound. Since $H_c+2<10rw_f$, this leaves
\begin{equation}
 d_0(D_S(o,0)_0,\mathfrak H)\ge2^{-H_c},\qquad
 d(D_S(o,0),Y_*)\ge 2^{-H_c-r-3}.
 \tag{MC19}
\end{equation}
The second comparison applies to a decreasing family $Y_*$ whose step at $-1/(8\rho)$ annihilates a permitted polynomial nonzero at $o$. Indeed Section~\ref{sec:line} places the intersection with $D_S(o,0)_0$ in $\mathfrak H$. Integrate on $[-1/(8\rho),0]$ using monotonicity of both families.

\begin{plate}{One total replaces many order choices}{The reconstruction of a corner in (MC10)--(MC17)}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,7.22){Two rounding errors, each less than one bin};
\fill[mist] (1.5,1.24)--(4.45,1.24)--(7.4,5.86)--(4.45,5.86)--cycle;
\draw[ink,->] (1.5,1.24)--(8.28,1.24);
\draw[ink,->] (1.5,1.24)--(1.5,6.51);
\draw[pine,very thick,dashed] (1.5,1.24)--(4.45,5.86);
\draw[hot](4.45,1.24)--(7.4,5.86);
\draw[guide,dashed](1.5,5.86)--(4.45,5.86) (7.4,5.86)--(7.4,1.24);
\foreach \x/\a in {1.5/0,4.45/1,7.4/2}{\node[below=4pt] at (\x,1.24){$\a$};}
\node[left=4pt] at (1.5,5.86){$1$};
\node at (4.5,.23){$(\bar x_v-A_v)/\delta$};
\node[anchor=west] at (8.89,5.78){$T_G=C_G+\delta u$};
\node[anchor=west] at (8.89,4.81){$y_v=B_v+\delta v'$};
\node[anchor=west] at (8.89,3.84){$0\le u,v'<1$};
\node[anchor=west,text=pine] at (8.89,2.58){vertical coordinate $u$};
\node[anchor=west,text=pine] at (8.89,1.61){horizontal coordinate $1+u-v'$};
\fill[ochre] (5.1875,2.395) circle(3pt);
\end{tikzpicture}
\plnote{In units of $\D$ put $A_v=C_G-B_v-\delta$. Since $\bar x_v+y_v=T_G$, the error in the order is $\delta(1+u-v')$. It cannot reach two bins. The dot has $u=1/4$ and $v'=0$.}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,5.51){Three positions, measured in sixty-fourths};
\foreach \y/\i/\a/\b/\d in {4.14/1/24/26/2,2.93/2/8/13/5,1.72/3/16/19/3}{
\node at (.72,\y){$\i$};
\fill[mist] (1.5+.38*\a,\y-.25) rectangle(4.54+.38*\a,\y+.25);
\draw[plotline] (1.5+.38*\a,\y-.32)--(1.5+.38*\a,\y+.32);
\fill[ochre](1.5+.38*\b,\y) circle(3pt);
\node[anchor=east] at (1.31+.38*\a,\y){$\a$};
\node[anchor=west] at (4.7+.38*\a,\y){$\b$};}
\node at (7.67,.54){$64T_G=21,\quad64C_G=20,\quad64y=(-5,8,2),\quad64B=(-8,8,0)$};
\end{tikzpicture}
\plnote{The left marks give $64A$. Each strip has width eight. The dots give the reconstructed orders $64\bar x$, with errors $2,5,3$. Position 2 is the dot in the upper panel.}
\caption{An illustration of rounding in the first flat. The comparison with the last-point order requires the second flat in (MC13)--(MC14).}
\label{fig:cornerplot}\end{plate}

\section{Heights on the three selected intervals}\label{sec:mixedheight}

We now transfer the selected intervals to the arithmetic part of the argument. The two entries of a position always have the same interval. Different positions, even in one row, may have different intervals. The two points requiring care are the degree comparison during interpolation and the ordinary product with the weight point after the orders have been grouped.

\subsection{One tuple for all positions}
Write $t(v)$ for the chosen $t_j$ in the class $i$ of $v$. In the rest of this section $j$ denotes the digit parameter of (E17). Use the one-digit profile
\begin{equation}
 B^{(v)}(\mu)=\mu\,{\bf1}_{(L_i,t(v)]}(\mu),\qquad
 I_v=\int_0^\infty B^{(v)}(\mu)^2\,\frac{d\mu}{\mu}
       =\frac{t(v)^2-L_i^2}{2}\le s_i^2\le1 .
 \tag{MH1}
\end{equation}
A prefix of length $u$ uses this profile on the first $u$ digits, a full band on all $n$. The value on the positive support must equal $\mu$ for the interpolation argument. All shifts still use the common unit $\sigma=\rho\D$.

Put $Q_*=1/\min_i s_i\le\rho\le V$ and $a_*=1+\lceil\log_3 Q_*\rceil$. Give every original entry in $\mathsf G=(X_v,V_v)_v$ and every independent auxiliary coefficient a separate uniform least nonnegative representative modulo $3^{na_*}$. Use all $w_f$ positions, assigning unused ones any one of the three intervals with zero cut weight. The common window
\begin{equation}
 \left(1/(2Q_*),3^{a_*}/(2Q_*)\right],\qquad
 na_*\log3\le n(2\log3+\log V)<V
 \tag{MH2}
\end{equation}
contains all supports. The auxiliary model of F 5129--5144 supplies the operations, with $1000n\le 2^j$ and $\log(U^{4096})\le2^{2j}$. All prices use the actual $J$.

The period rule gives full joint norm on (MH2) by S, \texttt{ModP/DigitProfile/Window} 298--316 and \texttt{Lift/FullNorm/Rules} 412--420. Apply the nonsingular map rule there, lines 165--168, to the whole square change of coordinates before restricting the profiles. Scaling the dominating profile first if necessary, the norm, product and addition rules at lines 71--81 and 202--220 apply on the resulting tuple. In particular all additions justified this way take place on a common profile space.

For reduction, use one independent uniform stage vector as in the argument following (L6), with input bound $2U$ times the common window on the first $n$ digits. This dominates every output dependence in each required shear since $\mu\le3/2$ on the selected intervals. Nonzero determinants give surjectivity at almost every prime. Apply the two exchanges in S, \texttt{Lift/DigitPoint/DigitFiltration} 716--719 and 765--767, including zero. The proof of \texttt{FiltrationLiouville/ReductionWithNoise} 130--200 now gives the simultaneous reductions, shifts, meets, joins, products and relative values. This uses the general exchanges underlying the fixed interval in lines 101--112. All finite families of shears use the stage filter of (MC3).

\subsection{Small inputs and tails}
Extend (E29) to $1/(6V)\le l\le3/2$. In place of the lower endpoint in S, \texttt{DigitHeight/OneMoreDigit} 73--90, use the period rule at $l>0$. On the part where the digit count changes the required gap follows from $l<\mu$ by \texttt{Lift/Residue/OneDigit} 86--92 and 109--115. The mass is still $\log3$. The upper test $h\le3l\le9/2$, the box margins and the individual pole prices through (E36) are unchanged. With $t=l/(1+\theta)$, the two estimates affected in (E37)--(E39) are
\begin{equation}
 \begin{aligned}
 \frac{(6R)^2}{m_1l\tau}
 &\le216V^{-2z-37+2\lceil b'/2\rceil-b'}\le216V^{-2z-36},\\
 \frac{d_0-d'}{l-t}
 &\le 3(i+1)\theta+12V\delta_0/\theta\le V^{2-z}.
 \end{aligned}\tag{MH3}
\end{equation}
Indeed $R=V^{\lceil b'/2\rceil+1}$ and $m_1\tau=V^{2z+b'+40}$. The first term together with $V^{-2z-18}$, $6\varepsilon$ and $\kappa E$ fits $\delta_0=V^{-2z-10}$. The second estimate uses $D_0-d'\le3t(i+1)\theta^2$ and $1/t\le12V$. The larger pole requirement remains $352566$ against $22.037\cdot15999=352569.963$. The residues and independent projection in (E40)--(E42) are unchanged.

A nonempty superlevel of (MH1) has the form $(a,b]$ with $L_i\le a<b=t(v)\le3L_i$. It is the intersection of $(a,3a]$ and $(b/3,b]$. Their union lies in $(b/3,3b]$, where $b/3\ge1/(6V)$. Take independent noise modulo $9^n$ on this larger window. The sum of the two indicators cut at one gives the union and its excess gives the intersection. Give the union to the noise and the intersection to the original entry. The cut inequality and independent projection of S, \texttt{Lift/Height/DigitPoints} 81--85 and \texttt{DigitHeight/SmallIntegers} 98--114, bound the intersection price by the sum of the two period prices at the noisy entry. Its magnitude is at most $\exp(V^{b'})+9^n<q_0^4$. Integration through level two costs $4\cdot4^nJV^{-Q_0}$ per prefix.

For a sum of prefixes on an entry with multipliers $c_u\ge0$ and digit profile $A$, the pointwise test replacing F 5646 is
\begin{equation}
                   \sum_{u\ge1}c_u=A(0,t(v))/t(v).
                   \tag{MH4}
\end{equation}
The included endpoint is positive, whereas $1$ can be outside the interval. This division tests the coefficients only. For at most $V^{1/5}$ entries with total multiplier at most one on each, (E43) follows with both original prices, $JV^{-16088}$ at price one for log size at most $V^2$ and $JV^{-8}$ at $c_{\max}$ for log size at most $V^{16003}$. Thus (E43b)--(E43c) still apply to their indicated small second arguments.

For tails on $n_1$ entries use fresh independent noise as in (MH2), of entropy $n_1na_*\log3$. It has full norm for the selected profiles, which are bounded by $2B_*$ for prefix multipliers of total at most $B_*$ per entry. Substituting this entropy in S, \texttt{DigitHeight/ProjectionsAndTails} 147--175, gives
\begin{equation}
 \tau_R\le4B_*\exp(-V)
 \quad\text{if}\quad R\ge2B_*(2^{18}n_1na_*+5+2V).
 \tag{MH5}
\end{equation}
Here $n_1\le V^{1/5}$, $n<V^{1/10}$ and $a_*<V^{1/5}$. Thus $V^3,V^5$ suffice for $B_*=1$, and $V^{16005}$ for $B_*=U$.

\subsection{Interpolation at the two distinguished positions}
Use $i=e,f$ for the two cuts, independently of the class index in (MH1). Write $K_p$ for the finite marking count $K$ of (E44). For the corresponding singleton $v$ take
\begin{equation}
 R_i^*=e\beta_i,\qquad Q_i=b_*^{R_i^*},\qquad
 D_i=\log Q_i,\qquad M_i=\Delta^{\beta_i/2^{230}},\qquad z=Q_i+M_i .
 \tag{MH6}
\end{equation}
By F 3146--3157 and 5048--5061, $\log|M_i|/D_i\le226\cdot2^{201-230}$. Thus $2|M_i|\le Q_i$. The numerator is odd and $b_*$ is a power of two.

In (E46a) read the first digit of $Q_iX_v+(Q_i+u)V_v$ and the full band of $V_v$ on the same interval (MH1). At every integral $u$ the change retaining $V_v$ has determinant $Q_i$. The degree-one row uses only $V_v$. The order point and the degree point have product zero, and the first digit has squared norm $I_v$. The drop in order weight is $\mu$ on its support and is covered by the degree profile. These give interlacing, absorption, full norm and the product test of S, \texttt{Lift/FullNorm/Interpolation} 117--125. The coordinate change of \texttt{FractionHeight/OneStep} 145--163 sends $-h$ to $-hQ_i$ and $M_i/Q_i$ to $M_i$ off the markings. At a finite marking remove the factor $Q_i$ as in \texttt{Lift/DigitPoint/Basic} 136--148. The remaining entry $X_v+(1-h)V_v$ has log size at most $V+\log(K_p+1)<V^2$.

Thus for $K_p=V^{16020}$ the finite prices up to $c_{\max}$ are bounded by $JV^{-72}$, using $\mathcal H_c\le c\mathcal H_1$ for $c\ge1$. With $a=c=1$ and $b_0=\Theta=JV^{-6}$ in (E45c), the lower bound $h_{1,Q_i}(x,\omega)\ge-2JV^{-41}\ge-\Theta$ follows from (E43c) applied to the small second entry. The defect is at most $3\Theta$ before restoring the target $X$ from $x$. This costs at most $2(UJ+1)V^2/K_p\le4JV^{-18}$. Hence for $X$ at $u=M_i$ and $Y_0$ at $u=-Q_i$,
\begin{equation}
 \operatorname{def}_{z}(X,Y_0)\le4JV^{-6},\qquad
 D_i-1\le\nu_z\le D_i+1\le UJ,\qquad (z,b_*)=1 .
 \tag{MH7}
\end{equation}
Only $Y_0$ and the flag require small underlying inputs in this comparison of the two endpoints.

\subsection{Two general pencils on the same tuple}
Let $\eta(k)$ give the $V_b$ full bands with multipliers $0\le k_b\le U/4$ and the $X_b$ weight zero. Extend $k$ by zero to those first entries. For a target $v$, take the prefix $\xi$ of length $1\le u\le n$ of
\begin{equation}
 Y=b_*^aX_v+M V_v,\qquad 0\le a\le k_v,\quad
 a\in\mathbb Z,\quad |M|\le b_*^a\exp J,\quad M\in\mathbb Z.
 \tag{MH8}
\end{equation}
We verify the extension of (L1) with the larger shifts and record the unused margin. Put $s=\lceil\log_2(8J)\rceil$, $v_0=1+n+3n(s+1)$, $k'_i=\lfloor k_i\rfloor+v_0$ on the original entries and $D'=b_*^{a+1}$. For $l_0=2,3$ use the two lists in F 5910--5968,
\begin{equation}
 \left((l_0b_*)^{-1},(l_0^{-2^h})_{0\le h\le s}\right),\qquad
 p_{l_0}=b_*l_0^{2^{s+1}} .
 \tag{MH9}
\end{equation}
Move the first coordinate last. Each preceding denominator product divides a power of the next and $\log p_{l_0}\le128J$.

Use the order-$n$ interpolants $\Psi_i$ for the coefficients $x_i/b_*^{a_i+1}$ of $Y/D'$ on the original tuple. Take $(x_i,a_i)=(1,0),(M,a)$ on the chosen pair, and $\Psi_i=0$ identically elsewhere. With $D''=(l_0^{2^s})^{2n}$ the multiplier $(l_0b_*)^{a_i+1}D''$ clears the coefficient, giving an integer bounded in magnitude by the multiplier since $\exp J\le b_*$. The first division has allowance $(l_0b_*)^{2n}\le D''$ since $2^s\log l_0\ge8J\log2>\log(l_0b_*)$. The two division rules of S, \texttt{Interpolant/Fractions} 69--81 and 145--148, give degrees at most $a_i+v_0\le k'_i$ and coefficient bound $2+s+3^{2n}<U$.

Choose one polynomial $P$ of degree $<u$ with independent small coefficients as in (MH2), independent of $\mathsf G$. Use exactly the same $P,\mathsf G$ for both lists. The combined length satisfies $n_1\le(s+3)^n+2w_f\le2^{nd_j+1}\le V^{1/5}$ by (E45d). Expand $P+\sum_i\Psi_i\mathsf G_i$ at the moving centre. Give every coordinate of the polynomial chart the target profile $B^{(v)}$, including the high orders and zero rows. The original entries remain in the input flag on their own intervals. For total degree $d'$ let $A$ read $(u-d')_+$ digits and let the degree flag $C_{k'}$ read all $n$ with multiplier $d'$, with multipliers $k'_i$ on the original entries. Let $C_0$ omit these last multipliers and let $\omega$ be the point of $C_{k'}$.

\heading{Why the flag works}
When one variable moves, the degree in the other variables is the fixed offset. Increasing the moving degree by one drops zero or one digit. Each drop is at most $\mu$ and the balancing profile equals $\mu$ on the positive support. A coefficient of degree $d'$ involves only $P_I$ with $|I|\ge d'$ and original entries with $k'_i\ge d'$ belonging to the target pair. Thus every nonzero dependence compares weights on the same support. This verifies the graded comparison and absorption in S, \texttt{FractionHeight/Jets} 266--275 and 343--348. At integral nodes the low Taylor change retaining the original entries is triangular on the polynomial coefficients with nonzero diagonal. Remove the zero order weights by \texttt{Lift/DigitPoint/Basic} 113--115. The full norm of $A$ and its exact product with the invariant flag follow on this low tuple as in \texttt{FractionHeight/Jets} 351--360. These are the tests for the fibre identity. Equality of the products at each marking permits the addition of $(I_0/K_p)C_{k'}$ after $I_0$ moves, by \texttt{ModP/ParabolicBundle/HNFiltration/Basic} 345--349.

\heading{Prices and endpoints}
Take $K_p=V^{32020}$. At the initial integers the bound in F 6020--6042 is $3U+2^{5j}U(\log K_p+2)<V^{16003}$. Only $A$ is read, so the second price in (E43) gives $JV^{-8}$ directly. The flag and $C_0$ use small inputs. At intermediate markings the finite norms are at most $V+(s+2)V^{16001}/K_p<2V$.

For both (MH6) and (MH9) the hypotheses for (E45) now hold. In detail, the sums of marking norms are at most $2K_pV$ and $3K_pV$, respectively. Choose witnesses with norms at most twice the individual norms and use contraction of truncation fixing zero as in S, \texttt{DigitHeight/FarPencilLaw} 118--121 and 175--205. The two allowances in (E45) are at most $48JV^{32021}$ and $4644JV^{32021}$, both below $JV^{32025}$. The exponents in $K_p^4R^2$ are $64090,160090$ and the tail charge by (MH5) is at most $8JV^{80046}\exp(-V)$. The cancellation (E45a)--(E45b) uses the same profiles across the markings of each pencil. The remaining denominator corrections are at most $JV^{-18}/2$ and $64JV^{-18}$, and the respective infinity terms at most $JV^{-16092}$. This proves the applicability of (E45c) in both cases.

For (MH9), $5+(s+2)c_{\rm inc}<c_{\max}$ permits the induction to price five. At digit $h$ the multiplier $d'+{\bf1}_{h<u-d'}$ is nondecreasing in $d'$. Hence the triangular re-expansion of S, \texttt{FractionHeight/Jets} 427--459, preserves $A+C_0$. Interpolation and clearing the constant entry by $D'$ give the same endpoint $s_*$ for both bases, with constant $Y+D'P_0$. The displacement in (E46) costs at most $4(s+2)JV^{-9}$, so $h_{3,p_{l_0}}(s_*,\omega)<J/8$ for both bases. Apply (L2) with $m=2^{s+1}$, $u'=b_*$, $v=2^m$ and $v'=3^m$. Since $\log(b_*6^m)\le256J$ and $\|s_*\|\le V$, (E43c) gives $h_{3,b_*6^m}(s_*,\omega)>-J/8$. Consequently $h_{3,b_*}(s_*,\omega)<J/2$.

The enlarged weight $\eta'$ in (L3) uses the $k'_i$ on the original entries. The local sum costs at most $2JV^{16001}\le\Lambda$. It is invariant under permutations fixing $\mathsf G$ and nonnegative on the information point of $P$ by independence and nonnegative excess. The remaining centred polynomial point depends on $P$ alone, and $Y$ has full norm by retaining $V_v$. These verify independent projection at price two as in (L3). The bounds for $\|s_*\|$ and $\mathfrak d(\eta',\omega)$ are both $n\sqrt{nn_1}$ by (MH1). Also $\mathfrak d(\eta',\eta(k))\le v_0\sqrt{2w_fn}$ and $\|\xi\|\le\sqrt n$. The retained second entries give $\ip{\xi}{\eta(k)}=0$ and $\ip{s_*}{\omega}\ge0$. Thus for $T=\xi+l$, $|l|\le2^{281}$,
\begin{equation}
 \frac{\mathcal C_{\eta(k)}(T)}J
 \le\tfrac12+2n^3 n_1+4w_fn v_0+\sqrt n+2^{281}
 <\frac{A_*}{4J},\qquad A_*=2^{2nd_j+320}J .
 \tag{MH10}
\end{equation}
Use $n<2^{22}$, $w_f<2^{44}$, $v_0\le2^{28}n^2j$ and the stated bound for $n_1$.

\subsection{The price of a grouped order}
Let $I\subseteq S$ be the active subset of a fixed source. For $v\in I$ let $G(v)$ be its entire group. The compensating point $R_v$ reads the first $\ell_b$ digits of $X_b$ and all $n$ digits of $V_b$ for every $b\in G(v)\setminus\{v\}$, where $\ell_b$ is one plus the component index. This includes inactive pairs. Price it on the original small tuple by (E43) and nonnegative excess. For $\eta=\eta(k)$ we obtain
\begin{equation}
 \begin{aligned}
 \|R_v\|^2&=\sum_{b\in G(v)\setminus\{v\}}(\ell_b+n)I_b\le2nw<2^{52},\\
 \mathcal C_\eta(R_v)&\le J(V^{-16088}+\sqrt{2nw})<2^{27}J .
 \end{aligned}\tag{MH11}
\end{equation}
For every active $b$ simultaneously replace $X_b$ by its own expression (MH8), retaining $V_b$. This square change has nonzero determinant. The prefix weight on the first entry of each contributing pair of $R_v$ is dominated by the full band on its own second entry. This checks the weight comparison on both the map and its inverse after clearing scalar factors, even at $k_b=0$. Thus $R_v$ is the same point on the transformed tuple. The target prefix and $\eta$ are also represented there.

Use the profile product on this one tuple. The shift $l$ occurs once and contributes zero to the product with the centred $\eta$. The first entry at $v$ is disjoint from every second entry. We have exactly
\begin{equation}
 \ip{T\bx R_v}{\eta}
  =\ip{T}{\eta}+\ip{R_v}{\eta}
  =0+n\sum_{b\in G(v)\setminus\{v\}} k_b I_b .
 \tag{MH12}
\end{equation}
In particular the second product can be nonzero. Enlarging the active set leaves the old totals unchanged.

Write $\mathcal P=P_{b_*}(\,\cdot\,,\eta)$ and $E=\mathcal P-\nu_{b_*}\ip{\,\cdot\,}{\eta}$. Since $2\nu_{b_*}\|\eta\|\le4JV^{16001}<\Lambda/5$, take $G=\Lambda/5$ for this local sum. The inequality \texttt{IsLocalSum.lipschitzHeight\_coneAdd\_sub\_le} in S, \texttt{Lift/Height/Lipschitz}, increases the price on \emph{each} summand by $2G$. Restore (MH12) on both sides. Concavity at $1=(2/3)(7/5)+(1/3)(1/5)$ and $\mathcal H_{1/5}(z)\ge E(z)-J\|z\|/2$ from (E43c) give
\begin{equation}
 \begin{aligned}
 (\mathcal H_1-E)(T\bx R_v)
   &\le(\mathcal H_{7/5}-E)(T)+(\mathcal H_{7/5}-E)(R_v),\\
 (\mathcal H_{7/5}-E)(z)+J\|z\|
   &\le\tfrac32\mathcal C_\eta(z)-\tfrac14J\|z\|,\\
 \mathcal C_\eta(T\bx R_v)
   &\le\tfrac32\mathcal C_\eta(T)+\tfrac32\mathcal C_\eta(R_v)
      <\tfrac32 A_*+2^{28}J<2A_* .
 \end{aligned}\tag{MH13}
\end{equation}
The last step uses the triangle inequality and (MH10)--(MH11).

Reduce the combined profile by (MH2). Its two parts have disjoint entries. At each retained prime strip the diagonal units as in S, \texttt{FiltrationLiouville/ModPrimes} 188--208. The remaining shear gives the required order at $v$, with all other totals preserved, also under the common translation of F 6533--6557. The shift is $(h_v-A_v)/\rho$ in the notation of (L9). Within this fixed centre, the order steps, weight thresholds and $\eta$ split together. The meet and join sum to the original sum there, so the inner-product gap in (L6) vanishes by passage to the limit in the four products. At different centres use only the ordinary cost or the explicit gap comparisons. Since $2w+1<2^{30}$, the balanced meet tree of (L6) costs at most $2\cdot4^{30}A_*$. Every threshold average, including the additional one for the positive components in an identity graph, has nonnegative multipliers summing to one. Its unshifted norm is at most $\sqrt n$ and (E43) pays its height. The allowance $2^{G_i+260}A_*$ for the graph families following (L6) still suffices.

\subsection{The two cuts and the integral images}
At either polar cut keep $k=R_i^*\omega$ on the active positions and zero elsewhere as in F 7281--7295 and 7647--7665. At positive polar weight $k_v=e c_y$ the denominator divides $b_*^{e c_y}$ and the absolute value is at most two. The other charged centres are integral, with the grid bound below. We have $k_v\le R_i^*\le U/4$. The weight point $\zeta=\eta(\omega/s_\omega)$ satisfies $\eta(k)=s_\omega R_i^*\zeta$ by linearity on the second entries. At every retained stage the minimum of the shifted weights is at most their weighted average. Pass the identity $\mathcal W\wedge Z_0=\mathcal W$ to the limit by the quadratic distance to this meet. This proves the order in (L9).

Each distinguished position is a singleton. Thus the source is below $X+a$ as well as $\mathcal W$ and the zero condition uses $Y_0+a+h'/\rho$ exactly. The gain in (L12) comes from the difference of shifts, by S, \texttt{Foundations/Filtration/QuotientVolume} 124--130 and 159--177. It receives no factor $I_v$. Using (MH7) in that order of the arguments and (MH5) at $V^3$ gives (L13). Indeed $h'\nu_z-\gamma D_i\ge2D_i-h'\ge D_i$ for $\gamma+2\le h'\le N$. For incoming budget $C\ge2^{125}A_*$, use $E_1=8C$ as after (L14). The resulting charge for either cut is
\begin{equation}
             D_e d(T,K')\le(1+4N+208\rho)C<2^{10}\rho C ,
 \tag{MH14}
\end{equation}
where $T$ now denotes the source. Each finite set of strict comparisons persists at a common stage.

In the comparison of grid images in F 7232--7243 we allow the final sides to reach $U=W^{16}$. The side exponents to be checked are
\begin{equation}
 \begin{aligned}
 \max\{1000r,(n+2)(r_e+1066)\}&\le32nj=\log_2 W,\\
 \max\{r+(n+1)(r_h+24),r+J_f+42\}&\le512nj=\log_2 U .
 \end{aligned}\tag{MH15}
\end{equation}
Take $p$ larger than every side. The early incidence grids still use $W$, including $K_e=2^{(n+2)(r_e+42)}$. With the actual number of grid points charged separately, the only change here is the size of an integral image. From the ordinary degree and coefficient sums of F 7232--7243,
\begin{equation}
 \beta_e\log2+\beta_f\log U+\log(g+1)+2\log K_e
       <\beta_f(2^{25}nj+10)<J .
 \tag{MH16}
\end{equation}
The first comparison uses $\beta_e\le\beta_f$, $K_e\le W$ and $g+1<2^7$. The second uses the last comparison of (E17) and (E19). Thus (MH8) with $a=0$ applies to the integer grid sources. The auxiliary model and both pencils retain their original $W$.

\section{Sequential pairing and interpolation with two degrees}\label{sec:line}

A smaller floor on a positive component gives a useful saving only if one can apply the pairing to all the tests simultaneously and interpolate the mixed identities economically. We prove the two extensions here. In S write JD and JE for \texttt{WittVanishing/JetDuality} and \texttt{WittVanishing/JetElimination}. We use the one-coordinate moment construction of JD and the generic point inequality of JE. The extensions below are paper arguments.

\subsection{Splitting across different profiles}

Here is the splitting used at (MC10). We work before the shift. The assumptions on the completed tuple in F 6518--6557 and JD \texttt{Margins} 44--67 follow from (MC1)--(MC3), in particular $\rho\ge2^{113}w_fn$ and $l!/\rho\ge12n$ integral. For each block $v$ use the same raw profile on both entries of its pair and on its grading,
\begin{equation}
 \gamma_v(\mu)=l!\,\mu\,\mathbf1_{\{\mu\text{ in the chosen interval at }v\}},
 \qquad \delta_v=p^a\gamma_v .
 \tag{AXa}
\end{equation}
Apply JD \texttt{WittAction/DigitExtension} 160--236 to the full tuple once for each profile and retain its explicit order $x_v(\chi)$, weight $y_v$ and grading at $v$. This gives the orbit law at that block, periodicity, upper filtration and centre-independent total. The remaining issue in JD \texttt{DistributionModel} 62--93 is splitting the foreign filtrations for every Witt slope.

Fix the grading at $v,z$ with $z$ a natural representative. In its sheared tuple $E_z$ with pairs $(X'_b+zV_b,V_b)$ delete $V_v$ to form $D_v$. Every $y_b$ splits directly because the second entries are unchanged (S, \texttt{ModP/SpectralMeasure/Orbit/\allowbreak Subspaces} 187--192). For $b\ne v$ and an arbitrary Witt vector $\chi$,
\begin{equation}
 x_b(\chi)=F_b(D_v)\quad\text{for a centred family }F_b .
 \tag{AXb}
\end{equation}
Indeed the slope line at $b$ is the image of a two-coordinate graph under the transpose of the selection matrix. After shear its slope is the specified Frobenius iterate of $\chi$ minus $z$. The dual map is projection to $(X'_b+zV_b,V_b)$, both entries still present in $D_v$, and all its fibres have equal size. See JD \texttt{WittAction/DigitExtension} 63--65, 85--98, 181--195, S \texttt{ModP/SpectralMeasure/Orbit/Characters} 118--123, 162--166 and \texttt{ModP/Family/Basic} 128--140. Equality of the row indices does not change this projection.

Let $\lambda$ bound $\delta_v$ and let $Z(V_v)$ use the complementary weight $\lambda-\delta_v$. Write $\mathcal I,\mathcal I^-$ for information and opposite information. The upper and lower points of the grading are
\begin{equation}
 \mathrm{up}=y_v,\qquad
 \mathrm{down}=(\lambda\mathcal I(D_v)\bx Z(V_v))\bx\lambda\mathcal I^-(E_z).
 \tag{AXc}
\end{equation}
Indeed the complementary profile is constant $\lambda$ on $D_v$ (S, \texttt{ModP/SpectralMeasure/Orbit/\allowbreak Subspaces} 145--157, 198--202 and \texttt{ModP/SpectralMeasure/Vector} 63--92, 191--203). Keep the opposite point of the original $E_z$. By independence from $V_v$ the products of $x_b(\chi)$ with $\mathrm{up}$ and with $Z(V_v)$ vanish. Superadditivity and the opposite information inequality give
\begin{equation}
 \langle x_b(\chi),\mathrm{down}\rangle\ge
 \lambda\big(\langle x_b(\chi),\mathcal I(D_v)\rangle+
              \langle x_b(\chi),\mathcal I^-(E_z)\rangle\big)\ge0 .
 \tag{AXd}
\end{equation}
See S \texttt{ModP/Family/Basic} 381--383, 438--441 and \texttt{ModP/Family/OppositeInfo} 115--126. The products with opposite points sum to at most zero. Equality proves splitting by S \texttt{Lib/CatZero/Opposite} 49--57. Each grading therefore splits every compensating total in (MC10), also when only a proper subset is active. Closure under nonnegative scalar multiplication gives splitting of the full ray in (MC11).

\subsection{Removing the positions one at a time}

Use (MC2)--(MC3) and set $N_0=N_f$. The set $S$ is lower, so a retained position brings its entire row prefix. $S_h$ need not be lower. Write
\begin{equation}
 \alpha_v=p^j/P\quad(v=(i,j)),\qquad
 \xi_0=\mathbf1_S,\qquad \xi_e=\mathbf1_{S_e},\qquad \xi_h=\mathbf1_{S_h}.
 \tag{AX1}
\end{equation}
For any mark $\xi$ write $|L|_\xi=\sum_v \xi_v\alpha_v L_v$ and let $\deg_\xi$ take the maximum on the support. Omit $\xi$ for the full degree. At a Witt centre $z$, $\operatorname{ord}_{z,\xi}$ takes the minimum in the expansion in Witt increments, with value $+\infty$ for zero. Test polynomials $G$ are supported on $S$ and satisfy
\begin{equation}
 \deg_{\xi_i}G\le c_i=(N_i-10w_f)\mathcal D,\qquad
 q_i=N_i\mathcal D,\qquad \delta_*=3\mathcal D,\qquad i=0,e,h .
 \tag{AX2}
\end{equation}
The mark $\xi_0$ counts every retained position, including those in $S_e$ and $S_h$. For any nonnegative mark nondecreasing on each retained prefix, a constant Witt translation preserves the degree bound. Indeed component $v$ uses only its prefix and has ordinary weight at most $\alpha_v$, hence marked weight at most $\xi_v\alpha_v$. This uses weighted homogeneity as well as triangularity (F 8508--8518, JD \texttt{Block} 104--134, 155--166). The inverse has the same property.

Fix any tuple of integers
\begin{equation}
 q_i\le k_v<R'\qquad(v\in S_i,\ i=0,e,h).
 \tag{AX3}
\end{equation}
Each slot $V_v$ is a polynomial of ordinary degree at most $k_v$ supported on the prefix through $v$. Use zero polynomials outside $S$, with levels there completed by $q_0$. Products below use only $S$. Start with $U(X)=G(o+_{\rm W}X)$ and at each step let $U$ denote the current polynomial. Remove a maximal position $\beta$ of the remaining lower set. Use a finite measure $\nu$ on pairs of field elements from JD \texttt{Pairing} 80--118 for $k_\beta,\alpha_\beta,\delta_*$. Its hypotheses hold since $p^a\mid\delta_*$, $a\ge n$, $k_\beta<p^{a+1}$ and $\overline{\mathbb F}_p$ is infinite. Set
\begin{equation}
 U_{\rm new}=\sum_{s,t}\nu(s,t)\,U[X_\beta=s]\, V_\beta[X_\beta=t].
 \tag{AX4}
\end{equation}
The other variables are shared. No remaining slot uses $\beta$ by maximality.

Suppose $j'$ removals have increased each cap by at most $j'\delta_*$. Expand $U$ and $V_\beta$ about any common centre $z$. For exponents $L,E$ respectively choose $i$ by $\beta\in S_i$. Since $\xi_i(\beta)=1$ and $(j'+1)\delta_*\le3w_f\mathcal D$,
\begin{equation}
 L_\beta \alpha_\beta\le c_i+j'\delta_*\le q_i-\delta_*\le k_\beta-\delta_*,
 \qquad E_\beta \alpha_\beta\le |E|\le k_\beta .
 \tag{AX5}
\end{equation}
The $\beta$ component of $X-_{\rm W}z$ is $X_\beta+x$ with $x$ depending only on earlier positions. All other factors are independent of $X_\beta$. Thus the two powers are replaced by
\begin{equation}
 M_{b,e}(x)=\sum_{s,t}\nu(s,t)(x+s)^b(x+t)^e,\qquad b=L_\beta,\quad e=E_\beta .
 \tag{AX6}
\end{equation}
By (AX5) the two moment rules of JD \texttt{Pairing} 80--87, 144--151 apply,
\begin{equation}
 \begin{aligned}
 M_{b,e}\ne0&\ \Longrightarrow\ |(b+e)\alpha_\beta-k_\beta|\le\delta_*,\\
 k_\beta-\delta_*<e\alpha_\beta\le k_\beta&\ \Longrightarrow\ M_{b,e}(0)=0^b,\qquad 0^0=1 .
 \end{aligned}\tag{AX7}
\end{equation}
At $z=0$ we have $x=0$. For each of the three marks $\xi$, every surviving monomial has degree bounded by
\begin{equation}
 \deg_\xi U+\deg_\xi V_\beta-\xi_\beta(b+e)\alpha_\beta
 \le\deg_\xi U+\xi_\beta k_\beta-\xi_\beta(k_\beta-\delta_*)
 =\deg_\xi U+\xi_\beta\delta_* .
 \tag{AX8}
\end{equation}
The prefix support of $V_\beta$ gives the first inequality together with (AX7). This proves the induction. For example, removing the last positive component of $\widetilde H$ charges only the total and positive caps. Its slot may use the first component. The next positive component in the same row still has the bound $c_h+\delta_*$ if removed second. When the first component itself is removed the total cap supplies (AX5) and the positive cap incurs no charge.

Let $|b_v|\le1$ for a vector of signed factors $b$, with $b\ge0$ unless $z=0$. The factor in (AX6) has nonnegative order for $b\ge0$, and is constant at the zero centre for either sign. The removed signed weight is at most $b_\beta k_\beta+\delta_*$ by (AX7). Consequently
\begin{equation}
 \operatorname{ord}_{z,b} U_{\rm new}\ge
 \operatorname{ord}_{z,b} U+\operatorname{ord}_{z,b}V_\beta-b_\beta k_\beta-\delta_* .
 \tag{AX9}
\end{equation}
If every monomial of $V_\beta$ has degree strictly above $k_\beta-\delta_*$, evaluation at zero kills terms involving earlier variables. For pure powers apply the second rule of (AX7). The prefix of $\pi_\beta=p^j$ has a single one at $\beta$, hence
\begin{equation}
 U_{\rm new}(0)=U(0)V_\beta(\pi_\beta).
 \tag{AX10}
\end{equation}

The final constant is integration against one measure $\mu$ for the fixed tuple (AX3). To construct it, reverse the removals starting with unit mass on the empty set. For each atom $(X,\eta)$ already constructed and each $(s,t)$ above, multiply the masses, set $\eta_\beta$ to the old $X$ with coordinate $\beta$ set to $t$, and replace $X_\beta$ by $s$ in the test argument. Keep the other slots unchanged and sum coincident masses. This realizes (AX4) identically, independently of $G,V,z,b$ (compare JD \texttt{Pairing} 285--302).

For $V_v(\eta_v)=(\eta_v-_{\rm W}z)^{E_v}$ the order is exactly $|E_v|_b$ by associativity. When the integral is nonzero its order is zero. Summing (AX9), with $b$ nonincreasing in each retained prefix, gives
\begin{equation}
 \operatorname{ord}_{z,b}G(o+_{\rm W}X)
 \le\sum_{v\in S}(b_vk_v+\delta_*-|E_v|_b)
 \le\sum_{v\in S} b_v d_v+4w\mathcal D,\qquad d_v=k_v+1-|E_v|.
 \tag{AX11}
\end{equation}
Indeed $|E_v|_b\ge b_v|E_v|$ and $\delta_*-b_v\le4\mathcal D$. At zero, if $|E_v|>k_v-\delta_*$ for every retained $v$, (AX10) gives the integral for the unit mass at $(0,\pi)$.

\subsection{The restricted annihilator}

Use the steps of F 6559--6686 shifted as in (MC18). At each time $t$ write
\begin{equation}
 \begin{aligned}
 \mathcal W_t&=\bigcap_{v\in S}[y_v^t\ge0],\qquad
 \widehat Z_c(\omega)_t=\mathcal W_t\cap
   \left[\sum_{v\in S}\omega_vy_v^t\ge c\mathcal D\right],\\
 L_v(s)&=[y_v^t\ge s],\quad O_v(z,b)=[\bar x_v^t(z)\ge-b],\quad
 J_v(s)=[\bar x_v^t(0)\bx y_v^t\ge s].
 \end{aligned}\tag{AX11a}
\end{equation}
The average for $\widehat Z_c(\omega)$ divides the weights and threshold by $\sum_{v\in S}\omega_v\ge1$. The window $\mathcal W$ imposes no condition outside $S$. Here $L_v$ gives a minimum weight, $O_v$ a maximum order at the indicated centre and $J_v$ a minimum of weight minus order. For the annihilator use time $-1/(8\rho)$. In F 6749--6766 restrict $G$ by (AX2), use the measures above at (AX3) and take the target
\begin{equation}
 \mathfrak H=\sum_{i=0,e,h}\ \sum_{v\in S_i}
 \big(L_v(R')+O_v(\pi_v,q_i)+J_v(\mathcal D)\big).
 \tag{AX12}
\end{equation}
Thus a step annihilates $G$ when the integral of $G(o+_{\rm W}X)$ times the ordered product of $P_{v,k_v}(\pi_v)T_v(\eta_v,\pi_v)$ sends it into $\mathfrak H$ for every such tuple. The two rules (E19a) follow by linearity.

Expand the translations from their variable arguments to $\pi_v$ about $z$. The coefficient of exponent $E_v$ raises weight by $|E_v|$ and moves order with loss $|E_v|+\mathcal D$ modulo $L_v(R')$. On the window, a surviving term has prefix support and $|E_v|\le k_v$. The projection kills the branch $L_v(d_v)$ since $d_v+|E_v|=k_v+1$, also for fractional $|E_v|$. For $O_v(z,d_v-3\mathcal D)\cap L_v(0)$ the nonterminal projection removes the error in $L_v(R')$, leaves weight at least $k_v$ and gives order at most
\begin{equation}
 d_v-3\mathcal D+|E_v|+\mathcal D=k_v+1-2\mathcal D\le k_v-\mathcal D .
 \tag{AX13}
\end{equation}
This gives $J_v(\mathcal D)$. Every foreign factor preserves these input and output steps, so factors before $v$ preserve the input and those after it preserve the output. No commutation or agreement with the removal order is required. See JD \texttt{WittAction/Translation} 296--331 and \texttt{DistributionModel} 180--185, 197--250, 263--302, 360--375.

For a nonempty lower set $I$ use $b=\mathbf1_I$ at $z-_{\rm W}o$ in (AX11). If all $d_v$ on $I$ were below $(h+3)\mathcal D$, the bound would be at most $(|I|h+7w_f)\mathcal D$. Thus order at least $(|I|h+10w_f)\mathcal D$ at $z$ ensures annihilation by $D_I(z,h)$ via (AX13). For a nonnegative mark $\omega\le1$ nondecreasing on each retained prefix, take $b=-\omega$ at zero, continuing its last retained value along any missing tail for this calculation. If $\deg_\omega G\le(c-10w_f)\mathcal D$, (AX11) gives
\begin{equation}
 \sum_v\omega_vd_v\le(c-10w_f+4w)\mathcal D<c\mathcal D.
 \tag{AX14}
\end{equation}
On the common splitting every piece of the weight threshold $c\mathcal D$ therefore has some weight at least $d_v$. The first branch gives annihilation by $\widehat Z_c(\omega)$, the weight step intersected with the window. This extends F 6794--6825 to a mark changing inside a row.

Finally, decompose a vector in the intersection of $D_S(o,0)$ and the annihilating step by all last-point projection products. A terminal level gives $L_v(R')$. A level with $k_v+1\le q_i$ gives $O_v(\pi_v,q_i)$ from input total at least zero (JD \texttt{DistributionModel} 233--239). Otherwise integrality gives (AX3). Compare the integral with unit mass at $(0,\pi)$ by expanding at zero. Each unequal scalar integral has some $|E_v|\le k_v-3\mathcal D$, hence $d_v\ge1+3\mathcal D$, so (AX13) handles the difference. The mass gives $G(o)$ times the projected vector. If $G(o)\ne0$, divide and sum to obtain membership in $\mathfrak H$ as in F 6827--6842. The shifted last-point loss $q_i+\mathcal D/8$ is below $2q_i$ and the total margin remains $3\mathcal D/4$.

\subsection{A line estimate with two degrees}

Here alone weight component $j$ by $p^j$ without dividing by $P$. Write $\deg_+$ for the same degree with component zero omitted. The order always uses all weights.

\begin{lemma}
On a Witt row of length $n\ge1$ over an infinite perfect field $\Bbbk$ of characteristic $p>0$, let $Q\ne0$ satisfy
\begin{equation}
 \deg Q\le N\vartheta,\qquad \deg_+ Q\le B\vartheta,\qquad
 \vartheta,B,N\in\mathbb Z_{>0},\quad B\le N .
 \tag{LN1}
\end{equation}
Set $\lambda=N/B$, $A=nB$, $\gamma=B\vartheta$. If $p>\lambda(A+2)^{n+1}$, points of order at least $\vartheta$ have at most $\lambda(A+2)^{n+1}$ distinct first coordinates over any common extension field.
\end{lemma}

\begin{proof}
Write $D_Iu$ for the coefficient of $Y^I$ in $u(X+_{\rm W}Y)$. At points $x$ over any extension domain the least nonzero weight in $u(x+_{\rm W}Y)$ defines order, with infinity for zero. Lowest parts multiply in a domain. Weighted homogeneity and the prefix property give
\begin{equation}
 \deg D_Iu\le\deg u-|I|,\qquad \deg_+D_Iu\le\deg_+u,\qquad
 \operatorname{ord}_xD_Iu\ge\operatorname{ord}_xu-|I| .
 \tag{LN2}
\end{equation}
For the second bound the first component produces no positive variable. For the last compare coefficients of $Z^I$ in $u(x+_{\rm W}(Y+_{\rm W}Z))$ using associativity. Assume
\begin{equation}
 p>\kappa_{\rm line}=\lambda(A+2)^{n+1}.
 \tag{LN3}
\end{equation}
At $t=0,\ldots,n-1$ let $S_t'$ be the first $n-t$ variables of this row. We construct a nonzero $R\in\Bbbk[S_t']$ and $\eta>0$ with
\begin{equation}
 \deg R\le\lambda(A+2)^{t+2}\eta,\qquad
 \operatorname{ord}_xR\ge\eta\quad\text{if}\quad
 \operatorname{ord}_xQ\ge(t+1)\gamma/A .
 \tag{LN4}
\end{equation}
The assertion includes all extension domains. For $t=0$ take $R=Q$ and $\eta=\gamma/A$.

Suppose $t\ge1$. The ideal generated by $D_IQ$ for $|I|<t\gamma/A$ contains a nonzero $F_0\in\Bbbk[S_t']$. Otherwise localize away from zero in $\Bbbk[S_t']$ and take a prime containing the proper extended ideal. In the quotient domain the coordinate tuple $x$ is algebraically independent on $S_t'$ and $\operatorname{ord}_xQ\ge t\gamma/A$. The preceding $R$ uses at most the next coordinate in addition to $S_t'$ and has order at least its preceding $\eta$. The enlarged set is lower and $S_t'$ contains coordinate zero. Thus JE \texttt{Main} 149--198, \texttt{mul\_order\_le\_weight}, gives
\begin{equation}
 p\eta\le\deg R\le\lambda(A+2)^{t+1}\eta<p\eta .
 \tag{LN5}
\end{equation}
This is the only use of the preceding polynomial. At each stage the derivatives defining the ideal are taken again from $Q$.

Call the points satisfying the hypothesis of (LN4) at the present $t$ the targets. For every integer $y\ge0$ define
\begin{equation}
 V_y=\{u:\deg_+u\le y,\ \deg u\le\lambda y,\ 
       \operatorname{ord}_xu\ge y/A\text{ at every target}\}.
 \tag{LN6}
\end{equation}
Products add indices. By (LN2) the ideal generators belong to $V_\gamma$. Write $F_0$ as a finite sum of products $vg$ with $v\in V_\gamma$ and $\deg g\le c$ for a common integer $c\ge0$. Put $L=\gamma+c$ and $d'=(A+2)L$.

Use columns indexed by exponents $\beta$ outside $S_t'$ with $|\beta|\le d'$. Let $m$ count them and $m_0$ count the light columns $|\beta|\le L$. Dividing each exponent component by $A+2$ and rounding down gives a light column with at most $(A+2)^t$ preimages, so
\begin{equation}
 1\le m_0,\qquad m\le (A+2)^t m_0 .
 \tag{LN7}
\end{equation}
Take coefficient rows of $u(X+_{\rm W}Y)Y^\alpha$ in these columns for $u\in V_y$, $\alpha$ outside $S_t'$ and $y+|\alpha|\le d'$. Unit rows occur for $u=1$, $y=0$. Over $\Bbbk(X)$ choose a basis minimizing the sum of costs $(d'-y,|\alpha|)$ in lexicographic order. Only finitely many costs occur. Any allowed row has zero coordinates on more expensive basis members, by basis exchange.

Replace the selected rows by the Taylor rows of $u X^\alpha$. In $(X+_{\rm W}Y)^\alpha$ the top $Y$ term is $Y^\alpha$, and all other $Y$ terms have smaller weight. Terms meeting $S_t'$ in $Y$ disappear in our columns. Thus the corrections use strictly cheaper rows and the simultaneous change is unitriangular. Every omitted coordinate is positive, so $u X^\alpha$ has weight at most $d'$ outside $S_t'$ by the first bound in (LN6). Expand it in the column monomials over $\Bbbk[S_t']$. These coefficients remain constant in the Taylor rows with $Y$ zero on $S_t'$. The Taylor matrix of the column monomials is unitriangular by weight. Consequently the original nonzero determinant $R$ belongs to $\Bbbk[S_t']$. This proves the required variant of JE \texttt{Eliminant} 141--183 even though the total degree can exceed $d'$.

Each selected row satisfies $y+|\alpha|\ge d'-L$. Otherwise multiply it by $F_0$, a nonzero scalar for these columns. Expanding the products $vg$ in $F_0$ gives rows from $vu\in V_{y+\gamma}$ shifted by $\alpha$ plus exponents of weight at most $c$ from the Taylor expansion of $g$. They all fit, and are strictly cheaper, contradicting the exchange property.

An original entry is zero unless $\alpha\le\beta$, when it is $D_{\beta-\alpha}u$. Its degree is at most $\lambda d'$. In each light column its order at every target is at least
\begin{equation}
 y/A-|\beta|+|\alpha|
 \ge L/A+(1-1/A)|\alpha|\ge L/A .
 \tag{LN8}
\end{equation}
The remaining orders are nonnegative. Adding column bounds in each determinant term gives (LN4) with
\begin{equation}
 \eta=m_0L/A,\qquad
 \frac{\deg R}{\eta}\le\frac{m\lambda d'}{\eta}
 \le\lambda A(A+2)^{t+1}\le\lambda(A+2)^{t+2}.
 \tag{LN9}
\end{equation}
The ratio $N/B$ occurs just once. At $t=n-1$ the hypothesis on $Q$ is order at least $\vartheta$ and $R$ is univariate. The first Witt component adds ordinarily. Thus each distinct first coordinate contributes multiplicity at least $\eta$, including when $\eta$ is fractional or exceeds $p$. The degree bound proves the lemma.
\end{proof}

\subsection{The three full identities}

Restore the weights $p^j/P$. The full pairs in F 5062--5077 and 8346--8379 are
\begin{equation}
 H\longleftrightarrow\widetilde H,\qquad
 \widehat X_1\longleftrightarrow\widetilde{\widehat X}_1,\qquad
 \widehat X_2\longleftrightarrow\widetilde{\widehat X}_2 .
 \tag{LN10}
\end{equation}
The $\widehat\Delta$ identification and two spares are scalar. For each full pair take $I$ to be the two rows and $z(u)=(u,u)$ on $I$. Put $h_*=2g+4q+2$ and, for a side length $K_{\rm id}$ to be specified, set
\begin{equation}
 \begin{aligned}
 B&=N_e+N_h,\qquad \omega=\mathbf1_{S_e\cup S_h},\qquad Z_N=\widehat Z_N(\mathbf1_S),\\
 \Gamma_I&=Z_N\vee\widehat Z_B(\omega)\vee
       \bigvee_{0\le m<K_{\rm id}}D_I(z(m),h_*) .
 \end{aligned}\tag{LN11}
\end{equation}
Both weight terms include the window. The early row has constant mark one and the final row has marks $0,1,\ldots,1$. By (AX2),
\begin{equation}
 \deg_\omega G\le (B-20w_f)\mathcal D .
 \tag{LN12}
\end{equation}
In particular the argument of (AX14) gives, for a surviving integral,
\begin{equation}
 \sum_v\omega_v(k_v+1-|E_v|)\le (B-20w_f+4w)\mathcal D<B\mathcal D .
 \tag{LN13}
\end{equation}
Thus both weight terms annihilate the tests. For the grid terms the graph order needed above is bounded by $(h_*+10)w_f\mathcal D$. At transfer the allowance $r_*/3$ suffices since $4w_f^2(h_*+10)\le R_0$. The two later polar weights are unchanged.

We prove $D_I(z(u_*),4q)\le\Gamma_I$ for every parameter $u_*$. Work at any shifted index. Take $v_0$ in the left step and $\varphi$ a linear functional zero on the right step. Subtract $o$ in the Witt group from the target and grid centres to get $a_*,a_m$. As in F 6874--6884 take
\begin{equation}
 U(\xi)=\varphi\left(\left(\prod_{v\in I}^{\rm ord}T_v(a_*,\xi)\right)v_0\right).
 \tag{LN14}
\end{equation}
Expand at zero inserting all projections from level zero through $R'$ at each moving block. The floors (AX3) apply only to the pairing. Each foreign factor preserves the required steps, as for (AX13). Thus the resulting vector retains the window and has weight at least $k_v$ at every moving block. The weights elsewhere on $S$ remain nonnegative. By JD \texttt{Defs} 146--173, $\varphi$ kills the term if
\begin{equation}
 \sum_{v\in I}k_v\ge N\mathcal D
 \qquad\text{or}\qquad \sum_{v\in I}\omega_v k_v\ge B\mathcal D .
 \tag{LN15}
\end{equation}
As $R'>N\mathcal D$, surviving levels are nonterminal. Each increment monomial at $v$ uses the prefix through $v$ and has weight at most $k_v$. An unmarked slot in $I$ is a final first slot, so contains no positive increment. Counting positive components of both input rows gives
\begin{equation}
 \deg U\le N\mathcal D,\qquad \deg_+ U\le B\mathcal D .
 \tag{LN16}
\end{equation}
These estimates on the interpolation polynomial follow from (LN15) independently of the bounds on $G$.

Expand afresh at $a_m$ with projections centred at matching representatives modulo $p^n$. The same high sums die. For a term of weight below $\mathcal D$ each surviving block ends at order at most $4q\mathcal D+|E_v|+\mathcal D\le(4q+2)\mathcal D$. Its nonterminal projection removes the error of weight at least $R'$. This fits $h_*$, so $\varphi$ kills it. Hence $\operatorname{ord}_{a_m}U\ge\mathcal D$ (JD \texttt{Interpolation} 94--114). The expansions agree as polynomial identities over the infinite field.

Return to the original coordinates, using the same row twice,
\begin{equation}
 Q(X)=U\big((X,X)-_{\rm W}o|_I\big).
 \tag{LN17}
\end{equation}
Constant translations preserve both degrees in (LN16). Identifying the two row increments adds exponents of the same weight. Cancellations can only increase order. Multiplying weights by $P=p^{n-1}$ gives (LN1) with $\vartheta=P\mathcal D$ and orders at least $\vartheta$ at $0,\ldots,K_{\rm id}-1$. Their first coordinates are distinct for $p>K_{\rm id}$. If $K_{\rm id}>\kappa_{\rm line}$ the lemma forces $Q=0$. Thus $\varphi(v_0)=Q(u_*)=0$, proving the inclusion by linear separation.

In both modes $r_e<r_h<r-34$ and $n<2^{22}$. Hence $1\le B<2^{r_h+1}<N$, $\lambda<2^r$, and $nB+2<2^{r_h+24}$. Take
\begin{equation}
 \begin{aligned}
 k_{\rm id}&=r+(n+1)(r_h+24),\qquad \kappa_{\rm line}<K_{\rm id}=2^{k_{\rm id}},\\
 G_f&=\max\{k_{\rm id},8(r+J_f+42)\}.
 \end{aligned}\tag{LN18}
\end{equation}
The prime can exceed these fixed side lengths independently of $\mathcal D$. Each identity uses one parameter. The bound $2^{G_f}$ is per graph, with at most $8w_f$ families and two weight terms per family as allowed after (L6). The extra average uses nonnegative weights summing to one on second entries. Its shift costs at most the maximum corner shift plus $B/\rho$, where $B/\rho\le N/\rho$. This calculation concerns exact points only. The determinant on valuation discs used in the next section is separate.

\section{Two integral closures and the last cut}\label{sec:scalarclosure}

The positive components of the three full final rows have a smaller degree allowance than their first components. A relation in the full ring can spend this allowance on a multiplier whose degree we cannot read from its value at a centre. We first produce one polynomial in the first components that works on every relevant disc. We use it in a second, entirely scalar ideal. After selecting the factors in the scalar ideal power, we return only the selected copies of that polynomial to the full ring.

\subsection{The two degrees}
Here F denotes Fang, Li, Liao and Tang \cite{FLLT}. Use their graphs and ideals at lines 5037--5119 with the current data, including the four auxiliary rows of (E20)--(E24). Set $\beta=\beta_f$, $\beta_e=2^{1024}$, $\chi=2^{424}$ and $P=p^d$. Work over $\overline{\mathbb F}_p$. A scalar polynomial here uses only first components. Unless otherwise specified, degrees are divided by $P$. For the final system $\deg_f$ assigns component $j$ of row $y$ degree $c_y p^j/P$. The second degree $\deg_+$ assigns $p^j/P$ to the components $j>0$ of $\widetilde H,\widetilde{\widehat X}_1,\widetilde{\widehat X}_2$, and zero elsewhere. We use maximum degree on polynomials, including the bound for each monomial. First work without the two spare copies. Write
\begin{equation}
\begin{gathered}
 g_\beta=\beta/2^{230},\qquad
 \delta=(\widetilde H_0^{\beta-c_\Delta g_\beta}
          \widetilde{\widehat\Delta}_0^{g_\beta})^P,\quad
 \upsilon=\widetilde{\widehat u}_0^{\beta P},\quad
 \zeta=\widetilde Z_0^P,\\
 \eta=\zeta^6\delta^3\upsilon,\qquad B_*=\widetilde H_0^P\delta^4,\qquad
 \widetilde Y_l=\widetilde{\widehat X}_l/\widetilde H^{c_l}
 \quad(l=1,2).
\end{gathered}\tag{SC1}
\end{equation}
The quotients are Witt quotients and $c_l=c_{X_l}\le2T$. The corresponding early expressions carry subscript $e$, using $\beta_e$ and $H$ in place of $\beta$ and $\widetilde H$, and we write $Y_l$ for the early quotient. Since $c_\Delta<2^{211}$, the exponent of $\widetilde H_0$ in $\delta$ is at least $\beta P/1.001$. In particular $B_*\mid\delta^5$.

Let $f$ be the nonzero specialized polynomial from the rank argument. Use $D_J$ for extraction of the monomial with index $J$ in the Witt increment. Write $w(J)$ for unnormalized weight, $|J|=w(J)/P$, and $\Theta=a_TP$. The two statements required from (RA17)--(RA20) are
\begin{equation}
 \delta_e(D_J f(Y))^\chi\in\mathcal V_q\quad (|J|<a_T+1),
 \qquad
 \log\nu(R(x_{1,0},x_{2,0}))\le K\sigma-\varrho .
 \tag{SC2}
\end{equation}
Here $R\ne0$ has ordinary polynomial degree at most $K=2^k<p$ and the last inequality holds on \emph{every} disc of type $(36cP,\Theta)$ for $f$. Its centre $x$ has $\log\nu(x_{l,j})\le p^j\sigma$ and its radius is $\exp(-\varrho)$. The inequality for $R$ is the constant coefficient of the order-one estimate. Crucially the polynomial is fixed before choosing the valuation. In S, \texttt{WittVanishing/JetElimination/Defs}, lines 54--103, the centre algebra and valuation are part of the disc. The order-one conclusion in \texttt{Main}, lines 330--354, is simultaneous on the prescribed set of discs.

\subsection{Returning a scalar factor to the Taylor ideal}
Take
\begin{equation}
 t=D_c=2^{b-J_f+700},\qquad h=2^{744},\qquad
 W_+=h+\chi a_TnK,\qquad \Gamma=\delta^t R(\widetilde Y_{1,0},\widetilde Y_{2,0})^{\chi\Theta}.
 \tag{SC3}
\end{equation}
We use $b$ for the binary exponent of $D$ and $b_{\rm base}$ for the integer base. Since $K\le2^{b-200}$, $a_T<2^{28}$, $T\le2^{201}$, $n<2^{22}$ and $t\ge2$,
\begin{equation}
 (t-1)\beta\ge 2^{b+699}>1.001\,\chi a_TK(2T+n-1).
 \tag{SC4}
\end{equation}
The possible pole in $\widetilde H_0$ before multiplying by $\delta^t$ has exponent at most $2TK\chi a_TP$. Thus $\Gamma$ is a nonzero scalar polynomial homogeneous of degree $t\beta$. Nonvanishing follows from algebraic independence of the dehomogenized first coordinates.

Adjoin an indeterminate $\tau$ and divide every component $j>0$ of the three full final rows by $\tau^{p^j}$ before forming their Witt quotients. Write $\widetilde Y^{\,\rm div}$ for the resulting pair. Form the ideal
\begin{equation}
 I_T=(g_J^\sharp:w(J)<\Theta),\qquad
 g_J^\sharp=\tau^{hP}\delta(D_J f(\widetilde Y^{\,\rm div}))^\chi .
 \tag{SC5}
\end{equation}
Give $\tau$ degrees $0,1/P$. Each nonzero generator is homogeneous in these two degrees, of degrees $\beta,h$. Indeed, the division makes the second degree of each divided component zero. To see polynomiality write $\widetilde H=[\widetilde H_0](1+V)$ with $V_0=0$ in the truncated Witt ring as in F 8069--8077. Since $V^n=0$, the negative binomial expansion involves at most $n-1$ copies of $V$. Component $j$ of the inverse power needs at most $(c_l+n-1)p^j$ powers of $\widetilde H_0$ to clear its pole. Before the division, each component $j$ of $\widetilde Y_l$ has positive degree at most $np^j/P$, counting its numerator and the copies of $V$. These assertions follow from the weighted homogeneity of Witt addition and the separate homogeneity in each factor of a product. The ordinary unnormalized weight of any $D_Jf$ is at most $36cP$. Thus $36cn\chi<h$ clears the $\tau$ pole and $36c(2T+n)\chi<\beta/1.001$ suffices for the first-component pole.

\heading{Inner closure}
We claim
\begin{equation}
                     \tau^{W_+P}\Gamma\in\overline{I_T}.
 \tag{SC6}
\end{equation}
Take any real valuation $\nu$ in multiplicative notation on the fraction field bounded by one on this polynomial ring. It is trivial on the constant field. Put
\begin{equation}
 \alpha=-\log\nu(\widetilde H_0),\quad v_\tau=-\log\nu(\tau),\quad
 h_0=-\frac{\log\nu(\delta)}{\beta P},\quad
 \sigma=(2T+n-1)\alpha+n v_\tau .
 \tag{SC7}
\end{equation}
Then $\alpha\le1.001h_0$. In the divided rows the numerator costs at most $v_\tau$ per unit of unnormalized weight, the first-component inverse costs $c_l\alpha$ and each copy of $V$ costs at most $\alpha+v_\tau$. This gives $\log\nu(\widetilde Y^{\,\rm div}_{l,j})\le p^j\sigma$ with no restriction comparing $v_\tau$ to $\alpha$.

Set
\begin{equation}
 \mu=-\chi\max_{w(J)<\Theta}\log\nu(D_J f(\widetilde Y^{\,\rm div})).
 \tag{SC8}
\end{equation}
The maximum is finite since $f\ne0$ and the two divided quotient rows are algebraically independent over the constants. Indeed, over the field of the other rows and $\tau$ the division of the numerator components and the multiplication by an invertible Witt row are invertible changes of variables.

For $\mu\ge0$ set $\varrho=\mu/(\chi\Theta)$. Each low derivative has logarithmic value at most $-\Theta\varrho$. Each higher derivative has logarithmic value at most $36cP\sigma$ by weight, and subtracting $w(J)\varrho$ gains at least $\Theta\varrho$. This is exactly the disc condition in F 8497--8507. Complete the rows beyond length $n$ by zeros if needed. Apply (SC2) at this centre. For $\mu<0$ the degree of $R$ alone suffices. As the first coordinates are unchanged, in both cases
\begin{equation}
 \chi\Theta\log\nu(R(\widetilde Y_{1,0},\widetilde Y_{2,0}))
       \le\chi a_TPK\sigma-\mu .
 \tag{SC9}
\end{equation}
It follows from (SC3)--(SC4) that
\begin{equation}
\begin{aligned}
 \log\nu(\tau^{W_+P}\Gamma)
 &\le -t\beta Ph_0-W_+P v_\tau+\chi a_TPK\sigma-\mu\\
 &\le -\beta Ph_0-hP v_\tau-\mu
   =\max_{w(J)<\Theta}\log\nu(g_J^\sharp).
\end{aligned}\tag{SC10}
\end{equation}
The valuative criterion for integral dependence gives (SC6) in this ring. See S, \texttt{src/Lib/Valuation/}\allowbreak\texttt{AbsoluteValue/}\allowbreak\texttt{ValuativeCriteria.lean}, lines 221--224. The ring at this fixed prime is Noetherian and embeds faithfully in its fraction field. The comparison used only the displayed derivatives. At the divided inputs an arbitrary multiplier could have a pole.

\begin{plate}{Choosing the factors before lifting}{Two integral closures and the degree left for a multiplier}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,6.55){A count with $b'=8$ and $\mathcal D=3$};
\foreach \y/\a/\b/\c in {5.3/9/2/0,3.9/8/0/0,2.16/4/7/0,.76/4/0/4}{
 \foreach \i in {1,...,11}{
 \pgfmathsetmacro{\x}{3.8+.94*\i}
 \ifnum\i>\a
 \ifnum\i>\numexpr\a+\b\relax
 \ifnum\i>\numexpr\a+\c\relax
 \draw[ink!25,thin] (\x,\y) circle (.24);
 \else\fill[ochre](\x-.22,\y-.22) rectangle(\x+.22,\y+.22);\fi
 \else\draw[ochre,very thick](\x,\y) circle (.24);\fi
 \else\fill[pine] (\x,\y) circle (.24);\fi}}
\node[anchor=west] at (.2,5.3){$s=2\le\mathcal D$};
\node[anchor=west] at (.2,3.9){keep eight};
\node[anchor=west] at (.2,2.16){$s=7>\mathcal D$};
\node[anchor=west] at (.2,.76){keep four of each};
\draw[guide](.33,3.05)--(14.68,3.05);
\end{tikzpicture}
\plnote{A green disc is a scalar graph factor and an orange ring is a copy of $\Gamma$. For $s\le\D$ there are already $b'$ graph factors. Otherwise the second passage, into the full ring, gives $s-\D$ Taylor factors (squares). The counts are illustrative.}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,6.68){The remaining positive-component degree};
\draw[ink,->](1.08,.9)--(14.49,.9) node[right]{$s$};
\draw[ink,->](1.08,.9)--(1.08,6.02);
\fill[mist] (4.44,3.48)--(13.4,5.41)--(4.44,5.41)--cycle;
\draw[hot,dashed](1.08,5.41)--(13.4,5.41);
\draw[plotline](4.44,3.48)--(13.4,5.41);
\draw[guide,dashed] (4.44,.9)--(4.44,3.48) (13.4,.9)--(13.4,5.41);
\node[below=5pt] at (4.44,.9){$\D$};
\node[below=5pt] at (13.4,.9){$M_*$};
\node[text=ochre] at (8.02,5.91){ceiling $H_+-b'h$};
\node[anchor=west,text=pine] at (5.52,2.4){$sW_+-(s-\D)h$};
\node[anchor=west] at (1.36,1.64){scalar};
\end{tikzpicture}
\plnote{For $s>\D$ the distance to the ceiling is $(M_*-s)(W_+-h)$. It is smallest when all the selected factors are $\Gamma$. The other degree is fixed by homogeneity.}
\caption{The count in (SC15)--(SC18) and a schematic of the resulting inequality. The separate congruences at the early and final graphs are checked after this selection.}
\label{fig:lift}\end{plate}

\subsection{The scalar ideal}
Let $G$ consist of the $P$th powers of the actual first-component $O,Z$ graph differences, including the zero-output graph and $\zeta-\upsilon-\delta$ (F 8283--8293). In the ring on first components alone put
\begin{equation}
 I_s=(G,\Gamma,B_*^{D_c}),\qquad U_*=(\delta^4\upsilon)^{D_c}.
 \tag{SC11}
\end{equation}
We show below that $U_*\notin\overline{I_s}$. Here is what this assertion gives in place of (E48). By the same valuative criterion on the scalar fraction field, there is one absolute value bounded by one on the scalar ring with $\nu(U_*)$ strictly greater than every generator value. Use $\alpha,h_0$ as in (SC7). Comparison with $B_*^{D_c}$ gives $\nu(\upsilon)>\nu(\widetilde H_0^P)$, whence
\begin{equation}
 (1-1/\beta)\alpha<v_u\le\alpha,\qquad \alpha>0,\qquad
 v_u=\log\nu(\widetilde{\widehat u}_0/\widetilde H_0).
 \tag{SC12}
\end{equation}
The upper bound uses $\nu(\widetilde{\widehat u}_0)\le1$. Every member of $G$ has logarithmic value less than $-4D_c\beta Ph_0$. Removing $P$th powers, subtracting the zero-output error and dividing by $\widetilde H_0^\beta$ bounds the logarithmic value of every dehomogenized equation error by $\beta(\alpha-4D_ch_0)\le0$. Finally comparison with $\Gamma$ gives
\begin{equation}
 \chi\Theta\log\nu(R(\widetilde Y_{1,0},\widetilde Y_{2,0}))
      < -(4D_c-t)\beta Ph_0<0 .
 \tag{SC13}
\end{equation}
These conclusions require no extension of the scalar absolute value to the positive components.

\subsection{Selecting the factors in the two powers}
Let $\mathcal D$ be the admissible degree unit. Use
\begin{equation}
\begin{gathered}
 m_q=2^{151}(20\cdot2^{600}+3)^q,\qquad
 m_a=m_q\mathcal D,\qquad r_*=2^{150}\mathcal D,\qquad b'=8m_a+2r_*,\\
 A_c=20\beta D_c b',\qquad v=(20\beta+2)D_c b',\qquad
 L_f=11\beta(b'+v),\\
 M_*=b'+\mathcal D,\qquad H_+=M_*W_+,\qquad
 P_0=(\zeta_e^6\upsilon_e)^{m_a}.
\end{gathered}\tag{SC14}
\end{equation}
All normalized thresholds are fixed before the common stage. In particular the quotients $6v/\mathcal D$, $L_f/\mathcal D$ and $H_+/\mathcal D$ are already fixed. At the selected prime choose $Q$, its specialization $f$, and $R$. If $U_*$ is integral over $I_s$, fix integral equations both for it and for (SC6). Only now increase $\mathcal D$ at the same stage to exceed their degrees and the finite index counts below (F 7355--7374, 8014--8030). Indeed if $x$ is integral over $I$ by an equation of degree $s$, then $x^j\in I^{\max(0,j-s+1)}$ by induction, multiplying the equation by $x^{j-s}$ for $j\ge s$. We may thus lose $\mathcal D$ powers separately in each application.

Suppose $U_*\in\overline{I_s}$. Raise it to $v/D_c$ and multiply by $\delta^{b'}$. Since $v/D_c-\mathcal D\ge20\beta b'+M_*$, this gives
\begin{equation}
 \psi=\delta^{b'+4v}\upsilon^v\in I_s^{20\beta b'+M_*}.
 \tag{SC15}
\end{equation}
Keep the homogeneous component of degree $\beta(b'+5v)$, projecting the multiplier of each product to the complementary degree. The generators may have different degrees. A product with at least $20\beta b'$ copies of $B_*^{D_c}$ supplies $B_*^{A_c}$. Its remaining multiplier is scalar. Otherwise select exactly $M_*$ factors from $G$ and $\Gamma$ and absorb the surplus into a scalar multiplier.

Let $s$ of these $M_*$ factors be $\Gamma$. If $s\le\mathcal D$, keep $b'$ graph factors and absorb all else in the multiplier. If $s>\mathcal D$, use (SC6) in the full ring with $\tau$ to get
\begin{equation}
                 \tau^{sW_+P}\Gamma^s\in I_T^{s-\mathcal D}.
 \tag{SC16}
\end{equation}
Project the products on the right to the two degrees $st\beta,sW_+$. The multiplier left after removing $s-\mathcal D$ factors $g_J^\sharp$ has degrees $st\beta-(s-\mathcal D)\beta$ and $sW_+-(s-\mathcal D)h$. After $\tau=1$ the latter degree can only decrease. Keep the $M_*-s$ graph factors too. This makes $b'$ factors in total, with
\begin{equation}
 sW_+-(s-\mathcal D)h\le H_+-b'h
 \quad\text{since the difference is } (M_*-s)(W_+-h)\ge0.
 \tag{SC17}
\end{equation}
Write $g_i$ for a member of $G$ or an unlifted $\delta(D_J f(\widetilde Y))^\chi$, $|J|<a_T$. Each has homogeneous degree $\beta$. We have proved an actual representation
\begin{equation}
\begin{gathered}
 \psi=B_*^{A_c}w_0+x,\qquad \deg_+ w_0=0,\qquad
 x=\sum y\prod_{i=1}^{b'}g_i,\\
                 \deg_f y=5\beta v,\qquad \deg_+y\le H_+-b'h .
\end{gathered}\tag{SC18}
\end{equation}
Degree statements allow a zero term. The sum $x$ is scalar, even though individual summands may use positive components. The two projections are essential for the bound on the actual multipliers.

\subsection{The two errors and the polar weights}
For the incoming space test only the linear span of products
\[
 P_0 y\prod_{i=1}^{b'}(\eta g_i),\qquad
       \deg_f y\le11\beta v,\qquad \deg_+ y\le H_+-b'h ,
\]
now allowing spare variables in $y$. The spares have the weights of their copied rows for $\deg_f$ and are scalar. Each full product has final degree at most $L_f$ and positive degree at most $H_+$. We first prove that this restricted test suffices. Set
\[
 z=\eta^{b'}\zeta^{6v}\psi=(\eta\delta)^{b'+v},\qquad
 w'=\eta^{b'}\zeta^{6v} w_0 .
\]
The first error
\begin{equation}
 P_0(z-B_*^{A_c}w')=P_0\eta^{b'}\zeta^{6v}x
 \tag{SC19}
\end{equation}
belongs to the span by (SC18), since $\zeta^{6v}$ adds $6\beta v$ and no positive degree.

For the second error let $C_*=(\delta^5/B_*)^{A_c}$. Then
\begin{equation}
 \delta^{5A_c}w_0=C_*\psi-C_*x,\qquad
 6v-v-5A_c-b'=(10D_c-1)b'\ge0 .
 \tag{SC20}
\end{equation}
Expand $\zeta^{6v}$ in $w'$ in powers of $\upsilon,\delta,\zeta-\upsilon-\delta$. Retain every term divisible by $\upsilon^v$. From the others with at least $5A_c$ factors $\delta$, use (SC20) and retain the part with $C_*\psi$, again divisible by $\upsilon^v$. The error uses $-C_*x$. All remaining terms have at least $b'$ copies of the graph $\zeta-\upsilon-\delta$ and scalar multipliers. Write $\upsilon^v z'$ for the retained sum. In particular $z'$ is scalar.

Expand $B_*^{A_c}$ alone using the two spare copies of $\widetilde H_0$ and $\widetilde{\widehat\Delta}_0$ and the corresponding differences (F 7987--7996). For every term $p_1$ in this expansion the second error is
\begin{equation}
                       P_0p_1(w'-\upsilon^v z').
 \tag{SC21}
\end{equation}
We have $\deg_f C_*=(\beta-1)A_c$ and $\deg_f p_1=(4\beta+1)A_c$. Thus the replacement preserves degree and
\[
 \deg_f w'=L_f-(4\beta+1)A_c=\beta[7v+(11-12D_c)b'],
 \qquad \deg_f z'=\deg_f w'-\beta v .
\]
After $P_0$ and the $b'$ factors $\eta g_i$ are removed, the degree of the multiplier including $p_1$ is $L_f-11\beta b'=11\beta v$. All factors added to $x$ or $w_0$ are scalar. Thus (SC21) belongs to the very same span as (SC19).

Compare $P_0w'p_1$ with $P_0\upsilon^v z'p_1$. If the ordinary weight of the differences in $p_1$ reaches $r_*$, some copy graph receives order at least $r_*/2$. Apply the copy tests in the meet \emph{after} the cut. Otherwise the first representative contains $\zeta^{6v}$ and has polar order at least $6v$. For the second, both $u$ rows and both spares have polar weight zero. The early factor costs $6m_a\beta_e/\beta$, each difference costs at most its ordinary weight, and the remaining final rows cost at most their homogeneous degree divided by $\beta$ (F 7647--7656). Hence
\begin{equation}
 \deg_\omega(P_0\upsilon^v z'p_1)
 \le 6m_a\beta_e/\beta+6v+(11-12D_c)b'+r_*
 \le 6v-r_* .
 \tag{SC22}
\end{equation}
The last step uses $\beta_e\le\beta$, $D_c\ge1$ and $b'=8m_a+2r_*$. These are the two actual representatives for the cut of F 7667--7699.

\subsection{Transfer with both degree bounds}
Add $\deg_+y\le H_+$ to (E21) at every early step. The substitutions and interpolation there act on early variables alone. They preserve this additional bound. Set all four early auxiliary centres to zero and take the meet with the final equation and four identity graph families as in F 8303--8310. We prove annihilation of the restricted span above. All tests below include their multipliers.

If at least $2r_*$ factors are graph generators, each contributes order one on its graph. Some one of at most $2w_f$ graphs receives order at least $r_*/(2w_f)$, sufficient since $4w_f^2(2g+4q+12)<2^{150}$. Otherwise extract $8m_a$ Taylor factors, leaving the remaining $b'-8m_a$ factors in the multiplier. Write $\delta_e'$ for $\delta_e$ on the final copies, so $\delta=(\delta_e')^{\beta/\beta_e}$. The extracted product including $P_0$ is
\[
 P_0(\zeta^6\upsilon)^{8m_a}(\delta_e')^{32m_a\beta/\beta_e}
              \prod_{\nu=1}^{8m_a}(D_{J_\nu} f(\widetilde Y))^\chi .
\]
Expand exactly $12m_a$ copies of $\delta_e'$ as $\delta_e+(\delta_e'-\delta_e)$. In the latter difference change the two first coordinates in succession. Since we take $P$th powers, each summand has a $P$th power of one of the two identity differences. With at least $r_*$ differences a graph receives order at least $r_*/2$. In this case keep the new derivatives untranslated and clear their poles with the at least $20m_a$ remaining new copies. No old copies are required. In the other case we have at least $11m_a$ old and $20m_a$ new copies, since $r_*\le m_a$.

For this second case use Witt translation with $\mathcal E=\widetilde Y-_{\rm W}Y$. Associativity gives
\[
 D_J f(\widetilde Y)=
   \sum_{J'}D_{J'}f(Y)\,[z^J](\mathcal E+_{\rm W}z)^{J'} .
\]
The bracket has weight $|J'|-|J|$ in $\mathcal E$. With $E_X,E_H$ the new rows minus the old in Witt arithmetic, the numerator of $\mathcal E_l$ is
\[
 E_XH^{c_l}-\widehat X_l\big((H+E_H)^{c_l}-H^{c_l}\big).
\]
The denominator is $(H\widetilde H)^{c_l}$, kept in the original variables. Every product in the expanded numerator contains a graph difference. By separate homogeneity in each factor of a Witt product, its component $j$ receives at least $p^j/P$ total order on the three identities for $H,\widehat X_1,\widehat X_2$. Witt addition preserves this bound, and multiplication by the inverse still uses numerator entries of total component weight $p^j/P$. Clear the poles before applying any graph test.

For clarity, the final homogeneous degree of the numerator in component $j$ is at most $c_l p^j/P$, even counting each difference with the weight of its new row. The inverse contributes $-c_l p^j/P$ in new rows with the first-component poles included. Thus using copies already present to clear the poles preserves the upper bound $L_f$. For ordinary early and positive final weights, a numerator uses at most $c_l+1$ row factors, and each inverse uses at most $n-1$ further positive factors after extracting the first component. Indeed a component $j$ of the product has weight $p^j/P$ in each such factor, and addition uses only components of index at most $j$ with their total weight preserved. Both $|J'|$ and $|J'|-|J|$ are at most $36c$. Including the old derivative, the difference numerator and both inverses, each ordinary early or positive final charge per translated summand is bounded by $4(36c)2^{220}<2^{320}$ since $c_l+n+1<2^{220}$. Multiplication by $P$ gives a bound for each first-component pole exponent as well. Consequently $m_a$ old and $m_a$ new copies suffice to clear all poles, by $8\chi\,2^{320}<\beta_e/2$. The untranslated case needs just the new copies. For the whole product we have
\begin{equation}
 \deg_+\le H_+-hb'+h(b'-8m_a)+8m_a\chi\,2^{320}=H_+ .
 \tag{SC23}
\end{equation}

If at least $r_*$ of the $8m_a\chi$ translated indices have $|J'|\ge a_T+1$, each of those contributes more than one unit of difference order. On each expanded term one of the three graphs receives at least $r_*/3$. Otherwise group the low indices by equality in batches of $\chi$. At the fixed prime there are fewer than $m_a$ possible indices by the choice of $\mathcal D$. Incomplete batches lose fewer than $m_a\chi$ occurrences, leaving at least $m_a$ full batches. Select exactly $m_a$. To each give four copies of $\delta_e$ and one $\zeta_e^6\upsilon_e$ from $P_0$. By (SC2) each resulting factor belongs to $\eta_e\mathcal V_q$. The remaining copies suffice for the poles even of the translation coefficients of the selected batches. The early ordinary weight including the old factors is at most
\begin{equation}
 (7\beta_e+12\beta_e+8\chi\,2^{320})m_a
      <20\beta_e m_a<11\beta_e(16m_a-m_a).
 \tag{SC24}
\end{equation}
The same upper bound holds on the multiplier by additivity of weighted degree on nonzero polynomial products. Removing the purely early factors leaves the final bounds unchanged. The third bound of (E21) is redundant at $q$. This proves the claimed annihilation without requiring an annihilator to be closed under multiplication.

\heading{Detection}
For the two modes, an integer check on (SC14) is
\begin{equation}
\begin{gathered}
 H_+/\mathcal D<(8m_q+2^{151}+1)(a_T n+1)2^{424+k}<2^{r_h-10},\\
 11\beta_e\cdot16m_q+10w_f<2^{r_e},\qquad
 L_f/\mathcal D+2^{r_e}+10w_f<2^{r-34},\\
 H_+/\mathcal D+10w_f<2^{r_h},\qquad
 2^{150}\le6v/\mathcal D\le2^{r-30}.
\end{gathered}\tag{SC25}
\end{equation}
For the first line, $h<2^{424+k}$ and the middle integer has binary length $27479249$ or $25145443$, respectively. The other checks use (SC14) with $\mathcal D=1$ for the normalized counts. Use $\gamma=6v/\mathcal D-2^{150}+10w_f$ and $h'=6v/\mathcal D-10w_f$ in (L10). The gap exceeds two. The two representatives in (SC22) now qualify by (SC21), (SC23)--(SC25). Take the meet of the resulting cut with the two spare copy families. The smaller source lies in both copy families. By (L14) and F 7947--7961 the new cost is at most $2^{r+12}$ times the incoming budget. Summing over the expansion and using (SC19) forces annihilation of $P_0(\eta\delta)^{b'+v}$. This product is nonzero at the common point by the prime exclusions of F 8429--8434. With the relative defect estimate of the following budget, the strict gap in (E47) contradicts detection. Thus $U_*\notin\overline{I_s}$, as required in (SC12)--(SC13). The family and its stage have been kept fixed in both alternatives.

\subsection{The two calibrations and the terminal slope}
We give the scalar calculation since the number of divisions has changed. In this subsection write $M_0=X_1^{a_1}X_2^{a_2}$ and $N=X_1^{b_1}X_2^{b_2}$ for the integer monomials of F 3012--3025. The rows of exponents are unimodular, $0\le a_i\le b_i$, $b_i\ge1$ and $b_1+b_2\le2^{17}$. Write $L=\log(3M)$, $T=L/\log b_{\rm base}$, $T_N=\log_{b_{\rm base}}N$ and $B_0=\beta/2^{400}$. We have $|T_N-T|<1$. Starting with $z_0=M_0N^2$, use the integer divisions of F 5007--5036,
\begin{equation}
\begin{gathered}
 j_i=\lfloor B_0\log_N z_{i-1}\rfloor-2,\qquad
 z_{i-1}^{B_0}=N^{j_i}z_i+R_i,\qquad 0\le R_i<N^{j_i},\\
 N^2\le z_i<N^3,\qquad 2B_0-2\le j_i<3B_0 .
\end{gathered}\tag{SC26}
\end{equation}
With $u=b_{\rm base}$ and $c_0=\lceil6T\rceil$, the two division equations calibrating the last entry and $N$ are
\begin{equation}
 u^{c_0}=z_\ell Q_z+R_z,\qquad
 u^{c_0 B_0}=N^{B_0}Q_N+R_N ,
 \quad 0\le R_z<z_\ell,\quad 0\le R_N<N^{B_0}.
 \tag{SC27}
\end{equation}
Let $\lambda(Y)$ denote the logarithmic absolute value of the dehomogenized first component, extended additively on monomials. For a single division input or $X_i$ of integer value $y$,
$\lambda(Y)\le c_y\alpha\le(\log_{b_{\rm base}}\max(1,y)+1)\alpha$. Even a zero integer remainder uses the weight bound. The equation errors have logarithmic value at most zero by (SC12) and the graph comparison there. The left values $c_0v_u,c_0B_0v_u$ exceed $(3T_N+1)\alpha,(B_0T_N+1)\alpha$, respectively, which bound the remainders. Hence the products on the right have exactly the left values. The quotient weights are at most $c_0-\log_{b_{\rm base}}z_\ell+1$ and $B_0(c_0-T_N)+1$. Since $c_0B_0/\beta<1$, we obtain
\begin{equation}
\begin{aligned}
 \lambda(z_\ell)&>(\log_{b_{\rm base}}z_\ell-2)\alpha>1.5T\alpha,\\
 (T_N-2/B_0)\alpha&<\lambda(N)\le(T_N+2^{17})\alpha<1.01T\alpha .
\end{aligned}\tag{SC28}
\end{equation}
The upper bound counts the exponents of $N$. If $\lambda(z_i)>1.5T\alpha$, then
$\lambda(R_i)\le(j_iT_N+1)\alpha<j_i\lambda(N)+7\alpha$. The product dominates both the remainder and the equation error, giving $B_0\lambda(z_{i-1})=j_i\lambda(N)+\lambda(z_i)$. Since $\lambda(N)>.99T\alpha$ and $j_i\ge2B_0-2$, this propagates the same lower bound to $z_{i-1}$.

Put $\omega(Y)=(\log N)\lambda(Y)/\lambda(N)$. By (SC28) and $\lambda(z_\ell)\le(3T_N+1)\alpha$, the terminal error is at most $8L$. Each real logarithmic division adds $\log(1+R_i/(N^{j_i}z_i))\in[0,N^{-2}]$. Summing backwards and cancelling $N^2$ gives
\begin{equation}
 |\omega(M_0)-\log M_0|\le e_{\rm div}=8L/B_0^\ell+2/N^2 .
 \tag{SC29}
\end{equation}
If both $\lambda(X_i)$ are positive, all monomials of $R$ have nonnegative logarithmic value. By (SC13) two distinct monomials tie for the maximum. Their exponent differences give $\lambda(X_1):\lambda(X_2)=i:j$ with $1\le i,j\le K$. Reduce $(a_1i+a_2j)/(b_1i+b_2j)$ to $r/s$. Then $s\le2^{17}K<D$ and $|(r/s)\log N-\log M_0|\le e_{\rm div}$. If $\lambda(X_1)\le0$, take $a_2/b_2$ instead. Unimodularity and $\omega(N)=\log N$ give
\[
 |(a_2/b_2)\log N-\log M_0|
 =(\log X_1)/b_2\le|\omega(X_1)-\log X_1|/b_2\le e_{\rm div}.
\]
Interchange the indices for $\lambda(X_2)\le0$. In each case $0\le r/s\le1$. The summed label errors cost at most $2^{50}$ by F 3022--3025. Since $\log(3a_0)\le L/2$ for the smaller companion $a_0$ and $e_{\rm div}+2^{50}<L/(2D)$ by the division and size bounds, a fraction above $1/2$ is impossible. Applying this in both orders gives (E49) with the new values of $D,B_0,\ell$.

\section{The final budget and the three bounds}\label{sec:jointbudget}

We complete the proof of Theorem~\ref{joint} under the inputs of Section~\ref{inputs}. The first comparison uses the digit scale in (E19). The second comparison, on the covering curve, has its own scale and gives a separate lower requirement on $C$. Keeping that requirement matters in row A.

\subsection{Charges at the common stage}
Use (RA20), (MC1)--(MC2) and $\ell=p_0+1$. In modes 0 and 1 the triples $(d,g,q)$ are respectively $(2561000,108,61)$ and $(2400000,120,35)$. Write $\lambda_2(x)=\lceil\log_2 x\rceil$ and put
\begin{equation}
 \begin{aligned}
 d_j&=25+\lambda_2(n)+\lambda_2(j),\qquad A_*=2^{2nd_j+320}J,\\
 H_c&=600w+(w_E+2)(r_e+289)+(3d+1)(r_h+289)\\
    &\hspace{22mm}+(w_0+2)(r+255)+400 .
 \end{aligned}\tag{JG1}
\end{equation}
Here $H_c$ pays the count (MC17) of Section~\ref{sec:three}. In particular $H_c<2^{49}$ and $H_c+2<10rw_f$ for the removed tail. The elementary size bounds used in the three ranges are
\begin{equation}
 \begin{gathered}
 w=(g+1)n+16+2\ell<2^{29},\quad w_f<2^{44},\quad 2wn<2^{52},\\
 2n(r+2)<2^{50},\qquad
 4w_f^2(2g+4q+12)<2^{150},\qquad 20w_f+2<2^{150}.
 \end{gathered}\tag{JG2}
\end{equation}
Indeed $n\le2561001<2^{22}$, $r<2^{26}$, $g\le120$, $q\le61$ and $\ell\le25261$. For the tail use $w_f\ge2400001(108+17+1810)$ and $r>2^{25}$.

Write $k_0=(n+2)(r_e+42)$ and $k_{\rm dir}=2276(n+2)$. The exponents controlling the grids and the relative cost are
\begin{equation}
\begin{aligned}
 G_e&=(g+1)(n+2)(r_e+1066),\\
 I_4&=r+16+gk_{\rm dir}+2k_0+6(r_e+1),\\
 G_f&=\max\{r+(n+1)(r_h+24),\,8(r+J_f+42)\},\\
 H_0&=\max\{G_e+q I_4,G_f\}+r+280 .
\end{aligned}\tag{JG3}
\end{equation}
Indeed the early graphs have at most $g+1$ parameters. A side $2^{(n+2)(r_e+1066)}$ covers the ordinary degree allowance including the factor $\beta_e$, since $n\beta_e N_e+2<2^{r_e+1066}$. The early interpolation of (E22)--(E27a) has at most $2^{gk_{\rm dir}}$ directions and twice uses one side $2^{k_0}$ and three sides $2^{r_e+1}$. The last three exceed $N_e$ and move only first components. The factor $2^{r+16}$ covers the cut, meets and joins in (E27a) by (MH14). Both costs in (E23a) therefore reach at most $2^{G_e+260+q I_4}A_*$. The extra positive degree restriction at (SC23) is preserved throughout.

Each full identity uses just the one parameter in (LN18). Every other final graph needs at most eight first components as in F 7225--7233. For each of these use a side $2^{r+J_f+42}>\beta_f N$, by the first-component case of F 6852--6865, 6929--6936. In particular the first division uses $H$, the two retained inputs, the quotient and remainder, since $z_0$ and $N$ are expressions in the inputs. Thus the full and scalar grid counts give the two entries of $G_f$. By Section~\ref{sec:mixedheight}, the allowance $2^{G_f+260}A_*$ covers their families, including the additional threshold in (LN11). For the enlarged shifts, (MC17) gives $|l|\le2^{281}$. In (MH10) the two middle products are bounded by $2^{nd_j+74}$ and $2^{146+\lambda_2(j)}$ by the bounds there on $n_1,v_0$. Hence
\[
 \max\{nd_j+74,146+\lambda_2(j),281,22\}+5<2nd_j+320
\]
pays all terms with the stated factor four to spare. For an ordinary weight average its shift costs at most $2^{281}J$ in norm after the unshifted estimate (E43). A meet at one centre therefore costs at most $2\cdot4^{30}A_*$ by (MH13) and (L6). For either $i=e,f$, joining $2^{G_i}$ grid sources with at most two thresholds and meeting over at most $8w_f$ graphs with two further thresholds costs at most $(8w_f+2)(2^{G_i}+2)2^{61}A_*<2^{G_i+260}A_*$ by ordinary subadditivity. As in F 8446--8458 the intersection costs at most twice the larger budget. The factor for the cut including the spare graphs after (SC25) gives
\begin{equation}
 2^{r+12}\cdot 2\max\{2^{G_e+260+q I_4},2^{G_f+260}\}A_*
                   \le 2^{H_0}A_* .
 \tag{JG4}
\end{equation}

For reproducibility the following table gives the two exponents inside the maximum in $H_0$ and the corner count exponent. In each case the full identity determines $G_f$.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Row & $G_e+qI_4$ & $G_f$ & $H_c$\\
\midrule
A0 &61313279153657&70374553642643&224516933169178\\
A1 &33548880045195&60349246559451&190262702725724\\
B0 &61313277826358&70374553620884&221874037209835\\
B1 &33548879331335&60349246539055&187785948210352\\
$B^+0$ &61313277370505&70374553613411&221841522669194\\
$B^+1$ &33548879086160&60349246532050&187755477644275\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Digit choice and detection}
Put $u_j=512nj$ and let $j_*$ be the least positive integer with
\begin{equation}
 S(j):=u_j+1024-J_f-H_c-H_0-r-330-2nd_j\ge0 .
 \tag{JG5}
\end{equation}
The difference $S(j+1)-S(j)$ is at least $510n$. Use the digit requirement $\mathcal C_{\rm dig}$ and the requirement $\mathcal C_{\rm abs}$ for the absolute exponent of the last system, given by
\begin{equation}
 \begin{aligned}
 \mathcal C_{\rm dig}(j)&=199+\lceil23037u_j/1000\rceil-J_f,\\
 \mathcal C_{\rm abs}&=(P_*+3)(b+32)+4,\\
 C_{\rm mode}&=1+\max\{\mathcal C_{\rm dig}(j_*),\mathcal C_{\rm abs}\},
 \qquad C=\max_{\rm modes} C_{\rm mode}.
 \end{aligned}\tag{JG6}
\end{equation}
Here $C$ is taken separately in each of A, B and $B^+$. The entries are integer comparisons. In both adjacent columns of $S$ we have $d_j=65$.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Row & $J_f$ & $j_*$ & $S(j_*-1)$ & $S(j_*)$ & $C_{\rm mode}$\\
\midrule
A0&27441273&224897&$-1010006212$&301226300&54883982082325978\\
A1&25722882&203949&$-983123391$&245677121&51447064077170601\\
B0&27419514&222882&$-247471513$&1063760999&6732566096206483\\
B1&25702486&201934&$-261558115$&967242397&5716322888168336\\
$B^+0$&27412041&222857&$-513713780$&797518732&6731810924629483\\
$B^+1$&25695481&201909&$-510976818$&717823694&5715615191240468\\
\bottomrule
\end{tabular}
\end{center}

Suppose $M\ge2^{2^C}$ and set $L=\log(3M)$. Then $\log_2 L>C-1$. In the applicable mode take the largest $j$ with $\mathcal C_{\rm dig}(j)\le\log_2 L$. Thus $j\ge j_*>200000$. Use
\begin{equation}
 \begin{gathered}
 L_h=2^j,\quad W=2^{u_j/16},\quad U=W^{16},\quad V=\lceil W^{1/1000}\rceil,\quad
 e=2^{u_j-J_f-2},\quad J=L/(2^{201}e),\\
 22.037u_j\le\log_2 J<22.037u_j+23.037\cdot512n+1<2^{20}nj .
 \end{gathered}\tag{JG7}
\end{equation}
The strict upper bound uses failure at $j+1$. We detail why these values meet all the digit and grid restrictions used above.

\heading{Sides and images}
Equation (JG5) gives $u_j\ge\max\{G_e+qI_4,G_f\}$ since $J_f>1024$. We have $G_e>16(n+2)(r_e+1066)$ and $G_e>16000r$ by the two modes in (MC1). This proves (MH15), with all early sides at most $W$ and final sides at most $U$. Also $J_f+\lambda_2(2^{25}nj+10)<22u_j$, since $J_f<2^{25}$ and $\lambda_2(2^{25}nj+10)\le d_j+1$. Thus (MH16) holds. On the interval $2^s j_*\le j\le2^{s+1}j_*$,
\[
 1000d_j\le65000+1000(s+1)<3\cdot2^s j_*\le3j .
\]
The middle inequality holds at $s=0$ and persists by doubling. These checks give (E45d) for the new values, since $\lceil\log_2(8J)\rceil+3<2^{25}nj$. In particular $2w_f<V^{1/10}$ and the enlarged list bound after (MH8) applies.

\heading{Heights and base}
We have $\log_2 V\ge .032nj>10^{10}$, $\rho\le V$ and $V^{15999}\le U\le V^{16000}$, using $V\le2W^{1/1000}$. Hence $J\ge V^{352569.963}$, leaving $3.963$ above the exponent $352566$ in Section~\ref{sec:mixedheight}. Further, $J^2>256L$ by $L=2^{199+u_j-J_f}J$. For the ambient rational model of F 5129--5144, $1000n<L_h$ and $J<U^{4096}=L_h^{2^{21}n}$ with $4096u_j<2^{2j}$. The last inequality follows from $2^{21}n<2^{43}$ and $j<2^j$. This proves the auxiliary scale requirement independently of the actual height prices.

Take $b_*=2^{\lceil J/\log 2\rceil}$ and $b_{\rm base}=b_*^e$. Then $J\le\log b_*\le2J$ and $2^{200}\le T\le2^{201}$. The base can be fixed before the columns and its only prime divisor is two. For $i=e,f$ put $D_i=\log(b_{\rm base}^{\beta_i})$. Thus
\begin{equation}
 R_i^*=e\beta_i\le U/4,\qquad
 R_i^*J\le D_i\le UJ/2,\qquad D_e\le D_i .
 \tag{JG8}
\end{equation}
The nonzero scaled polar weights $R_i^*\omega_v$ are $e c_y$ for denominators dividing $b_*^{e c_y}$. The noise representative used for the shortest interval has log size bounded by $2n(r+2)$ in (JG2), smaller than $V^{1/10}$.

\heading{Relative dimension}
Since $D_e\ge2^{u_j-J_f-2+1024}J$, (JG4)--(JG5) yield
\begin{equation}
 d(T,Y)\le\frac{2^{H_0}A_*}{D_e}
       \le 2^{-H_c-r-8}
 \tag{JG9}
\end{equation}
for the limiting source and family of the final comparison. Indeed the $330$ in (JG5) pays $320$ in $A_*$, two in the exponent of $e$ and eight in the defect. Take the strict bound $2^{-H_c-r-7}$ at the common stage of Section~\ref{sec:three}. This is below the detection bound $2^{-H_c-r-3}$ of (MC19), using the sequential pairing in Section~\ref{sec:line}. The finitely many choices of corner, sources and cuts can all be included in that stage restriction. At the chosen stage, the two integral relations, if both hold, determine how large the admissible unit must be on that corner, as in (SC14)--(SC16). This supplies precisely the contradiction needed after (SC25).

\subsection{Return to the covering curve}
The two applications use the same mode, since the original tangent minima are unchanged on interchanging the triples. By (SC12)--(SC13) and (SC26)--(SC29) we have (E49) in each order. By (MC1), $B_0^\ell\ge2^{4096}D^{p_0}$. Also $\mathcal C_{\rm abs}>p_0 b+4096$ in all three rows. With $L_0'=\log M$ we have $\log_2 L_0'>C-1$, so (E50) holds with $H=L_0'/D^{p_0-1}$.

Apply Sections 7--9, including (D1)--(D6) for $B^+$. To check the change in $b$, write $m'$ for the power of the second system and $r'$ for the bound on its $\log_2\rho$. Use $U_{\rm rel}$ for the column $U$ of (I1). Thus
\begin{equation}
 \begin{array}{c|r|r|r|r|r}
 & p_0&U_{\rm rel}&P_*&m'& r'\\\hline
 A&25260&25250&2000000000&840&30(b+32)\\
 B&1200&1190&90000000&146&8(b+32)+512\\
 B^+&904&896&90000000&146&6(b+32)+512
 \end{array}\tag{JG10}
\end{equation}
In these local parameters $n=2$ and $e=\rho^{m'}$. The checks in (C25)--(C27) use
\begin{equation}
 \begin{aligned}
 (U_{\rm rel}-11)b&>(m'+1)r',\\
 (P_*-1)b-m'r'&>65536\big(m'r'+6(b+32)\big)+2^{22}(1+b+32).
 \end{aligned}\tag{JG11}
\end{equation}
Each difference is affine increasing in $b$. At $b=25723500$, the three differences on the first line are respectively $230704140,77057604,77067012$. Those on the second line exceed $8\cdot10^{15},2\cdot10^{14},7\cdot10^{14}$, respectively. The choices in (JG10) therefore give the required heights and denominator comparison in the last system. The two strict inequalities needed at (C29) are
\begin{equation}
 \begin{aligned}
 (p_0-1)b&>(U_{\rm rel}+6)(b+32)+1,\\
 C-2&>(P_*+3)(b+32)+1 .
 \end{aligned}\tag{JG12}
\end{equation}
The first differences are at least $76362307,77132227,25694635$ respectively. The second follows from $\mathcal C_{\rm abs}$ in (JG6). Thus the upper estimate (C28) becomes
\[
 L_0'\le X^{U_{\rm rel}+6}H+X^{P_*+3}<L_0'/2+L_0'/2,\qquad X=2^{b+32},
\]
a contradiction. This completes the proof of Theorem~\ref{joint}.

\heading{Comparison}
Row A is determined by $\mathcal C_{\rm abs}$ in both modes. Rows B and $B^+$ are determined by $\mathcal C_{\rm dig}$ in both. The larger bound in each row comes from mode 0. In the strongest case the comparison with \cite[Theorem 1.1]{FLLT} on the same double-logarithmic scale is
\begin{equation}
 \begin{gathered}
 559281718769483541-6731810924629483=552549907844854058,\\
 2^{52}<6731810924629483<2^{53}.
 \end{gathered}\tag{JG13}
\end{equation}
Thus the conditional bound is $M<2^{\,2^{6731810924629483}}<T_3(53)$. Its exponent still exceeds $2^{52}$ by $2228211297258987$. The theorem of Fang, Li, Liao and Tang serves here as a numerical comparison. The proof uses their intermediate results as specified in Section~\ref{inputs}.

\begin{plate}{How far the two tests reach}{Comparing exponents on one scale}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,7.09){The horizontal coordinate is $\log_2 C$};
\foreach \i in {0,...,7}{
 \draw[ink!16] (4.4+1.46*\i,1)--(4.4+1.46*\i,6.43);
 \pgfmathtruncatemacro{\v}{52+\i}
 \node[below=4pt] at (4.4+1.46*\i,1){$\v$};}
\foreach \y/\t/\v/\col in {5.96/{FLLT v3}/6.95635/ink,4.53/{Single range $B^+$}/6.32183/ink,3.1/{Three ranges A}/3.60723/pine,1.67/{Three ranges $B^+$}/.579916/ochre}{
 \node[anchor=east] at (4.07,\y){\t};
 \draw[\col,line width=1.15pt](4.4,\y)--(4.4+1.46*\v,\y);
 \fill[\col](4.4+1.46*\v,\y) circle(3.7pt);}
\end{tikzpicture}
\plnote{Each unit to the left halves $C$ in $M<2^{2^C}$. A point left of 53 gives $M<T_3(53)$. The two versions of $B^+$ share the final test. Their different positions reflect changes to the first system.}
\begin{tikzpicture}[pl]
\node[topic,anchor=west] at (0,6.49){Which term determines $C$ in mode 0?};
\foreach \x/\a in {1/0,5.4/20,9.8/40,14.2/60}{
 \draw[guide] (\x,1.35)--(\x,5.87);
 \node[below=4pt] at (\x,1.35){$\a$};}
\foreach \y/\r/\d/\g in {5.02/A/6.793/54.884,3.67/B/6.733/2.470,2.32/{B^+}/6.732/2.470}{
 \node[anchor=east] at (.84,\y){$\r$};
 \fill[pine](1,\y+.04) rectangle (1+.22*\d,\y+.31);
 \fill[ochre](1,\y-.04) rectangle (1+.22*\g,\y-.31);}
\node[fill=white,anchor=west] at (6.35,3.89){in units of $10^{15}$};
\node[fill=white,anchor=west,text=pine] at (6.35,3.15){digit comparison};
\node[fill=white,anchor=west,text=ochre] at (6.35,2.41){absolute height comparison};
\end{tikzpicture}
\plnote{The maximum in (JG6) selects the longer bar. For A the field and curve estimates in the last system require a much larger starting height. For B and $B^+$ the limiting inequality comes from the first system. The small separation of their digit costs is visible in the exact table.}
\caption{Fang, Li, Liao and Tang \cite[Theorem 1.1]{FLLT}, Theorem~\ref{thm} and Theorem~\ref{joint}. Only the upper end of the remaining interval is shown. The rank in Appendix~\ref{rank} counts values, which is a different unit.}
\label{fig:scale}\end{plate}

\clearpage
\appendix
\section{Direct denominator exclusion and conversion to rank}\label{rank}
The following verified finite result is separate from the conditional upper bounds of Theorems~\ref{joint} and~\ref{thm}. In every collision at two distinct primitive sites the larger denominator exceeds
\begin{equation}
 R_*=1.04861847\cdot10^{74}.
 \tag{R1}
\end{equation}
The radius is that of the previously reported exclusion in \cite[Pass 43, (486)]{Kep}. We establish it directly below by checking every fine-cell pair anew, without assuming the reported exclusion or the wider bounds from that campaign.

\subsection{Direct verification of the denominator exclusion}
For a positive integer $m$ put
\begin{equation}
 Q_m=\frac{3m+\sqrt{9m^2-4}}2,\qquad
 \mathcal L(m)=\log Q_m .
 \tag{R1a}
\end{equation}
Begin with $0/1$ and $1/1$, carrying readings 1 and 2 and opposite reading 1. At each interval with endpoint readings $a,b$ and opposite reading $o$, put $h=3ab-o$. If $h\le10^{160}$, insert the mediant, with reading $h$, and continue on the two resulting intervals. Otherwise retain that interval as a cell. The endpoint determinant is one, preserved by each insertion. Since each inserted reading exceeds both endpoints and is an integer, the recursion is finite. The cells cover $[0,1]$; their interiors are disjoint. The recursion was regenerated exactly: there are $24\,677$ vertices and $24\,676$ cells. The smallest sum of the denominators of the two endpoints of a cell is 211.

\heading{Interpolation}
Write $A=p/q$ and $B=p'/q'$ for the endpoints of one cell, $X,Y$ for their matrices, and $a=M_A$, $b=M_B$. Every primitive site in this interval has nonnegative integer weights $u,v$ in the basis of its endpoints: its numerator and denominator are $up+vp'$ and $uq+vq'$. Repeated mediant insertion gives its matrix as a word with exactly $u$ copies of $X$ and $v$ copies of $Y$. This follows by adding the two weights at each insertion, just as the two endpoint vectors are added. Write $\mathcal L(P)=\mathcal L(M_P)$.

Diagonalize $X$ with eigenvalues $\alpha=Q_a$ and $\alpha^{-1}$. Write the diagonal entries of $Y$ in that basis as $d,e$. Its trace is $3b$, and the trace of $XY$ is $3h$. Solving these two equations gives
\begin{equation}
 d+e=3b,\qquad
 d-e=\frac{6h-9ab}{\sqrt{9a^2-4}},\qquad
 de-1=\frac4{9a^2-4}>0.
 \tag{R1b}
\end{equation}
The last equality follows on substituting $h=3ab-o$ and $a^2+b^2+o^2=3abo$. Also $d>e>0$, since the opposite reading $o$ is smaller than the larger endpoint reading (or is 1 at the initial interval), so $3ab>2o$. The off-diagonal entries of $Y$ have product $de-1>0$. Changing the sign and scale of one eigenvector makes them equal and positive, so $Y$ is now symmetric positive definite. Put $\beta=Q_b$ and $d=\beta-(\beta-\beta^{-1})\eta$. The trace and determinant give
\begin{equation}
 0<\eta<\tfrac12,\qquad
 \eta(1-\eta)=\frac4{(9a^2-4)(9b^2-4)},\qquad
 \eta<\frac{72}{25h^2}.
 \tag{R1c}
\end{equation}
Indeed $(9a^2-4)(9b^2-4)>25h^2/9$, using $h<3ab$.

The operator norm of the word is no greater than $\alpha^u\beta^v$. For $u\ge v>0$, rotate the word cyclically and group it into $v$ blocks $X^jY$, where the nonnegative integers $j$ sum to $u$. Each block divided by $\alpha^j d$ is nonnegative with upper left entry 1. Their product therefore has spectral radius at least 1 (its upper left entry is at least 1). The normalized product gives the lower bound $\alpha^u d^v$ on spectral radius. Interchange $X,Y$ if $v>u$; the same diagonalization argument applies. Since $\log(\beta/d)\le\eta/(1-\eta)$, we obtain the uniform estimate
\begin{equation}
 0\le u\mathcal L(A)+v\mathcal L(B)-\mathcal L(P)
 <\frac{6\min(u,v)}{h^2}
 \tag{R1d}
\end{equation}
for positive weights, with zero error on either axis. This also proves the subadditivity used below.

\heading{Integer coefficients and a short vector}
Let $S_*=10^{320}$ and let $c_A$ denote the integer coefficient supplied for each vertex. Two independent directed integer enclosures of all the vertex logarithms checked
\begin{equation}
 |c_A-S_*\mathcal L(A)|<0.51.\tag{R1e}
\end{equation}
In the direct calculation of the logarithm, bracket $\sqrt{9m^2-4}$ by integer square roots at scale $10^{350}$, scale each endpoint by a power of 2 to $[1,2]$, and use
\begin{equation}
 \log x=2\sum_{j=0}^{\infty}\frac{((x-1)/(x+1))^{2j+1}}{2j+1}.
 \tag{R1f}
\end{equation}
For $1\le x\le2$ the tail after 400 terms is smaller than one unit at scale $10^{350}$; round every operation outwards. The maximum error certified by the direct calculation is at most $0.499992152$, independently matched by a separate positive-series calculation. By (R1d) and $S_*/h^2<1$, each matched copy of the two endpoint weights contributes at most $2(0.51)+6=7.02$ in absolute scaled interpolation and rounding error, and a remaining single copy contributes less than $0.51$. The denominators of a matched copy add to at least 211. Consequently
\begin{equation}
 |u c_A+v c_B-S_*\mathcal L(P)|\le0.51(uq+vq').
 \tag{R1g}
\end{equation}

Take any two cells, allowing the same cell twice, and retain their distinct vertices $A_1,\ldots,A_k$ ($2\le k\le4$), with coordinates $p_i,q_i$ and coefficients $c_i$. In $\mathbb Z^{k+1}$ form the lattice generated by
\begin{equation}
 b_i=(q_i e_i,c_i),\quad i=1,\ldots,k,qquad
 T=\lfloor3.21R_*^2\rfloor ,
 \tag{R1h}
\end{equation}
where $e_i$ is the $i$th standard coordinate vector. Define the displacement of $\sum_i z_i b_i$ to be $(\sum_i z_i p_i,\sum_i z_i q_i)$. If $P,P'$ have the same reading but are distinct primitive sites with denominators at most $R_*$, subtract their two endpoint weight lists, combining terms at a common vertex. The resulting integer vector has nonzero displacement. The squared norm of its first $k$ coordinates is at most the sum of the squares of the two denominators: each list is nonnegative and the subtracted common coordinates only reduce that bound. By (R1g) its last coordinate has modulus at most $1.02R_*$. Its total squared norm is therefore at most
\begin{equation}
 (2+1.02^2)R_*^2=3.0404R_*^2<3.21R_*^2 .
 \tag{R1i}
\end{equation}
In particular the squared norm, an integer, is at most $T$. This covers also diagonal and adjacent cells, and sites on the boundary.

\heading{The exact lattice check}
For each pair of cells an untrusted reduction program proposes an integer coefficient matrix for an ordered basis $w_1,\ldots,w_k$. The checker independently reconstructs the rows from (R1h); the absolute determinant of the first $k$ coordinates must equal $\prod_i q_i$, proving that the change of basis is unimodular. Write $\Delta_0=1$ and let $\Delta_j$ be the sum of squares of all $j$-column minors of the first $j$ rows, calculated by integer Laplace expansion. By the Gram determinant identity, $\Delta_j/\Delta_{j-1}$ is the squared norm of the component of $w_j$ orthogonal to the span of the preceding rows. Require
\begin{equation}
 \Delta_j\ge (T+1)\Delta_{j-1}
 \tag{R1j}
\end{equation}
from the first row of nonzero displacement onwards. Only an initial span consisting wholly of zero-displacement rows can be skipped. Any lattice vector of nonzero displacement has a last nonzero integer coefficient in this active range; its squared norm is at least the corresponding orthogonal-component norm. Hence (R1j) excludes every vector required by (R1i). Floating-point reduction proposals do not enter this decision.

The run divides all unordered fine-cell pairs $i\le j$ among 384 groups by the triangular index of their respective coarser ancestor cells modulo 384. An independent rational-endpoint reconstruction of the ancestor cover checks each fine cell's group assignment and generates the exact size of each group, including within-ancestor diagonal pairs. The consumer checks group membership of every pair, rejects duplicate integer pair keys, and has the exact required group counts. The resulting coverage is exhaustive. The complete fresh verification gave
\begin{equation}
 \begin{array}{lr}
 \text{vertices}&24\,677\\
 \text{cells}&24\,676\\
 \text{unordered cell pairs}&304\,464\,826\\
 \text{groups checked}&384\\
 \text{pairs with an initial zero-displacement row}&120\,638\\
 \text{retained pairs requiring further examination}&0
 \end{array}
 \tag{R1k}
\end{equation}
All group checks completed successfully on December 23, 2026; the accompanying source and receipt archive provides the mesh, exact checker, basis proposer, partition and all 384 counts and stream digests. It also supplies the independent logarithm and rank programs and the recipe to regenerate every basis and verify every decision from scratch. The certificate decisions use exact integer arithmetic, with no assumption about the accuracy of the reduction proposer. Thus two distinct sites of denominators at most $R_*$ cannot have equal readings, proving (R1). No Vojta or $abc$ input is used in this verification.

\subsection{Conversion to numerical rank}

The matrix $B_0$ dominates $A_0$ entry by entry, and the matrix at a site of denominator $q$ is a product of $q$ such nonnegative factors. Taking traces gives $\mathcal L(M_{\tfrac{p}{q}})\ge q\mathcal L(1)$. As $\mathcal L(1)>.962423650119$, every occurrence at height at most
\begin{equation}
 H_* = .962423650119 R_* = 1.00921521547960109793\cdot10^{74}
 \tag{R2}
\end{equation}
has denominator at most $R_*$. Thus (R1) gives uniqueness there, including comparison with sites outside the subset counted below.

Insert all mediants through denominator 16. There are 81 readings including the endpoints, and 80 successive intervals. In that order put
\begin{equation}
 A_j=10^{-12}\lceil10^{12}\mathcal L(M_j)\rceil,\qquad
 10^{12}A_1=962423650120 .
 \tag{R3}
\end{equation}
Here $j$ enumerates the ordered list. The comparison for the ceiling tests $e^A+e^{-A}>3M_j$ at the upper choice and the reverse inequality one unit lower. To reproduce this with rational bounds, for $0\le A\le32$ compute the Taylor series of $\exp(A/32)$ through degree 50 in units $10^{-70}$, flooring each term in the recurrence. Each term loses less than three units by induction from the recurrence with multiplier at most $1/k$. Add 150 units and $2/51!$ to bound the omitted errors, rounding up. Square the interval five times with outward rounding, then use monotonicity of $x+1/x$ on $[1,\infty)$. This also checks the lower estimate at the first vertex.
For adjacent endpoints with readings $x,y$ and opposite value $u$, the Markov equation gives
\begin{equation}
 (9x^2-4)(9y^2-4)-(9xy-6u)^2=16 .
 \tag{R4}
\end{equation}
Thus $\mathcal L(3xy-u)<\mathcal L(x)+\mathcal L(y)$ by the formula for the hyperbolic cosine of a sum. By induction each pair of positive coprime weights $a,b$ with $aA+bA'\le H_*$ supplies an interior site, where $A,A'$ are successive upper bounds from (R3). Consecutive rays have determinant one and the 80 interiors are disjoint.

For $Y>0$ the count of all positive integer pairs under $aA+bA'\le Y$ is at most $Y^2/(2AA')$. It differs from that area by at most $Y(1/A+1/A')$. Indeed unit squares with upper right corners at counted pairs lie in the triangle and cover the triangle with allowance $Y-A-A'$ when positive. Apply M\"obius inversion, that is, weight the count at $Y=H_*/d$ by $\mu(d)$ to discard pairs with common divisor greater than one. The count is zero for $d>2H_*$. The tail of $\sum\mu(d)/d^2$ past $2H_*$ has modulus at most $1/(2H_*)$, and the harmonic sum to that integer is below $180$. Using $A>.96$ throughout and $\sum\mu(d)/d^2=6/\pi^2$ therefore gives
\begin{align}
 C_*&=\frac{3}{\pi^2}\sum_{\rm consecutive}\frac1{AA'}>.1807171047117,\tag{R5}\\
 N(H_*)&\ge\lfloor C_*H_*^2\rfloor-50000H_*
 >1.84063145\cdot10^{147}.\tag{R6}
\end{align}
For (R5) use $\pi<3.141592653590$ from $16\arctan(1/5)-4\arctan(1/239)$ with respectively eleven and six terms of the alternating series. The height increases strictly with $M$, so this is a statement about initial numerical ranks. The exact independent denominator verification above establishes (R1), and the separate rational-arithmetic rank replay verifies (R2)--(R6). Consequently (R6) is an unconditional computer-assisted finite verification, not a bound on the eventual height of a collision. It does not certify a longer range of denominators than (R1).

\section{Reproducing the numerical comparisons}\label{replay}

\heading{The rectangles}
Use \href{https://hexagonmath.org/src/2612.05259v3}{the version 3 source of Fang, Li, Liao and Tang} \cite{FLLT}. The program and table at lines 2--1556 of \texttt{Markov59.tex} are theirs, under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. Our changes for the finite check are the following.

\begin{enumerate}
\item Use the definitions through the end of \texttt{verify\_boxes}, before the function \texttt{case}. In the two mode sizes use $2570000,2400000$, put $\theta=1327/10000$ and keep $\epsilon=35/100000$. Keep the original directed integer rounding throughout.
\item Each table row has a mode, two dyadic addresses and thirty integers. Subtract $344202$ from integer 27 counting from one in mode 0 only. Keep the remaining entries. Check the lower advantage in each rectangle against $107/10000$ in place of $1/25$, both in the scaled integer test and the final rational comparison. Do not change the reserve in the step calculation.
\item Recompute the two minimum margins in millionths, the moving-centre count, the largest end and the maximum rounds. In the output assertions use $10710,5379437$, then $371$ and $86751304610$. The return values are $66,34$. All other comparisons in this part, including the charged step bound, stay in force. These values are outputs of the rectangle loop. None is used as an input to its interval estimates.
\end{enumerate}

\heading{The six integer rows}
Use (E10) and the parameters (I1) separately for each combination of mode and vanishing argument. Evaluate (E14)--(E16) using $\lambda_2(x)$ equal to the bit length of $x-1$ for positive integral $x$. Find the first integer satisfying the first line of (E17) by doubling and bisection. The difference of the two sides increases by at least $510n$ at each step. In the order $A0,A1,B0,B1,B^+0,B^+1$, the surpluses there are
\begin{equation}
 11386661,\quad 152020514,\quad 9417593,\quad
 384389940,\quad 19845472,\quad 209655851.
 \tag{P1}
\end{equation}
The preceding six differences are negative. Check the remaining three lines at the indicated integer. Use $23037/1000$ in (E18) before taking the ceiling. For the independent finite verification, reproduce the algorithms (R1a)--(R1k) and the directed series bounds following (R3), or run the programs in the accompanying \texttt{v1\_Denominator\_Audit\_Source\_and\_Receipts.zip}. Its README gives the exact commands for the full replay and a distinct saved-receipt integrity check; the latter is not a replacement for the full computation. The rank program uses a separate rational logarithm enclosure and Machin formula for $\pi$.

\section{Reproducing the rank calculation}\label{sec:recipe}

This appendix specifies the finite computation for (RA13) directly from the public data. It also gives a check of (RA12) with the actual stopping rule, including steps beginning beyond $t_1$. These are arithmetic checks. In particular the validity of the two new lower endpoints is proved in the tangent argument.

\subsection{Data and changes to the vertex calculation}

Use the file \texttt{Markov59.tex} of Fang, Li, Liao and Tang \cite{FLLT}, version 3. Their \texttt{Verify59.py} appears at lines 2--1556. The line numbers below count from the start of the TeX source. The SHA-256 digest of these 1555 lines with LF endings, including the last line ending, is the concatenation of
\begin{equation}
 \begin{gathered}
 \texttt{2505c74df217bcdc6263dcaba2b2219f}\\[-2pt]
 \texttt{07ce82fef60b35c7f3d21b79df9b7323}.
 \end{gathered}\tag{NR1}
\end{equation}
Use the original data and routines under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. The changes below concern the ranks, widths, endpoints, charges and iteration. The original later calculation of the cutoff uses different parameters.

Take lines 2--315 as Python code with assertions enabled. Take as \texttt{table} the text inside the triple quotes in lines 429--1556, without the quotes or call. Preserve the two branch labels as strings including all initial zeros. Each row has the mode, the labels and 30 integers. The integers give successively two descent depths, nine offsets, nine half-widths, six tilt degrees, $R$ and three strip half-widths. Divide all except the depths by $10^7$ after the adjustment below. Keep the order of iteration in the two vertex loops. The first vertex fixes the comparison value for the tangent bound on the logarithm of the Gram determinant.

\heading{Exact intervals}
Keep lines 48--111 unchanged. With $U=10^{24}$ an interval is stored as its two integer endpoints in units $1/U$. Multiplication rounds down the least cross product and up the greatest. For a positive divisor enclose its reciprocal first. The exponential uses the degree-28 series at argument divided by 32, enlarges by one unit on each side for the tail and squares five times. The logarithm removes powers of two and uses the odd series through degree 55 in $(x-1)/(x+1)$ for $1\le x\le2$, with one upper unit for the tail. All decimals in the changes are exact rational strings.

\heading{Parameter changes}
In lines 112--113 use depths $(2561000,2400000)$ and $\theta=.1327$, retaining $\epsilon=.00035$. In \texttt{erange} return \texttt{F('.215299')} on the two triples $(u,v,\mathrm{high})$ of (RA10), with $\mathrm{high}=0$ in each. Leave all other returns unchanged. In line 283, immediately before appending the row, insert
\begin{verbatim}
  if H == 0:
   par[-4] -= 379283
\end{verbatim}
This changes $R$ before both the vertex test and the calculation of the endpoints. In line 285 use \texttt{assert res > U//100}.

\heading{Widths and costs}
Insert the following immediately before line 162, keeping the two leading spaces of that line on the first inserted line. In this loop $z=h_\ell$, $r=b_\ell$ and $t=a_*e^{-h_\ell}$.
\begin{verbatim}
  if z >= 1 or p0.hi < 6*U:
   M = 12
   old = I(0)
   ss = I(0)
   for j in range(1,M+1):
    y = I(r*j/M)
    val = (y.exp()-(-y).exp())/2
    burn = t*((val-old)*M/r-1)
    if burn.hi < 20*U:
     ss += (-burn).exp()
    old = val
   val = max(s.lo,(ss*(2*r/M)).lo)
   s = raw(val,val)
\end{verbatim}
Replace lines 165 and 209 respectively by
\begin{verbatim}
  const += s.log()-t-d*x*x/((2+4*r)*(1-x))
  binfee += d*z*z*F('1.735')/((2+4*b[j])*(1-2*z))
\end{verbatim}
The first line is applied in the width loop and the second in the moving-centre loop, where $z$ now denotes $x_j$ of (RA8). Retain the original fixed and moving tests, including their skip conditions. Each return from \texttt{vert} is the lower endpoint of the chosen score in units $1/U$. For the two modified rectangles the returned integers in the order of (RA10) are
\begin{equation}
 424226703761036845121116,\qquad 1886712884721205544402382.
 \tag{NR2}
\end{equation}
For example the first of these becomes $-16574534497604734071024$ if only its tangent change is removed, with all other changes retained.

\subsection{A second iteration using exact fractions}

Keep lines 286--304 for a comparison run. In this code \texttt{q} is $\bar q$, \texttt{e} is $E_0$, \texttt{a.hi} is $Ua_*^{\rm hi}$ and \texttt{x} starts at $t_1-t_{\rm start}$. Compute $\bar q$ as in line 289 using the first two integers in the row to truncate the words, evaluated at both endpoints of the \emph{full} words. In particular the mode-dependent number $q$ in (RA1) is distinct from the local Python variable \texttt{q}.

Before line 279 insert
\begin{verbatim}
 rows2 = [[],[]]
\end{verbatim}
Before line 297 insert the following additional loop. It uses its own copy of the signed distance. The first computation continues to the full step count for (RA13). The second stops at the required increase and checks both extreme prices on each actual step, with shortening. Here \texttt{//} is floor division and every argument of \texttt{floor} is a rational number.
\begin{verbatim}
  assert t1-t > 100
  gain = min(F('.22'),(F(res,U)-F('.0021'))/F(a.hi,U))
  assert gain > 0
  gate2 = F('.000325')+gain
  cap2 = floor(11*c/(q+F('.400011')))
  ends = (e+F('.000002'),F('.40001'))
  def stride(X):
   return min(cap2,*(floor((gate2*c+i*X)/(q+2*i+F('.000001')))
                      for i in ends))
  count = (60,34)[H]
  target = (125923,12000000)[H]
  X = x
  for j in range(count):
   V = stride(X)
   assert V >= 0
   X -= V
  assert -X >= target
  Y = x
  used = 0
  negative = 0
  while Y > -target:
   V = min(stride(Y),Y+target)
   assert 0 < V <= cap2 and used < count
   for i in ends:
    cost2 = (-eps-gain-i*Y/c
             +(q+2*i+F('.00000002'))*V/c+F('.00002'))
    assert cost2 <= -F('.000005')
   negative += int(Y < 0)
   Y -= V
   used += 1
  assert Y == -target
  rows2[H].append((-X,u,v,used,negative,t1))
\end{verbatim}
The endpoints suffice in the last test since this price is affine in $i$ for a given step. The separate output price uses $V(\bar q+.400011)\le11c$ and (RA14). No new vertex score is computed when $Y$ becomes negative.

Keep the partition checks at lines 305--310. They test disjoint interiors by prefix comparison on both axes, and total dyadic area one in each mode. Replace lines 311--315 by
\begin{verbatim}
 assert [floor(x*10**6) for x in lower] == [11914,5392702]
 assert len(shifts) == 365 and xmax == 86726747910
 assert min(lower) > F(1,100) and longest == [64,34]
 for run in rows2:
  print(sorted(run)[:2])
  print(min(z[3] for z in run),max(z[3] for z in run),
        sum(z[4] for z in run),max(z[5] for z in run))
\end{verbatim}
Call \texttt{verify\_boxes(table)} once. The comparison run above has its own smaller stride and ends at $t_1$. The new iteration gives the following additional diagnostics. The first two columns after the mode are the smallest and second smallest unshortened increases. The next column counts actual steps to the shortened endpoint, followed by the total number of steps starting at negative distance and the largest $t_1$.
\begin{equation}
 \begin{array}{c|r|r|c|r|r}
 \text{mode}&\text{least}&\text{second}&\text{steps}&Y<0&\max t_1\\ \hline
 0&125923&289718&18\text{--}60&23&86726747910\\
 1&35566199&282566444&22\text{--}34&0&82127693410
 \end{array}\tag{NR3}
\end{equation}
The minimum in mode 0 is attained at the words \texttt{00111111111100101} and \texttt{01100111111100101}. It equals the required increase exactly. In mode 1 the minimum is attained at \texttt{1} and \texttt{1}. The calculation uses only $12000000$ of the available $35566199$ there.

\heading{Use of AI}
OpenAI's ChatGPT and Codex assisted substantially with deriving the modifications, reviewing the source arguments, writing numerical checks and constructing the figures and preparing this text. Separate AI reviews of parts of the argument and independent recalculations of selected numerical comparisons were used. These checks do not constitute external refereeing. This work has not been formally verified in Lean. The separate denominator proof (R1) was independently replayed with exact integer checking of every cell pair; the two directed vertex-log calculations and the rank conversion were also independently recomputed. The imported mathematical inputs of the conditional upper bound are distinguished from this finite proof and remain explicitly stated in Section 2.

\par\addvspace{2\baselineskip}
{\centering\textit{for Tian, Mom, and Dad}\par}
\end{document}